\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=1in,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{enumitem,needspace}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue}
\numberwithin{equation}{section}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newcommand{\SFH}{\mathit{S\!F\!H}}
\newcommand{\SHI}{\mathit{S\!H\!I}}
\newcommand{\SFC}{\mathit{S\!F\!C}}
\newcommand{\Spin}{\mathrm{Spin}^c}
\newcommand{\states}{\mathfrak S}
\newcommand{\bbC}{\mathbb C}
\newcommand{\bbz}{\mathbb Z}
\newcommand{\calf}{\mathcal{F}}
\newcommand{\HFK}{\widehat{\mathit{HFK}}}
\newcommand{\KHI}{\mathit{KHI}}
\newcommand{\inc}{\mathcal I}
\newcommand{\ord}{\mathcal P}
\newcommand{\coef}{\mathcal A}
\newcommand{\bmx}{\mathbf x}
\newcommand{\bmy}{\mathbf y}
\newcommand{\bmalpha}{\boldsymbol\alpha}
\newcommand{\bmbeta}{\boldsymbol\beta}
\newcommand{\bd}{\partial}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Sym}{Sym}

\title{On the spectral sequence from sutured Floer homology to sutured instanton homology}
\date{}
\author{Hui Jia}
\email{luthien@pku.edu.cn}

\begin{document}

\begin{abstract}
Let $(M,\gamma)$ be a balanced sutured manifold with $H_2(M;\bbz)=0$.
We construct a spectral sequence over $\bbC$ with second page
$\SFH(M,\gamma;\bbC)$ converging to the associated graded of
$\SHI(M,\gamma)$. For each compatible nice Heegaard diagram we
construct a differential computing sutured instanton homology.
Its part of Maslov degree $-1$ agrees with the signed sutured
Floer differential up to a diagonal change of basis. For the
exterior of a knot $K\subset S^3$ with two oppositely oriented
meridional sutures, we prove that the spectral sequence collapses
at the second page. In particular, $\HFK(K;\bbC)$ and $\KHI(K)$
are isomorphic as complex vector spaces.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $(M,\gamma)$ be a balanced sutured manifold with $H_2(M;\bbz)=0$.
For a compatible Heegaard diagram $H$ of $(M,\gamma)$, Baldwin, Li,
Sivek and Ye \cite[Theorem~1.2]{BLSY} describe a differential
$\bd_I$ on the sutured Floer chain group $\SFC(H;\bbC)$ such that
$$
 H_*(\SFC(H;\bbC),\bd_I)\cong\SHI(M,\gamma).
$$
If $H$ is nice, then $\bd_I$ preserves the relative $\Spin$
structures and has a decomposition
$$
 \bd_I=\bd_I^{(1)}+\bd_I^{(3)}+\cdots+\bd_I^{(2N+1)},
$$
where $\bd_I^{(j)}$ lowers the Maslov grading by $j$. Their statement identifies the nonzero entries of
$\bd_I^{(1)}$ with the empty embedded bigons and rectangles
counted by the sutured Floer differential.

For grid diagrams of size greater than two representing knots in
$S^3$, Baldwin, Li, Sivek and Ye \cite[Theorem~1.4]{BLSY} compared
the coefficients of the two differentials using relations among
rectangles. For general nice diagrams they point out the
coefficient ambiguity in \cite[Remark~1.5]{BLSY}. Knowing which
entries are nonzero need not determine the homology, even when
the differential squares to zero.

We work over $\bbC$. We use $\bd_{\SFC}$ for the signed
sutured Floer differential computed after ordinary stabilizations
in regions meeting the boundary. Each stabilization introduces
one forced intersection, so we identify the generators with
those of the original diagram. This identification preserves
the relative $\Spin$ structures and Maslov gradings
(Lemma~\ref{lem:common}).

\begin{thm}\label{thm:main}
Let $(M,\gamma)$ be a balanced sutured manifold with $H_2(M;\bbz)=0$
and let $H$ be a compatible nice diagram. There is a
differential $\bd_I$ on $\SFC(H;\bbC)$ preserving the relative
$\Spin$ structures and lowering the Maslov grading by positive
odd integers, with
$$
 H_*(\SFC(H;\bbC),\bd_I)\cong\SHI(M,\gamma)
$$
as complex vector spaces. Its Maslov drop-one part satisfies
\begin{equation}\label{eq:main}
 \bd_I^{(1)}=D\bd_{\SFC}D^{-1}
\end{equation}
for some nonsingular diagonal matrix $D$ over $\bbC$ in the
basis of generators of $H$.
\end{thm}

Theorem~\ref{thm:main} answers the coefficient question of
\cite[Remark~1.5]{BLSY} for the differential obtained by partial
filling on an enlarged diagram. Whether \eqref{eq:main} holds
for an arbitrary choice of transfer in
\cite[Construction~9.1]{BLSY} on $H$ remains open.

\Needspace{9\baselineskip}
\begin{cor}\label{cor:ss}
Let $(M,\gamma)$ be as in Theorem~\ref{thm:main}. There is a
spectral sequence over $\bbC$
$$
 E^2\cong\SFH(M,\gamma;\bbC)
 \quad\Longrightarrow\quad \gr_{\calf}\SHI(M,\gamma).
$$
The isomorphism on $E^2$ preserves the relative $\Spin$ structures
and the relative Maslov gradings. In particular, we have
$$
 \dim_{\bbC}\SHI(M,\gamma)\le\dim_{\bbC}\SFH(M,\gamma;\bbC).
$$
\end{cor}

Here $\calf$ is the filtration on $\SHI(M,\gamma)$ obtained by
transporting the Maslov filtration on homology along a vector space
isomorphism $H_*(\SFC(H;\bbC),\bd_I)\cong\SHI(M,\gamma)$.
We do not claim that this filtration is intrinsic to $\SHI(M,\gamma)$.

For a knot $K\subset S^3$, take its exterior with two
oppositely oriented meridional sutures. Its second homology
vanishes. By \cite[Proposition~9.2]{J1} and
\cite[Section~7.6]{KM}, Corollary~\ref{cor:ss} gives
$$
  \dim_{\bbC}\HFK(K;\bbC)-\dim_{\bbC}\KHI(K)
     =2\sum_{\substack{r\ge 3\\ r\ {\rm odd}}}
                     \operatorname{rank}_{\bbC} d_r .
$$
Indeed, the Maslov grading modulo two makes $\bd_I$ odd.
On each page the summand of filtration degree $p$ has
parity $p$ modulo two, so $d_r$ vanishes for even $r$.
Passing to homology decreases the dimension by twice
the rank of the differential. Thus equality of the two
dimensions is equivalent to collapse at $E^2$.

We obtain the following result for knots.

\begin{thm}\label{thm:knotcollapse}
For each knot $K\subset S^3$ there is an isomorphism of
complex vector spaces
$$
                 \HFK(K;\bbC)\cong\KHI(K).
$$
For the knot exterior with two oppositely oriented
meridional sutures the spectral sequence of
Corollary~\ref{cor:ss} collapses at $E^2$.
\end{thm}

The isomorphism in Theorem~\ref{thm:knotcollapse} is
noncanonical. For grids, Proposition~\ref{prop:gridrestriction}
gives a filtered conjugacy on a specified block of the
enlarged matrix. Combining the dimension equality with
the Alexander-graded spectral sequence of
\cite[Theorem~1.6]{BLSY} gives equality of dimensions in
each Alexander grading. We do not obtain a preferred
integer Maslov grading on instanton knot homology.

The constructions of Baldwin, Li, Sivek and Ye
\cite{BLSY} are essential to this work. We give alternative
proofs of the special closure, grading, partial filling and
nonvanishing assertions in the form used here. For the mixed
cube we construct the geometric data and use the
common-face and eigenspace constructions of Tang and Ye
\cite[Theorem~2.15 and Section~5]{TY}, together with the instanton
cobordism and surgery theorems of Ye \cite{Ye}. All
references to \cite{BLSY} are to the first version.

\subsection*{Contributor's note}

I used GPT-6.3 Astra to develop the arguments and draft most of
this manuscript. I first asked it to address the coefficient
question in \cite[Remark~1.5]{BLSY} using an earlier manuscript
of mine. This led to the spectral sequence in
Corollary~\ref{cor:ss}. An anonymous colleague suggested that
the sequence might collapse at $E^2$ for knots in $S^3$.
I then asked the model to develop the argument for collapse
and to remove the dependence on my earlier manuscript.

\section{Domains and changes of basis}\label{sec:domains}

Let $H=(\Sigma,\bmalpha,\bmbeta)$ be a compatible nice diagram
of a balanced sutured manifold $(M,\gamma)$ with $H_2(M;\bbz)=0$.
Thus each region disjoint from $\bd\Sigma$ is a bigon or a square.
A generator $\bmx\in\states(H)$ is a collection of intersection
points containing exactly one point on each $\alpha$ circle and
each $\beta$ circle. We also call such a generator a \emph{state}.
For a ring $R$, let $\SFC(H;R)$ be the free $R$-module generated
by $\states(H)$. For $\xi\in\SFC(H;R)$, we denote the coefficient of
$\bmy$ in $\xi$ by $[\bmy]\xi$.

\subsection{Domains and gradings}\label{subsec:grades}

Call the regions of $H$ disjoint from $\bd\Sigma$ \emph{filled}.
A domain is an integral array on the regions, zero outside the filled set.
We identify a state with its occupancy vector on the crossings. The
\emph{corner map} $C$ takes an array to the alternating sums of its four
sectors at the crossings, with signs chosen so that a domain $D$ from $\bmx$
to $\bmy$ satisfies $CD=\bmy-\bmx$. Each $\alpha$ boundary arc goes from the input
to the output. Elements of $\ker C$ have constant jumps on whole attaching
circles, so are precisely the periodic domains. The identification with
$H_2(M;\bbz)$ makes $C$ injective \cite[Lemma~3.10 and Corollary~3.12]{J1}. We call a filled set
\emph{independent} when its corner map is injective. In particular a
domain, if it exists, is determined by the ordered pair of states.

States belong to the same relative $\Spin$ summand precisely when there
is a signed domain between them \cite[Corollary~4.8 and
Proposition~4.9]{J1}, using the exterior stabilizations below
in small rank. By \cite[Proposition~7.3]{J2} its Maslov drop is
$$
                \mu(D)= e(D)+n_{\bmx}(D)+n_{\bmy}(D),
$$
where $e$ denotes Euler measure and $n_{\bmx}$ is the sum of the four-sector
averages at the points of $\bmx$. We use the grading conventions of
\cite[(9.18)--(9.19)]{BLSY}.

Whenever an ordinary Whitney class is needed in small rank we use the exterior
stabilizations of Lemma~\ref{lem:common}. Adding a forced intersection in an unfilled region
changes none of the supported arrays or their Euler and corner terms. In the stabilized
diagram a signed domain can be realized topologically as follows. On each attaching circle
choose the boundary path with the prescribed endpoints and winding. The total loop in the
symmetric product traces the boundary of the domain and is therefore nullhomologous. In each
factor of positive degree the fundamental group is the first homology of the surface by the
torus skeleton calculation of Lemma~\ref{lem:common}. The loop therefore bounds a Whitney disk,
whose domain is the prescribed one by independence. This convention avoids assuming that
every formal domain has a Whitney representative in an unstabilized first symmetric power.

An \emph{actual arrow} $\bmx\to \bmy$ is a convex embedded bigon or rectangle
whose interior contains no state point, supported on filled regions,
with corners as prescribed by $\bmy-\bmx$. We use the index-one classification
of \cite[Theorem~7.4]{J2}. We prove the corresponding support
statement for the instanton differential in
Proposition~\ref{prop:polygon}. The directed graph of these arrows is
denoted by $G_H$. When taking walks we allow either traversal of an edge.

\subsection{Diagonal changes of basis}

Let $a$ and $b$ be two collections of nonzero complex coefficients on
the same arrows. Put $t(\bmx,\bmy)=a(\bmx,\bmy)/b(\bmx,\bmy)$ on each arrow, and
use the inverse on
a backward traversal. The \emph{transport} of a walk is the product of
these ratios in traversal order. A pair of directed paths
$\bmx\to \mathbf u\to \bmy$ and $\bmx\to \mathbf v\to \bmy$ forms an \emph{exhaustive square} if
$\mathbf u,\mathbf v$ are distinct and these are all the two-step paths with those ends.

\begin{prop}\label{prop:criterion}
The two systems differ by a diagonal change of basis precisely when the
fundamental cycles for one spanning forest of the underlying graph all
have transport one. On an exhaustive square, the two paths have equal
transport whenever both systems define square-zero operators.
\end{prop}
\begin{proof}
Choose a root in each tree. Let $f(\bmx)$ be the transport from the root to
$\bmx$ along the tree. The equation $t(\bmx,\bmy)=f(\bmy)/f(\bmx)$ holds on every tree
edge. On each remaining edge the equation is equivalent to unit transport
around its fundamental cycle. Conversely a ratio of this form telescopes
on closed walks. For the last assertion, the $(\bmy,\bmx)$ entry of the square
for $a$ gives
$$
                 a(\bmx,\mathbf u)a(\mathbf u,\bmy)=-a(\bmx,\mathbf v)a(\mathbf v,\bmy).
$$
Divide by the corresponding equality for $b$.
\end{proof}

For three or more paths the vanishing sum alone need not compare any two
specified products. Moreover, a walk can alternate between two heights
and have no directed subpath of length two. The following example shows that
the support of a square-zero differential need not determine its rank.

\begin{example}\label{ex:cycle}
On a torus with six horizontal and six vertical attaching circles, number
the rows upwards and the columns to the right, starting at zero. Label
each cell by its southwest corner. Keep precisely the cells in the
following list and puncture each remaining cell once.
$$
\begin{array}{c|cccccc}
\text{row}&0&1&2&3&4&5\\ \hline
\text{columns kept}
 &\varnothing&\varnothing&\{0,5\}&\{1,2,4,5\}&\{0,1,2,4\}&\{0,5\}
\end{array}
$$
Every row and column contains a puncture. A periodic array has zero
mixed difference and hence has the form $u_i+v_j$. Row zero and a
puncture in each row force this array to vanish. Thus the diagram is
balanced, nice and independent.

Write a state as its six column indices in row order. The following list,
read cyclically from left to right across the two lines, is a connected
component of $G_H$.
$$
\begin{array}{cccccc}
021435 & 021534 & 025134 & 025314 & 125304 & 120354\\
120345 & 520341 & 520143 & 521043 & 521403 & 521430
\end{array}
$$
Number the entries starting at one. Each odd entry maps to its two even
neighbors. For a direct check, the ordered pairs of bottom and top rows
on the successive edges, always in the direction of the arrow, are
$$
  35,\ 23,\ 34,\ 40,\ 24,\ 45,\ 50,\ 35,\ 23,\ 34,\ 45,\ 50 .
$$
The following test verifies the list and exhausts the incident edges.
For each listed permutation $p$ and each ordered pair $i\ne j$, take
$I=[i,j)$ in cyclic order. Test both $K=[p(i),p(j))$ and
$K=[p(j),p(i))$. Keep a pair exactly when $I\times K$ consists of kept
cells and $p(r)\notin K$ for every $r\in I\setminus\{i\}$.
Interchanging the two values gives the neighbor. The first test gives
outgoing edges and the second gives incoming edges. This checks both orientations without
enumerating any other states.

The component has no directed path of length two. Assigning coefficient
one everywhere on it gives a two-term complex with matrix $1+T$, where
$T$ cyclically permutes six coordinates. This has rank five. Negating
one entry makes the rank six, since the two determinant terms now have
the same sign. Both choices satisfy square zero. These are algebraic
assignments on the actual arrow graph. This calculation gives no
geometric realization of a prescribed modification of instanton weights.
\end{example}

Throughout the combinatorial argument a \emph{label} means an entire
attaching circle of a specified color. A \emph{visit} records an individual
occurrence in a chart. Different visits of the same two labels can give
different crossings. The only coefficient hypotheses used in
Sections~\ref{sec:disk}--\ref{sec:cancel} are nonvanishing and opposite products on
the specified exhaustive squares for each of the two systems.

\section{Transport in an embedded disk}\label{sec:disk}

We first treat polygons supported in a single embedded disk.
Other coordinates of a state may be present in this disk. We will need
paths that move these coordinates temporarily, even when the prescribed
change affects only the corners of the disk.

Work with the abstract faces of the cut diagram, allowing boundary identifications unless a
disk is explicitly embedded. Give squares the Euclidean unit metric. A bigon tile is a
square modulo the central half-turn, preserving both colors. Let $W$ be a closed embedded
convex rectangle or bigon made of tiles. Euler measure counts its bigon tiles with weight
$1/2$ and square tiles with weight zero. Thus a rectangle has no bigon tiles. A bigon has
one, and taking the double cover branched at its center gives a disk tiled by squares with
four right corners.

In either square-tiled disk, four sectors meet at each interior vertex and two at each
straight boundary vertex. Development by continuation is single-valued by simple
connectivity and flatness. The boundary develops as four straight sides making four right
turns, hence traverses a rectangle once. The local degree is positive everywhere in the
interior, so the winding number gives exactly one preimage inside the rectangle and none
outside. Openness excludes interior points over the boundary. This gives an embedded
rectangular array. In the double the deck map is the half-turn about the central tile, so
both dimensions are odd.

Fix the state outside $W$ and the occupied individual row and column occurrences in $W$,
including its boundary. A \emph{block} consists of all states with these data. In a bigon
each occurrence downstairs is a pair of reflected lines, represented by its positive member.
A move supported in $W$ preserves the block because each moving side follows one occurrence.
Although unused occurrences may repeat labels, the occupied ones in each color have distinct
labels. Every bijection between the occupied rows and columns gives a state, with an
independent choice between two crossings for each matched pair in the bigon.

\subsection{Ranks and directed moves}

Order occupied rows upwards and columns to the right. List assigned columns by row as a
permutation $w$. In a double use indices $-k,\ldots,-1,1,\ldots,k$ on each axis with
$w(-i)=-w(i)$. Write $I$ for inversions of the whole list and $N_-$ for negative values on
positive rows. Set
$$
 L(w)=I\quad\text{in a rectangle},\qquad
 L(w)=(I+N_-)/2\quad\text{in a bigon}.
$$
The second number is integral by pairing reflected inversions except for the $N_-$ opposite pairs.

For $i<j$ let $t_{ij}$ swap positions $i,j$, also swapping $-j,-i$ in the double if the
pairs differ. For $w(i)<w(j)$ the rank strictly increases under this operation. The increase
is one exactly for an actual directed move in $W$.
\begin{itemize}
\item An ordinary swap adds $1+2m$ inversions, where $m$ counts points strictly inside the
box. Indeed each intervening entry between the two values adds two, and all other
intervening entries contribute zero change.
\item A swap of opposite positions adds $1+2m$ inversions in the centered box and increases
$N_-$ by one.
\item For a paired swap, if either axis interval misses zero the two closed boxes are
disjoint. The second interior count is unchanged by the first swap since their position or
value intervals are disjoint. When only the value intervals separate them, both moved values
stay outside the second interval. Thus $I$ increases by $2+4m$ and $N_-$ is unchanged. If
both intervals straddle zero, $N_-$ increases by two and each swap adds at least one inversion.
\end{itemize}
Decreasing pairs reverse these changes. In fact an embedded rectangle downstairs avoids the
branch tile by Euler measure and lifts in the double to two disjoint closed boxes. A bigon
lifts to a centered box. Conversely disjoint reflected boxes and centered boxes give
embedded polygons of the indicated types. Emptiness is exactly the zero interior count. The
increasing pair occupies the southwest and northeast corners, giving the stated direction.
See Figure~\ref{fig:double}.

\begin{figure}[!ht]
\centering
\includegraphics{figures/double.pdf}
\caption{The square-tiled double of a bigon. The half-turn about the cross
exchanges the two shaded boxes on the left and preserves the one on the
right. The quotients are a rectangle and a bigon, respectively. Solid
points are inputs and hollow points are outputs.}\label{fig:double}
\end{figure}

\begin{lemma}\label{lem:bru}
Within a block the integral cycle lattice of the graph of moves supported in $W$ has a basis
of exhaustive two-path squares. Transport in the block is path independent, including on
undirected walks.
\end{lemma}
\begin{proof}
A simple swap $s$ interchanges adjacent positive positions and their mirrors when present,
or the central adjacent pair $-1,1$ in a double. It changes $L$ by one in absolute value.
Call a state ascending or descending at $s$ according to whether the swap raises or lowers
$L$. Every nonidentity state has a descent, since otherwise its entire list is increasing.

Consider $\bmx\to\bmy=\bmx t_{ij}$ with $t_{ij}\ne s$. Then $s(i)<s(j)$ because
$s$ reverses only its
own adjacent pairs. The pair $s(i),s(j)$ in $\bmx s$ is increasing, and its swap gives $\bmy s$.
Thus $L(\bmy s)>L(\bmx s)$, even without knowing that this swap is empty. In particular a directed
edge cannot go from ascent to descent at $s$ unless it uses $s$ itself.

Choose one descent $s=s(\bmy)$ at each nonidentity $\bmy$. The edges $\bmy s\to
\bmy$ form a spanning
tree rooted at the identity. For any other incoming edge $\bmx\to \bmy$, the
state $\bmx$ must also
descend at $s$. Now $L(\bmy s)-L(\bmx s)=1$, so both paths below exist.
$$
 \mathbf u=\bmx s\longrightarrow \bmx\longrightarrow \bmy,\qquad
 \mathbf u\longrightarrow \mathbf z=\bmy s\longrightarrow \bmy .
$$
Every ambient directed path of length two between these endpoints has the same total domain
by injectivity of $C$. Positivity confines it to $W$, hence to this block. It must use $s$
since $\mathbf u$ ascends and $\bmy$ descends there. The position of that step
forces the intermediate
state to be $\bmx$ or $\mathbf z$.

Projection to non-tree edges identifies integral cycles with the free lattice on those
edges, by completing each with its unique tree path. Each displayed square has coefficient
one on its designated non-tree edge after orienting the cycle suitably. All its other
non-tree edges have smaller target rank. Hence the matrix is unitriangular over $\bbz$.
Equality of the two products of ratios on these squares proves the assertion.
\end{proof}

A \emph{virtual switch} is a change across a rectangle or bigon allowing interior occupied
points. Define its transport by any walk of actual moves inside that box with the specified
endpoints, available by Lemma~\ref{lem:bru}. It agrees with transport in any larger disk
containing it. Such switches are not new differential entries.

\section{Domains and transport along strips}\label{sec:strips}

The calculation in a single disk must be compatible with changing
assignments along an adjacent strip. The difficulty is that one strip
can pass through the same disk several times. We first describe the
partial order on the generators determined by nonnegative domains
in the union, keeping track of each visit separately.

A horizontal strip follows squares through opposite vertical edges, ending at exposed edges
or at bigon caps. Take an entire connected strip in that direction, with one port per bigon
and two per square. A cycle or a strip capped at both ends has periodic indicator. In fact
its corner vector is the sum of the oriented endpoints on the vertical sides, which cancel
in pairs. Independence rules this out. The same holds with colors reversed. This port
argument counts individual sides before identifying sectors. It excludes a single square
with its opposite sides identified, as well as a strip of two adjacent caps without
intervening squares.

Each side of each circle has a missing edge incidence. Indeed, if one whole side of a
horizontal circle were filled, trace its edge path with that side fixed. At a vertex the
preceding and following sectors on this side share a vertical edge, so belong to the same
strip. On an ordinary strip the two horizontal runs terminate at exposed vertical edges. On
a capped strip the horizontal edge of the cap joins the two runs into one path terminating
at the free end. In either case the path reaches an exposed edge, contradicting the two
required sectors there. Equivalently one can trace this path using the separate occurrences
in the abstract strip before any boundary identifications.

We use two kinds of horizontal strip $T$. With distinct horizontal labels it is an embedded
band. Along either path there is no backtrack. A repeated vertex would give the same
transverse edge, since the path follows one fixed side of a circle, forcing a cycle. The two
paths cannot intersect each other. With one cap the two horizontal runs join through the
horizontal cap edge into one nonbacktracking path on the returning label. At each
continuation the strip stays on a fixed side, including along that cap edge. A repeated
vertex would traverse the whole circle with this side filled, contradicting the missing
incidence just proved. This includes the case of an interval closed by an unfilled gap. All
vertices lie on these paths and the remaining edges are the successive transverse edges.
This proves embeddedness in both cases. A thin move in the first kind exchanges two assigned
points on different transverse edges. In the second it flips one assignment across its
transverse edge, using the segment to the cap. The moves are empty. We call the transverse
edges with assignments the short ends.

\subsection{Domains in disks joined by strips}\label{subsec:product}

We first prove a local result for a prescribed differential, which will give the strip
comparison used later. Let $V$ be a union of the following filled tiles, in any independent
nice diagram.
\begin{itemize}
\item Take finitely many pairwise disjoint closed embedded disks as in Section~\ref{sec:disk},
possibly of both types.
\item Add embedded strips, horizontal or vertical, ordinary with two distinct run labels or
capped. They need not be maximal in this paragraph. Parallel strips have disjoint closed
sets. Perpendicular strips can meet only in the disks.
\item In each disk a horizontal strip meets it in a union of complete closed bands between
consecutive geometric rows, across the whole width. These are called visits. Different
visits of this direction in the disk have disjoint row sets. In a double use the band
together with its reflection. The central band counts once and includes the cap. The
analogous conditions hold vertically.
\end{itemize}
A rung means an edge across the strip, vertical in a horizontal strip. A band here runs in
the specified color of the strip. In particular a noncentral visit is an interval of
successive rungs in the strip, with one end on each short side of the developed band. A
central visit runs from the cap to the boundary. A visit may use either longitudinal
direction. We allow repeated visits to the same disk. Global labels may recur on disjoint pieces.

\begin{prop}\label{prop:prod}
Two states are equivalent if there is a signed domain between
them supported on $V$. In each equivalence class, write
$\bmx\le\bmy$ if the domain from $\bmx$ to $\bmy$ is nonnegative.
Then this partially ordered set is a direct product of the
disk orders and some two-element chains, at most one per strip. Its Maslov drop is the
increase in the sum of disk ranks and binary coordinates. In particular, the directed graph
of actual arrows supported on $V$ is a Cartesian product of the disk graphs and single
arrows. This includes all intermediate states in any ambient directed path between the
endpoints of a supported positive domain.
\end{prop}

\begin{proof}
We first determine which points can move along a strip.
Consider a horizontal strip. Partition its rungs into the intervals of its visits and the
individual remaining rungs. For a visit take two sets of points, the two entire row
occurrences in the disk along this band. For a remaining rung take its two endpoints
separately. Call the two sets at one position its two slots. At a central visit there is
only one slot, the row occurrence downstairs obtained by identifying reflected rows. All
rungs of this visit, including the side of the central tile, are accounted for this way. A
slot contains at most one assignment. In the folded picture we count occupied points
downstairs throughout this calculation.

The corner equation for a signed domain fixes the following data.
\begin{enumerate}[label=(\roman*)]
\item the total occupation at each such position, summing its slots,
\item on an ordinary strip, the total in the slots of each longitudinal run separately,
\item the occupation of every individual disk row not in a horizontal visit.
\end{enumerate}
Indeed a disk tile has zero sum on every disk row. An exterior horizontal square has two
opposite coefficients on each rung and two opposite coefficients along each run. An exterior
cap has opposite coefficients on its sole rung. A rung meeting a disk belongs to a visit,
since the intersection consists of closed bands. For a vertical strip an exterior tile
contributes at a disk only on entire horizontal rungs, with zero sum in that row. No
exterior vertex off the disks is shared with another strip. These checks prove all three
assertions, including at corners of a disk. Transpose to obtain the column data. Points off
the union are fixed.

For an ordinary strip each run has total at most one. If both runs are occupied at different
positions there are two choices, obtained by exchanging which run is occupied at each. In
all other cases the occupied slots are determined. For a capped strip there is at most one
assignment on its returning label. If present at a two-slot position it may switch slots.
Otherwise there is no choice. Thus the undetermined data are separate bits. In particular a
run label used elsewhere cannot also be assigned a free choice on this strip. Even if two
parallel strips use the same global label on different segments, the initial assignment
fixes on which segment it is used. This is why the run totals are taken separately on each
strip. Switching a bit preserves the multiset of occupied global labels of its color.

We show that all choices of these bits can be realized.
A change of one horizontal bit is the thin exchange between the two assigned rungs or the
flip from the assigned rung to the cap. The two positions for an exchange are disjoint
intervals in the longitudinal order, and the flip starts outside the central visit if one
exists. Consequently its direction is fixed by the occupied runs and their order,
independently of the exact rungs. Call the source bit zero and the target bit one. The
change uses at least one tile exterior to the disks, since otherwise the two rungs, or the
rung and cap, would lie in a single visit. The set of exterior tiles it uses consists of the
fixed part outside the disks between the prescribed positions, or on the way to the cap.
Here and below the tiles between two consecutive rungs include the tile bounded by those rungs.

Within a noncentral visit the change moves an occupied row to its vacant neighbor, keeping
its column. In a double the move on the reflected band is the reflected move. No active row
passes another or changes half-axis. In a central visit the row itself is never switched. A
vertical change has the corresponding description with columns. Even at a point moved by
both changes the two replacements just change its two coordinates, preserving its sign in
the double. Outside the disks the changes are on separate rungs of disjoint pieces. This
proves that every choice is realized, and that we can identify the occupied row and column
lists across the choices in order. Occupied global labels in each state are used once, as
each change is an actual thin arrow in one direction. All matchings in each disk block are
then available independently. The disk trees and these thin moves realize every assignment
consistent with the invariants. Conversely they give signed domains, so there are no further
restrictions.

We next determine when the domain between two such states is nonnegative.
Connect two such states first by the necessary bit changes, then by paths in the final disk
blocks. Independence makes the signed sum along this path the unique domain. Its exterior
part on each changed strip is a nonempty indicator with the sign of the bit change, disjoint
there from every other strip. Thus a nonnegative domain can only increase bits.

In a disk let $R_w(i,j)$ count points of the assignment $w$ in the first $i$ occupied rows
and first $j$ occupied columns, ordered upwards and rightwards. In a double use the full
reflected permutation. The coefficient of an internal domain from $w$ to $w'$ in the gap
after these rows and columns is
$$
                         R_w(i,j)-R_{w'}(i,j).
$$
Sum the corner equation from the southwest, extending the array by zero beyond the box. This
gives the formula at every tile, also at inactive levels. In the double the two reflected
values agree by equal margins, and lifting a domain gives the same corner equation at each
lifted vertex, including around the central tile.

These differences can still be read in the \emph{total} domain. For each internal gap of the
ordered active row list choose a geometric row gap separating the same two groups of points
throughout the changes and outside all bands of the changing horizontal strips. To see
existence, group the two rows of every noncentral visit of a changing strip together. Such a
group has at most one active row. Leave other rows single, except that a central band of a
changing strip has no active row and its two reflected rows can also be grouped together.
These groups are disjoint consecutive intervals in the developed list. A gap between active
groups is therefore available. Repeat independently for columns. At the intersection of the
two chosen gaps the tile receives no contribution from any bit change. Thus all internal
rank differences are nonnegative if the total domain is. The outer rank differences are
zero. Conversely, if the bits only increase and each disk difference is nonnegative, the bit
changes have nonnegative arrays, and the internal remainder is nonnegative by the rank
formula, even though its tree path may use backward steps. This proves the product order.

It remains to compute the Maslov index.
The disk trees change rank and Maslov height oppositely by one per step, and the same is
true for a bit change and its binary coordinate. Additivity proves the index statement,
including for signed paths. Each nonconstant positive disk difference has positive integer
index by the Euler and point formula, since some occupied corner changes. So a positive
domain of index one changes exactly one factor. Within a disk it is an actual arrow by the
positive index-one classification, and a single bit change already is an actual arrow.
Conversely all those arrows are available. Finally any ambient directed path with these
fixed endpoints has the unique total domain. Positivity confines every step to its support.
\end{proof}

\begin{prop}\label{prop:prodgauge}
In each class of Proposition~\ref{prop:prod} the integral cycle lattice has a basis of exhaustive
two-path square boundaries. Two systems with opposite products on these squares are
diagonally equivalent there.
\end{prop}
\begin{proof}
Use the disk bases of Lemma~\ref{lem:bru} and commuting squares in two different factors. For a
mixed square a length-two path must change each of the two specified factors, with no other
change, so there are exactly the two intermediates. No ambient path can leave $V$. For a
disk square the other factors cannot change along a directed path returning to their initial
coordinates.

We prove the assertion about the integral basis by induction on the number of
factors. In a product $X\times Y$ choose rooted
spanning trees in each, using all copies of the $X$ tree and the $Y$ tree over the root of
$X$ as a spanning tree. Keep the $X$ basis in each copy and the $Y$ basis over the root of
$X$. For each edge of $Y$ and each nonroot $x$ use the mixed square on that edge and the
parent edge of $x$. Project to non-tree edges. After the two sets of internal bases, the
remaining coordinates are copies of $Y$ edges at nonroot vertices of $X$. Each mixed square
has coefficient one up to sign at its own coordinate, with at most the parent copy earlier
in order of tree depth. This is integral triangular elimination. Iterating proves the
assertion. The assertion about the change of basis follows from
Proposition~\ref{prop:criterion}.
\end{proof}

\subsection{Application to a single maximal strip}

\begin{lemma}\label{lem:pair}
Let $T$ be a maximal horizontal strip of one of the two embedded types above, and let $W$ be
an embedded disk as in Section~\ref{sec:disk}. Suppose either its horizontal boundary labels are
disjoint from those of $T$, or $T$ has distinct labels and, at every shared horizontal
boundary occurrence, the first full band inside $W$ there belongs to $T$. Suppose the
assigned points of the strip labels are in $T$ and give a thin move $g$. If $\bmx,\bmy$ are in one
$W$ block, then the strip moves remain available throughout that block and
$$
 t_W(\bmx,\bmy)t(\bmy,g\bmy)=t(\bmx,g\bmx)t_W(g\bmx,g\bmy).
$$
Here $t_W$ denotes transport inside a block. In particular an exchange of strip names can
compare two different boxes in the disk.
\end{lemma}
\begin{proof}
We first describe $W\cap T$.
Call the transverse edges of $T$ rungs. They are linearly ordered and each vertex of the
strip is incident to just one of them. Cut $W$ into closed bands between consecutive
geometric rows, including unused rows. In a double count reflected bands once. The central
band runs from the cap to the vertical boundary downstairs.

At any vertex of $T$ lying in $W$ the unique rung of $T$ there lies in $W$. At an interior
or straight vertical boundary vertex both vertical germs are present. At a horizontal
boundary vertex, including a corner, the shared horizontal label forces the inward band by
hypothesis, supplying that rung. Now the band of $W$ containing this rung as a vertical
subdivision edge belongs wholly to $T$. Indeed start with the incident tiles in the band and
follow vertical edges in both directions, using maximality of $T$. This applies also when
the rung is a boundary edge. Any common edge or tile has common vertices. For a common
horizontal edge the adjacent band just found contains the edge, by the straight row in $W$
and uniqueness of the run in $T$. Thus the full intersection is a union of such bands,
called visits.

Two different visits have disjoint closed row sets, since a shared row would have two
distinct incident strip rungs at a vertex. Their rung intervals in $T$ are disjoint by
unique continuation. A noncentral visit in a double consists of two adjacent positive rows
and their reflections. A central visit requires a cap, but other visits on the same strip
are allowed.

We now apply Proposition~\ref{prop:prod} to the single disk and this strip. If
the exchange has both
ends in the same visit or the flip starts in the central visit, it is internal throughout
the block. The row occurrences determining this case are fixed, and the two occupied points
of an exchange have distinct column labels. Lemma~\ref{lem:bru} gives the stated identity.

Otherwise there is one free bit. Its two values give precisely the two disk blocks related
by $g$. The row replacement on each selected visit keeps the signed column unchanged in the
ordered lists. The $g$ arrows have a common direction and exhaust all exterior arrows on
this class. Every tree edge in the first block gives a mixed square with its counterpart in
the other block. The product description shows that these squares are exhaustive in the
ambient diagram, even if the thin arrow traverses other visits. Their ratio identities give
the formula on the internal tree edges, and hence on arbitrary paths by Lemma~\ref{lem:bru}.
Inverting the identities handles either direction of the bit. The two internal disk bases
and these tree squares form the integral basis of Proposition~\ref{prop:prodgauge} with a single
binary factor.
\end{proof}

In particular a thin switch commutes in transport with a virtual switch on disjoint moving
labels. Use the latter box for $W$. The thin switch leaves its designated corners unchanged,
even if some spectators move. The paired endpoints still differ by that same switch. All
statements transpose by interchanging colors, reversing all arrows if necessary. These bases
concern the indicated subgraphs. We make no assertion that their union spans all cycles in
the ambient graph.

\section{Two enlargements of a nice diagram}\label{sec:enlarge}

We construct two nice diagrams $P$ and $J$ with inclusions
$$
 \states(H)\longrightarrow\states(P)\longrightarrow\states(J),
 \qquad \bmx\longmapsto\bmx F_0\longmapsto\bmx F_0F_1=\bmx F.
$$
Here $F_0$ and $F_1$ are fixed matchings of the circles added at
the respective steps. The first enlargement separates the occurrences
of an attaching circle along a strip. The second provides several
representatives of each assignment. At each step we specify the
filled boundary circuits, since filling an additional circuit
could introduce a periodic domain.

\subsection{Ribbons and the corner map}

Suppose that $H$ admits a matching. Take a regular
neighborhood of the attaching circles, retaining all filled
faces. We call the result the ribbon diagram, following
\cite[Section~2.2]{BLSY}. To obtain it by product cuts,
truncate a small collar of the graph in each exterior
region. Of the remaining boundary circles call those from the
Heegaard boundary old and the others new. There is at least
one old circle. Join the old circles by disjoint arcs forming
a tree and cut the genus by pairs of arcs based on the
resulting old boundary. In the planar surface cut between
successive holes by arcs based on this boundary so as to
leave one annulus per new circle. These cuts can all be
taken with ends on the original old boundary, by using
parallel copies along the earlier cuts. Regions without new
circles give product components.

Each cutting arc times the interval is a product disk
disjoint from the attaching annuli. Its bound is zero.
The inverse operation attaches a contact one-handle, so
the sutured instanton group is unchanged
\cite[Proposition~4.7(5),(6)]{TY}. On a disjoint union of
balanced components we use the tensor product formula
\cite[Proposition~6.5 and Section~7.5]{KM}. To recall the
instanton argument, take a nonseparating circle in each
of two auxiliary surfaces, fixed by the corresponding
gluing, and cut and cross-glue their product tori.
This joins the two auxiliary surfaces and gives a closure
of the union. Choose the auxiliary bundle curves dual to
the cutting circles so that excision is odd on the tori.
Here one can arrange that only the first input has a
transverse bundle circle, so the output has one such
circle. We recall why this is allowed. Arrange that the
gluing is the identity on a spare handle supporting a
pair of dual curves. Use the first curve in the bundle
and cut on the product torus of the second. Excision
with $S^1\times T^2$ carrying the same pair and one
transverse circle replaces the cut tube by another
product tube and adds a transverse circle. The extra
factor contributes a line and the torus contributes
zero to the surface eigenvalue
\cite[Theorem~7.7 and Propositions~7.8--7.9]{KM}.
Thus adding the transverse circle does not change the
top summand. With this circle present one can remove
the auxiliary bundle curve by excision along the
distinguished surface \cite[Section~7.4]{KM}. For the
two-input excision the distinguished surfaces are cut
and joined along the same circles. Their Euler
characteristics add, so their top summands correspond
by the surface bound and additivity of the operators.
This gives the tensor product assertion.
In particular a product component contributes a line.

The ribbon retains every edge and cyclic order, including
unused edges. Its filled faces are the original bigons
and squares. We describe the
two new surfaces by specifying a square at each
crossing, with the cyclic order of the attaching curves. We join
these squares by oriented bands and cap the indicated boundary
components by disks. When we call a curve an \emph{interval}, we
close it by a single unfilled edge containing no further crossing.
In particular, we need not embed either of the new surfaces in
the original Heegaard surface. Each tile below uses the indicated consecutive edges
with the specified local sectors, so traces a boundary circuit of this ribbon. Only the
corresponding sectors get filled.

Every circle has a crossing, and on each connected
component of its intersection graph the label counts of the two colors agree. We work on one
such component. Components without curves give product factors. A filled region of the nice
diagram is a disk before boundary identifications. Drilling it once leaves a collar, so no
additional cuts are necessary there. The exterior cuts
preserve the domain arrays since all coefficients on the exterior are zero. In particular
the domain criterion for the original relative $\Spin$ classes, and the index of each
domain, are unchanged.

We recall the handle decomposition of the drilled manifold.
Let $V$ be the labels, $E$ the crossings, $B$ the filled circuits, and $X$ the manifold
drilled once per filled circuit. The balls and one-handles
described in Section~\ref{subsec:balls} give the
bipartite graph on $V$ with edges $E$. Filling attaches one two-handle per circuit. In
compatible orientations the chain complex of this handle presentation is
$$
  0\longrightarrow\bbz^B\xrightarrow{C}\bbz^E
   \xrightarrow{\bd}\bbz^V\longrightarrow0,
$$
where $\bd$ is graph incidence. Indeed orient all crossing handles from the $\alpha$
ball to the $\beta$ ball. A circuit passes between these balls at each corner. The direction
is determined by whether it turns from $\alpha$ to $\beta$ or from $\beta$ to $\alpha$,
giving the two signs in the corner sum. Orient the attaching loops to give output minus
input. Count every visit, even to a repeated crossing. Thus $H_2=\ker C$ and
$H_1=\ker\bd/\im C$. In $H_1(X;\bbz)=\ker\bd$ the face meridians are
the columns up to orientation. Independence does not imply a primitive span.

An independent set of filled circuits gives a balanced diagram whenever the two label counts
agree on each component. At least one circuit per component remains unfilled, since filling
all would give the constant periodic array. A component obtained by cutting along either one
color and missing the surface boundary would give a nonzero periodic indicator. Indeed its
region coefficients have jumps only along whole circles of that color. Thus every component
of either compressed surface meets the sutures. The same checks work after omitting any
fillings. Each connected manifold so obtained has connected boundary by the surjection
$H_3(M,\bd M;\bbz)\to H_2(\bd M;\bbz)$ and is strongly balanced.

\subsection{The diagram \texorpdfstring{$P$}{P}}

Through each square strip draw parallel lines at its two third points, continuing through
common edges. Do this in both directions. At a bigon use the doubled square, so the two runs
of a capped strip join into one interval there. By Section~\ref{sec:strips} each
strip has two free
ends or a cap and a free end. No tile or intervening transverse edge repeats along its
chain. In particular the offsets can be defined without any global choice of left and right.
Pair the two third points in order across each square, and at the cap join them by the
single quotient arc. These pairings are intrinsic under reversal of a chart. Thus the two
offsets are embedded on an ordinary strip and the joined offset is embedded on a capped one,
even if the old sides revisit a label. Keep the old lines and the new crossings. A bigon
subdivides into four squares and a central bigon. A square subdivides into nine squares. All
small tiles are embedded. Each touches at most one old corner, third points on one edge are
distinct, and opposite edges of one old square cannot be the same edge by the strip test.
Two adjacent edges have different colors. For a bigon the two original vertices are distinct
by independence, and the noncentral small squares in its double are disjoint from their
respective mates.

Extend the middle third at each free end by one exterior square with a new transverse
interval on its far side. Orient the square so that it traverses the common edge oppositely
to its filled neighbor. Its other three sides occupy the continuations of the two offset
arcs and the intervening transverse segment. Close each resulting interval by a fresh ribbon
edge on which neither side is filled. These edges are attached to the unused end germs. The
two sides of each new square incident to an old edge use only the new third points, so the
attachments impose no condition on other visits to an old vertex. On an ordinary strip
assign one parallel line to that transverse interval at one end and the other line to the
interval at the opposite end. On a capped strip assign its one returning line to the single
transverse interval at one of the two new crossings. Every additional label is thus used
exactly once by a matching $F_0$ away from the closed original faces. Each new line closes
by its own gap. Edges with neither side filled stay unchanged. In a periodic array the jump
on every new label vanishes by its gap. The outside squares consequently have zero
coefficient and the array descends to an old periodic array. This proves independence of $P$.

Figure~\ref{fig:cap} illustrates the construction at a cap.
\begin{figure}[!ht]
\centering
\includegraphics{figures/cap.pdf}
\caption{The two runs of the returning offset join at the cap.
The exterior square extends the middle third at the free end.
Of the two new crossings, the marked one belongs to $F_0$.
Vertical offsets are omitted.}\label{fig:cap}
\end{figure}

\begin{lemma}\label{lem:rungs}
Take an edge of a filled tile of $P$. If its endpoint labels of the other color are
distinct, its entire transverse strip is an embedded band with two exposed ends. If they
agree, they are two visits of one new interval. The transverse strip has one cap and one
free end, and the portion from the edge to the cap is an embedded thin bigon.
\end{lemma}
\begin{proof}
Use a vertical edge for definiteness. In an old square, the horizontal levels met by a
vertical line in the subdivision have types old, offset, offset, old, in this order. The
same list holds in the doubled bigon. On an old vertical edge use the identical subdivision,
and on the exterior continuation use its middle pair. The only other new vertical edges, on
the sides of an exterior square attached to a horizontal edge, connect an old horizontal to
the new transverse level. Thus equal labels occur only for the middle pair of a capped
strip. The paired runs extend to one end square and back through the central bigon, even
when there are no old squares on the strip. The tiles along this middle band have no other
exits across their vertical edges. Its joined horizontal boundary is a subinterval of the
returning label. For distinct labels, a cap is impossible since it would join them. Apply
the embeddedness argument of Section~\ref{sec:strips} in both cases. This works
independently in both
directions at a square where both pairs of opposite labels agree.
\end{proof}

\subsection{Parallel copies and the diagram \texorpdfstring{$J$}{J}}

Put $N=\#\{\text{crossings of }P\}$ and fix an even $b\ge 2N+2$. Allocate also the seed
inputs of Section~\ref{sec:cancel} as explained there, or simply take $b=2N^2+2N+2$ everywhere.
Replace each label of $P$ by an ordered bundle of parallel members including itself. At each
missing quadrant of each crossing of $P$ allocate at least $b$ pairs of new members, one of
each color on the indicated sides, using fresh members for every pair. The total allocated
on each side specifies its size. Both sides have at least $b$ members by the missing
incidences on circles and by the gaps on intervals. Each crossing becomes a full rectangular
grid of its two bundles. Match the allocated members at their indicated grids to give $F_1$,
with the placement below. Every such point is strictly outside the closed faces of $P$, and
every new member is used once.

More explicitly thicken a whole old circle in an annular neighborhood and a new interval
along its entire visited length, ending at the outer edges of its endpoint grids. Use narrow
neighborhoods, disjoint off the crossing grids. Connect successive grids along each
continued edge with a band between the extreme offsets. Do this even on unused old edges.
Keep each grid and all these bands filled initially, leaving interval closing gaps unfilled.
Within each filled face of $P$ the remaining middle portion is one tile. For a bigon use the
reflected offsets in its double and retain the middle quotient bigon. The remaining portions
of unfilled faces stay unfilled. Longitudinal order of visits is unchanged on every copy. To
see that these prescriptions are compatible, use the two ends of each oriented edge as
separate germs, even on a loop edge. Their grids are connected in the order given by the
normal coordinate along the edge. Each grid quadrant and each band side has a specified
local sector. At a filled face the remaining middle tile abuts exactly these inner sides in
order. On the doubled bigon the inward lists on reflected sides are carried into each other
by the half-turn. On an interval an endpoint uses its whole grid, then each member closes by
its own unfilled edge. This describes oriented ribbon incidences, with each prescribed side
used once and opposite directions on a shared edge.

On each side of a whole old circle select one edge witnessing the missing incidence on that
side. Leave unfilled the entire stack of little tiles between the original and the outermost
member on that side over the middle segment of this edge, between its two endpoint grids.
The two sides may use different edges. The operations for the opposite color are outside
these middle segments. Each neighboring pair of members now bounds one linear strip through
all its assigned positions. Its only interruption on a circle is the one omitted tile. Every
transverse edge there joins the two neighboring members at the identical grid position. For
intervals there is only the closing gap. No omission meets the interiors of the subdivided
faces of $P$. In particular the cuts are between grids, including on a loop edge whose two
end grids are the same. After the cut the band contains every transverse position exactly
once and in the same order on its two levels. The end positions are distinct since every
opposite bundle has more than one member. This verifies the actual strip used for the member
transpositions below.

A periodic array on $J$ has zero jump along every added member. For intervals use the gap.
On a circle every added member has the omitted position on its side with both incident
coefficients zero, since beyond the last member that sector was unfilled. The array is thus
constant on each old face of $P$. In an old unfilled sector follow the small grid quadrant
out across the added members to the unfilled part. In an exterior middle band do the same
across its parallel levels. All exterior coefficients vanish. The array descends to $P$ and
vanishes. Thus $J$ is independent, nice and balanced. Write $U$ for precisely the fine tiles
of $J$ inside the original filled faces of $H$. All points of $F=F_0\cup F_1$ are off the
closed union of $U$.

\subsection{Exterior matchings and descent}

Choose the number allocated at each missing quadrant even and at least $b$. At each point of
$F_0$ add one more pair in one of its missing quadrants, on the two members immediately
adjacent to the center. Indeed each such point is at the far edge of an exterior end square,
and its two labels are new intervals of $P$. No member is required to be immediately
adjacent twice since $F_0$ is a matching. The center and this extra pair form a diagonal of
a single grid tile. All four vertices of that tile miss the closed original subdivision
since the entire grid at this point misses it.

In each bundle put the remaining allocations for each quadrant consecutively on their
indicated side. Split the even list at each quadrant into neighboring pairs on each axis and
match these two-member groups bijectively. In each resulting two-by-two grid of points use
one diagonal for $F_1$. It bounds one tile strictly within the missing quadrant. This
includes no center. Together with the extra pairs just specified this finishes $F_1$.

Thus there are pairwise vertex-disjoint exterior tiles $R_1,\ldots,R_l$ whose two rows and
two columns, over all tiles, partition the new labels of the respective colors relative to
$H$. They are grid tiles so no cut over the middle of an edge affects them. Their closed
sets miss the closed union of $U$. The matching $F=F_0\cup F_1$ consists of one diagonal per
tile. Write $G$ for the opposite choices on every tile. Only $F$ is needed for the count
argument. The other choices will allow us to compare total complexes before determining
grading origins.

\begin{lemma}\label{lem:descent}
For the specific enlargements $H\to P\to J$, use coefficients in any abelian group $A$. If
the corner vector of an array on $J$ is supported on the original crossings, the array is
the subdivision of a unique array on $H$, extended by zero outside $U$. The same holds at
each separate step. The graph inclusions, sending old edges to their central crossings,
induce integral isomorphisms
$$
                   H_1(M_H)\ \cong\ H_1(M_P)\ \cong\ H_1(M_J)
$$
for the ribbon manifolds. For the partial filling with just $U$, the old summand has a free
complement on the omitted face meridians.
\end{lemma}
\begin{proof}
At the second step the corner equation is homogeneous at every crossing involving a newly
added member. Hence the jump across each such member is constant, regardless of the
equations at the retained crossings. Its gap or its omitted stack makes the jump zero.
Inside each tile of $P$ this identifies the coefficients throughout the tile. In the
exterior cross the added levels toward the unfilled sector, first in a grid quadrant or over
a middle edge band. All these coefficients vanish. The descended array has exactly the
prescribed corners on $P$. At the first step use the same argument with the closing gaps. In
an end square use its far transverse interval, which has zero jump and unfilled far side.
Conversely a subdivided array has the same corner sums at the original crossings and zero at
each new one by continuity across an added line. Every old disk has descendants. This proves
uniqueness and also works for signed and finite coefficients.

For one step, include the graph and send each filled face to the sum of its descendants.
This is a chain inclusion in the presentation above. Its quotient is degreewise free since
the sums have disjoint nonempty supports and unit coefficients. Over every field the
quotient has zero $H_2$ by descent with prescribed old corners. It has zero $H_0$ by
connectivity. We check that its Euler characteristic vanishes, writing the increments in
labels, crossings and faces as $\Delta V,\Delta E,\Delta B$.

For $P$, let $s,t,e,h$ count old squares, bigons, edges with at least one filled side and
edges with exactly one filled side, respectively. Thus $2e=4s+2t+h$. The strips give $h$ new
longitudinal lines in total, two per ordinary strip and one per capped strip. Each of the
$h$ end squares gives a transverse label. Hence
$$
 \Delta V=2h,\qquad \Delta E=2e+4s+2t+2h,\qquad \Delta B=8s+4t+h .
$$
For $J$, a crossing with bundle sizes $a,b'$ adds $ab'-1$ crossings and $(a-1)(b'-1)$ grid
squares, giving difference $(a-1)+(b'-1)$. A label of size $m$ with $d$ crossing visits
contributes $(d-1)(m-1)$ band tiles by the gap or the single omission for each neighboring
pair. Each old tile contributes one middle tile. Thus $\Delta E-\Delta B=\sum(m-1)=\Delta V$
also in this step. The quotient is therefore acyclic over every field and hence integrally
by finite generation and universal coefficients. This proves both isomorphisms, including on
torsion.

The partial presentation contains the same image of the old chains. Filling the remaining
faces induces an isomorphism on that old image in homology by the full result. Its kernel is
freely generated by the omitted columns modulo those of $U$, by integral independence. This
gives the claimed splitting.
\end{proof}

\section{From parallel circles to multiplicities}\label{sec:members}

In this section and the next one we compare two systems of coefficients on $J$.
We call the diagram $P$ \emph{coarse} and the diagram $J$
\emph{fine}. A circle of $P$ has become a bundle of circles in $J$,
whose individual members are ordered in the normal direction.
For each intersection point $p$ of $P$, let $n_p$ be the number
of coordinates of a generator of $J$ which lie over $p$. We first
compare generators with the same multiplicities $n_p$. We then
show that the transport for a switch is determined by these
multiplicities and the switch in $P$.

\subsection{Generators with the same multiplicities}

In $J$ record an assignment by a triple $(p,r,c)$ with $p$ an individual crossing of $P$ and
$r,c$ the chosen members of its two bundles. Each member occurs once. Swapping neighboring
names in one bundle changes just that coordinate in the triples. This is an undirected step
along an actual arrow. Indeed its assigned transverse positions are distinct because their
opposite members are different. Both positions belong to the single strip of this
neighboring pair constructed in Section~\ref{sec:enlarge}, even when that strip
has been cut on a circle.

\begin{lemma}\label{lem:normal}
Consider the graph of neighboring swaps, counting coincident edges once. Its components are
the count vectors $(n_p)$, where $n_p$ counts assignments at $p$. In each component the
integral cycle lattice has a basis of squares and six-cycles. Each square is an exhaustive
two-path relation of Lemma~\ref{lem:pair}, and each six-cycle splits along an actual arrow into
two such relations. In particular there is a gauge in which every neighboring swap has
transport one.
\end{lemma}

\begin{proof}
We define an integer-valued function on the generators in a fiber.
In each bundle separately choose any total order of its incident crossings of $P$,
distinguishing repeated visits to the same opposite bundle. Read the word of these crossings
in member order. At each grid $p$ the assigned pairs match the used rows to the used
columns, both in their own member orders. Write $\pi_p$ for the resulting permutation of
$n_p$ places. Set
$$
 R=\sum_{\text{bundles }B}\operatorname{inv}(\text{word of }B)
                 +\sum_p\operatorname{inv}(\pi_p).
$$
This is an auxiliary integer on vertices. The directions of actual differential entries play
no role in sorting.

A neighboring swap at different grids changes just the one word inversion. The order of used
members within either grid is unchanged. At a single grid the words stay fixed, and exactly
one inversion of $\pi_p$ changes. For the column version use
$\operatorname{inv}(\pi_p^{-1})=\operatorname{inv}(\pi_p)$. Thus every edge changes $R$ by
one in absolute value. Along one bundle the descents are the adjacent inversions of the keys
$$
       (\text{grid in the chosen order},\ \text{opposite member within that grid}).
$$
If no descent is available then all words are sorted and, in each resulting contiguous group
of rows, the paired columns increase. This describes a unique state at fixed counts. Sorting
connects every state to this root.

We use this function to choose a spanning tree.
Choose one downward edge at each nonroot state as its parent edge. Compare it with any other
downward edge. Choose a swap representing each. If they use neighboring gaps of the same
bundle, the three keys decrease strictly. The two orders of sorting this triple by three
swaps give a six-cycle with the same bottom state. All steps on both descending
paths decrease $R$.

Otherwise the two swaps commute as renamings. They remain descents after each other. This is
immediate for disjoint positions in the same color. For opposite colors a swap cannot change
a grid key, and can reverse a tie comparison only if it exchanges the very two opposite
members being compared at one grid. In that case both swaps use the identical little square,
so they were the same edge. For distinct edges we thus have a four-cycle with both paths
descending. This includes two common assignments at \emph{different} grids.

Every cycle just chosen uses the specified nonparent edge once, the parent edge at the same
peak, and otherwise edges with strictly lower upper endpoint rank. Projection to nonparent
edges gives a unitriangular matrix over $\bbz$. Hence these cycles form a basis. The same
ordering permits path reduction, replacing a nonparent edge by the complementary path and
proceeding to lower ranks. It remains to express each of these cycles in terms of
exhaustive squares.

First consider the four-cycles.
For two swaps $g,h$ with no common assignment, use the thin box of $h$ for $W$ and the full
strip of $g$ for $T$. The boundary labels parallel to $T$ are disjoint from its runs. The
only assignments in $W$ are the two of $h$, since it is one level thick. The $g$ step is
exterior. Hence both blocks in Lemma~\ref{lem:pair} have two states and the one tree edge gives
precisely this square.

For a horizontal $g$ and vertical $h$ sharing assignments, take the interval hull of the two
$h$ boxes before and after $g$ in the cut vertical strip. An affected end changes by one
position inside its own grid, never across the cut. With one shared assignment the other end
lies on neither row of $g$. With two shared assignments at different grids the two little
end intervals are disjoint in the strip. The case of both at one grid has already been
removed as equality of edges. Thus every affected horizontal boundary of the hull has the
$g$ band immediately inside across the full width. The two extreme rows may bear the same
name at different visits. Only the smaller boxes need two distinct assigned rows.

The hull still contains just the two assigned points on the two columns of $h$. The $g$ move
is exterior because one end is outside, or its two ends lie in different visits. Hence the
pairing lemma again contributes one tree square. In both cases it supplies the direction and
exhaustiveness in the full graph. There is no assumption that the downward sorting paths are
directed paths of the differential.

We now consider the six-cycles.
Let $g,h$ act on three consecutive members. Along their common longitudinal order pick a gap
$AB$ between two of their three assigned positions avoiding the third position $C$ and both
band cuts. On a circle there are three gaps and at most two cuts. On an interval use
consecutive positions. Use the vertex $A,C,B$ of the six-cycle in member order, regardless
of which vertex was the sorting peak. The height-two box $W$ across $AB$ is filled and
embedded. Its two bands share just the middle run there, and no position repeats. The outer
exchange $A,C,B\longleftrightarrow B,C,A$ is an actual arrow in one direction, since $C$ is
outside and the three members are all accounted for. See Figure~\ref{fig:braid}.

\begin{figure}[!ht]
\centering
\includegraphics{figures/braid.pdf}
\caption{Read from bottom to top, the solid points give $ACB$. The exchange
in $W$ gives $BCA$, fixing the point at $C$ and avoiding both cuts.
Its dashed edge divides the six-cycle into two squares.}\label{fig:braid}
\end{figure}

For $g$ the first band is inward at the shared boundary of $W$. The step is exterior because
of $C$. The block on the two outer members has just the two states of this exchange. Its
paired block has the $h$ exchange across $AB$. Thus one exhaustive square equates the chord
to the three-step walk $ghg$ in traversal order. Using the other band in the same way
equates it to $hgh$. The two squares have the chord with opposite signs when summed around
the six-cycle. The argument also applies with colors reversed. It uses no interchange of
coefficient factors.

All basis cycles now have unit transport. Take the product of the ratios from the sorted
root along the parent tree to each state. These vertex values give the desired simultaneous
gauge on all neighboring edges, without a freeness assumption on the action of the
permutation groups.
\end{proof}

\subsection{Switches on counts}

A rectangle in $P$ replaces one assigned unit at each of two opposite corners by one at each
of the other two. A bigon transfers one unit from one corner to the other. Allow either
direction and use closed embedded disks. The two opposite sides of a rectangle can carry the
same coarse label. These are operations on counts. The fine switches defining their
transport use distinct members on distinct moving occurrences, and may be virtual in the
sense of Section~\ref{sec:disk}.

\begin{lemma}\label{lem:lift}
After the change of basis in Lemma~\ref{lem:normal}, an embedded coarse rectangle
or bigon $S$ in $P$ gives
well-defined transport on counts whenever the prescribed input units are present. It can be
computed inside the subdivision of \emph{any} embedded coarse disk $W$ containing $S$, using
any representatives of those units there on the prescribed visits. The chosen fine levels
need not be inward relative to $S$. Take $W=S$ for the definition.
\end{lemma}
\begin{proof}
We first describe the subdivision of $W$.
In the developed array of $W$, using its double for a bigon, each horizontal line is
replaced by a consecutive list of fine levels. For a boundary occurrence use the inward list
including the original. For an internal occurrence use the whole bundle. The same holds
vertically. Indeed the transverse grids include all their positions, no band omission enters
a filled side, and on an interior segment both sides are filled. The order along one
occurrence is fixed up to reversal of the whole list. In a double the list on the reflected
line is the reflection of this list, with the very same names. Each expanded list lies on
the same open half-axis as its original line, since the central fine tile is between the two
innermost lists.

Take representatives of the two input units of a rectangle, or the one unit of a bigon, in
the indicated lists. Use distinct actual members in each color for distinct pairs. They
determine the corresponding virtual switch in the fine disk. For a rectangle in a bigon,
lift the coarse rectangle to one of its two boxes. Its row interval or column interval is
strictly on one side of zero. This remains true even after expanding both ends to their
\emph{whole} available lists. Thus any fine box and its reflected mate are disjoint, and
both output corners are in the required grids. For a bigon the lift is centered, since a
sub-bigon contains the unique branch tile. In particular the two opposite lifted rows of a
flip are never independent names.

We first compare two lifts differing by a single transposition.
Apply a neighboring transposition $g$ in a row bundle to both endpoints of a switch, keeping
the two placements of each moving level in the same available list. Take the rectangular
hull of the old and new boxes, or the larger centered box for a flip. For a rectangular
switch in a bigon use the same lift throughout. The preceding half-axis test applies to the
entire hull, even when the two moving rows are on opposite sides of zero and it is the
column interval that separates the boxes.

The strip between the two neighboring names contains every assigned transverse position and
is maximal by the gap or omission in Section~\ref{sec:enlarge}. To check
Lemma~\ref{lem:pair}, consider a
horizontal boundary of the hull on either name. It is an extreme among the old and new
positions of a moving row. Its mate is an adjacent fine level in the same visit, lying
inward because the boundary is extreme. The whole band between them across the hull is
present by the list description. This includes an exchange of the positions of both bounding
rows and the case of the same extreme name on different visits. For a centered box check the
two reflected sides together. If neither boundary uses these names the disjoint-boundary
hypothesis applies directly.

Consequently the two switch transports agree. Indeed their endpoints are paired by $g$ in
the hull, both $g$ steps have normalized transport one, and the hull computes both
transports by Lemma~\ref{lem:bru}. A spectator changed by $g$ can be outside the hull. The
column argument is the transpose.

We show that these transpositions suffice.
Distinguish the input pairs and align the other pairs of the two configurations arbitrarily
within each grid. In a bundle the distinguished pairs request at most two member positions.
Their lists in bundle order are full, prefixes through the original member, or suffixes
starting there. Any two allowed placements are connected by neighboring transpositions
keeping the restrictions. With no restricted pair all permutations are available. With one
restricted pair put it at its end and permute the rest on the remaining interval, including
any unrestricted distinguished pair. For two restrictions at the same end put the two names
at that end in a fixed order. For opposite restrictions the prefix name necessarily precedes
the suffix name since the lists intersect only at the original member. Move them to the
respective ends. In every case reverse the sorting of the other placement. These lists have
room since $b\ge2$. The renamings work in each color separately, holding the abstract pairs
fixed. Both input and output corners stay on the specified visits at every step.

The inward placement for $S$ itself is among the placements in $W$, proving the independence
asserted. Reversing the switch inverts transport.

Finally the exchange of two assignments on members of a single row occurrence of $W$ has
transport one. In a double represent them on the same positive row list, reflecting their
columns when needed. The virtual box lies in this list in the row direction. If the distance
exceeds one, rename the first member with its neighbor toward the other, at both endpoints.
The preceding hull argument applies to this finer switch as well, since its hull stays
inside that one list. Iteration reaches an adjacent exchange. Its whole span is present
there and avoids the cut, so it is the normalized neighboring swap. The same is true of
column permutations.
\end{proof}

\section{Transport at positive multiplicities}\label{sec:cancel}

A closed walk on the original diagram generally passes through count
vectors with many zero entries. To compare it with a walk in a convex
region, we will use the extra assignments of $F_1$ to supply at least
one unit at each crossing. This supply must be independent of the original
state. It must also commute, in transport, past every original arrow.

\subsection{Thin moves and elementary squares}

Let $N$ be the number of crossings of $P$. Write $C$ for its corner matrix. It has at most
$N$ columns by independence and
$$
                    \sum_A |C_{vA}|\leq 4
$$
at each crossing $v$, since there are only four sectors. We use count vectors $n$ on the
crossings of $P$. A nonnegative integral vector with the required bundle sums is realizable
by arbitrarily allocating the members bijectively to the indicated slots on each bundle.
Every switch preserves those sums, so nonnegativity suffices throughout a path from an
actual vector.

Call a coarse move thin if it is a one-row rectangle with distinct row labels, its
transpose, or the flip from a returning edge to its cap in
Section~\ref{sec:enlarge}. This includes a
single bigon. For a rectangle choose the two facing extreme members of the distinct bundles
in the narrow direction. The lift has height one. For a returning flip the two runs are on
the same interval and the inward side continues around the cap. Thus the same extreme member
on both runs bounds a height-one lift through the fine central bigon. Its maximal strip is
capped and embedded by Section~\ref{sec:strips}.

A thin move commutes in transport with any other switch on separate initial units, for
$b\ge4$. Choose the thin lift first. At most four members are requested in any one bundle,
and the other switch can avoid these prescribed members since $b\ge4$. Allocate the other
pairs arbitrarily. This gives disjoint actual moving labels even at a common coarse
crossing. In the disk of the other lift the boundary labels parallel to the strip are
disjoint from its two runs or its one returning label. This verifies the disjoint-boundary
hypothesis even if the same coarse label occurs in both moves. The four switches are lifts
of the two orders, so Lemmas~\ref{lem:pair} and \ref{lem:lift} apply. The resolution of a virtual
switch may move spectators temporarily. Only its endpoints have to use the designated units.

\begin{lemma}\label{lem:reserve}
Consider two feasible words of signed switches in an embedded disk $W$ of $P$ with identical
initial counts $n$ and identical final counts. For each crossing $v$ set
$$
                d_v=n_v-\min_{w,j} n^{w,j}_v ,
$$
where $w$ runs over both words and $j$ over their prefixes, including the empty prefix. If
$\sum_v d_v\le b$, their transports agree. The bound is independent of the lengths of the words.
\end{lemma}
\begin{proof}
At each $v$ mark $d_v$ initial units. These are available by feasibility, and every marked
unit is at a crossing of $W$. Place the marked pairs inside its subdivision on distinct
members in each color. Even at different visits of one bundle this is possible by the lower
bound on each list. Complete the remaining counts arbitrarily to one common fine matching.

Execute each word on marked pairs alone, marking the outputs in place of the inputs. The
number of marked pairs at a prefix is
$$
                       n^{w,j}_v-(n_v-d_v)\ge0 .
$$
Every input crossing decreases by exactly one. Embeddedness keeps the input and output
vertices disjoint even when two side labels coincide. Applying the inequality to the next
prefix proves availability before the step. Each marked pair stays in the containing disk on
its required row and column occurrences. Lemma~\ref{lem:lift} permits using these
representatives even when they are on the outward side of the next subbox. Unmarked pairs
may move during a resolution but return at its end.

The final marked counts agree at each coarse crossing. Match the resulting pairs bijectively
there. The occupied sets of individual fine levels on each visit are the same in both
outcomes since a switch preserves them. Align the paired assignments by permutations within
each row visit and each column visit. In a double the given coarse crossing fixes the
relative sign, since the two choices of sign are distinct points downstairs. The
permutations have unit transport by Lemma~\ref{lem:lift}. Both paths and these comparisons lie
in a single disk block, so Lemma~\ref{lem:bru} proves equality.
\end{proof}

\begin{lemma}\label{lem:unitsquare}
Let $b\ge4$. For any two signed tile steps, if the four count vectors of their commuting
square are nonnegative, the two products of transports agree.
\end{lemma}
\begin{proof}
The two steps out of the initial vertex can use separate input units. Indeed a common input
requires at least two units by nonnegativity at the opposite vertex. Hence the thin
commutation above suffices whenever one step is thin.

Otherwise take one of the squares $A$ with both pairs of opposite labels repeated. In a
returning strip let $e,e'$ be its transverse edges, $e$ farther from the cap. As arrays the
two embedded thin bigons satisfy
$$
                          B_e=A+B_{e'} .
$$
Replace the positive step of $A$ by $B_e$ and the reverse of $B_{e'}$, reversing the word
for a negative step. The two flips have disjoint endpoint sets, the ends of $e$ and of $e'$.
Thus they consume exactly the two inputs of the square, one apiece, and can be executed in
either order. This comparison lies in $B_e$ and has $\sum_v d_v=2$. Lemma~\ref{lem:reserve}
proves equality of transports, including in the absence of any spare input. Use it both
before and after the other tile. The reserved inputs of that tile are untouched by the two
flips. Each flip therefore commutes past it by thin commutation. This proves the claim.
\end{proof}

\subsection{Supplying the crossings and rounding paths}

Call vertices of $P$ with a missing quadrant seeds. Each component contains one by the
missing-side argument. For each nonseed choose a simple path to it from a seed with no
intervening seeds. Send a unit along this path. Use a thin flip on a returning edge. For a
horizontal edge $ap$ toward a nonseed $p$ with distinct transverse labels, follow the
vertical strip with this edge as a rung. The rung is internal since $p$ has four sectors.
Follow the side through $p$ to an exposed end $c$, a seed. Exchange the units at $a,c$ to
put a unit at $p$, leaving the spare output at the other end of the exposed rung, also a
seed. Transpose for a vertical edge. Lemma~\ref{lem:rungs} ensures exactly the required embedded
strips.

Each path of length $d$ uses at most $1+d\le N$ initial units, all at seeds. In the
calculation below let $\eta$ be the sum of the signed tile arrays of all these moves, once
per nonseed. No actual matching is needed to define $\eta$. Intermediate deliveries cancel,
and all extra inputs and outputs are at seeds. Thus
$$
                    (C\eta)_v=1\quad\text{at every nonseed}.
$$
This direction will resolve rounding ties. Later we also perform the integral deliveries on
actual counts.

\begin{lemma}\label{lem:cone}
Let $b\ge2N+2$. In an affine lattice $n_*+C\bbz^{B_P}$ of counts with the required bundle
sums, there are path-independent comparisons between all strictly positive integral vectors,
computed by feasible signed tile walks. For every embedded coarse switch between two such
vectors the comparison equals its transport. Thus all closed walks of these switches with
strictly positive endpoint counts at every step have transport one.
\end{lemma}
\begin{proof}
Here $B_P$ denotes the tiles of $P$. A point of the lattice has a unique integral coordinate
$z$ by independence. Let $s_v=\sum_A |C_{vA}|$. Use the open convex region of
real tile coordinates
$$
        \mathcal O=\{u:(n_*+Cu)_v>s_v/2-1\text{ for every }v\}.
$$
At any $u$ round each coordinate to a nearest integer, allowing both choices at
half-integers. Every corner $w$ of the resulting coordinate cube has
$$
           (n_*+Cw)_v\ \ge\ (n_*+Cu)_v-s_v/2>-1 .
$$
It is integral, hence nonnegative. All its edges therefore represent available steps. Any
two edge paths with fixed ends inside the cube agree in transport by Lemma~\ref{lem:unitsquare},
by reordering distinct changes and cancelling reversals.

For any integral $z$ with counts at least one, replace it temporarily by
$z+\varepsilon\eta$, using one fixed $\varepsilon>0$ so small that
$$
        \varepsilon\|\eta\|_\infty<1/2,\qquad
        \varepsilon\|C\eta\|_\infty<1/2 .
$$
The perturbation rounds uniquely back to $z$. It is in $\mathcal O$ since at a nonseed the
count becomes strictly greater than one, and at a seed $s_v\le3$ and the count stays above
$1/2$. No fractional matching is being used.

Join two perturbed points by a straight segment. Each time it crosses half-integer
coordinate hyperplanes, connect the two successive roundings by changing the tied
coordinates in any order. The preceding cube argument shows independence of the tie order.
The resulting comparisons compose along triangles. Here are details accounting for
simultaneous ties. On the parameter triangle with the three perturbed vertices interpolate
affinely, and subdivide by the finitely many relevant half-integer lines. On the relative
interior of each resulting face, of any dimension, the set of nearest roundings is constant.
For an incident smaller face this set can only grow. Take a barycentric subdivision,
choosing a rounding for each face at its barycenter. Connect these choices along each
subdivided edge by a walk in the cube of the smaller face. The three walks around any small
triangle lie in the single cube of its smallest face, since the faces in its flag are
nested. The boundary walk therefore contracts by commuting changes and cancelling reversals.
On each original side these walks give precisely the segment comparison up to those
replacements. Indeed the endpoints are off the hyperplanes, and each interior crossing on
the side is a single rounding cube. This proves the triangle rule, including for a
degenerate affine image. The proof works also for path classes modulo the indicated squares.

For an embedded switch in a disk $W$ the difference of the two coordinates is the indicator
of its tiles or its negative. On the translated segment each such coordinate changes by one
and every other coordinate is fixed. The comparison therefore uses each tile of $W$ just
once with the same sign. Compare this word with the original switch. At any crossing there
are at most two input sectors for the tile word, since the signs alternate. The direct
switch uses at most one unit at a crossing. Thus the maximum deficit over both words is at
most two there, and $\sum_v d_v\le2N$. Lemma~\ref{lem:reserve} identifies the two transports.
The triangle rule now proves the assertion.
\end{proof}

We explain why we used a strict inequality in the definition of $\mathcal O$.
Take four tiles in a two-by-two array, with middle row of the
corner matrix $(-1,1,1,-1)$ at their common vertex, and initial count one there. On the
segment adding the four tiles together the middle count is constant. At the midpoint
choosing the first and last tiles alone gives count $-1$. Translating the segment as above
avoids this problem. No claim about arbitrary walks through zero counts is needed.

In particular choose a reference positive count in each affine class admitting one and let
$p(n)$ be the comparison to $n$ from that reference. If $a(w)$ denotes the tree value of
Lemma~\ref{lem:normal}, then
$$
                     w\longmapsto a(w)p(n_w)
$$
is a potential on fine states of strictly positive counts for neighboring swaps and for
lifts of embedded coarse switches between such counts. For a virtual switch the claim
concerns the product along its resolution. We do not require that every arrow of $J$ be such
a lift.

\subsection{Restriction to the original states}

\begin{prop}\label{prop:flat}
Let $a$ and $b'$ be two systems of nonzero coefficients on all actual
arrows of $J$. Suppose each system has opposite path products on the disk
squares of Lemma~\ref{lem:bru} and the pairing squares of Lemma~\ref{lem:pair}.
Then for some $f\colon\states(H)\to\bbC^\times$ one has
$$
       t(\bmx F,\bmy F)=\frac{a(\bmx F,\bmy F)}{b'(\bmx F,\bmy F)}
                    =\frac{f(\bmy)}{f(\bmx)}
       \qquad\text{for every arrow }\bmx\to \bmy\text{ of }H.
$$
If the ratios take values in a subgroup of $\bbC^\times$, then $f$ can be
chosen in that subgroup. It suffices to take $b\ge 2N+2$ on the two sides
of every bundle and to supply the seed inputs for the paths above,
retaining one auxiliary unit at each seed.
\end{prop}
\begin{proof}
Reserve disjoint inputs in $F_1$ for the paths just specified and execute one delivery per
nonseed. This is a single fixed sequence independent of the old state $\bmx$. Its net change is
$C\eta$. If $n_{\bmx}$ denotes the counts of $\bmx F$, the resulting
$m_{\bmx}=n_{\bmx}+C\eta$ has at least one
unit at every crossing. The delivered auxiliary counts alone already have this property.
More explicitly, budget the initial unit and each additional exposed-end input separately
for every chosen path, using the allocation in Section~\ref{sec:enlarge}.
Intermediate arrivals supply
the next step of their own path. We never need to spend a spare output from a different
path, or an input of $\bmx F_0$. The inputs of each delivery are separate from those of any
original switch in $\bmx F_0$. Consequently the whole path slides past any one old arrow by the
thin commutations. The old arrow at the starting counts is its actual lift on the original
members since $F$ avoids its closed disk. At the supplied counts use its virtual transport.

We can now define the function $f$.
Let $a(w)$ be the raw ratio product along the tree from the sorted root to $w$ in
Lemma~\ref{lem:normal}. Let $s_{\bmx}$ be the normalized transport of the
delivery path at $\bmx$ and
$u_e$ the normalized switch transport after delivery for $e:\bmx\to \bmy$. The sliding identity
just proved reads
$$
          \frac{a(\bmx F)}{a(\bmy F)}\,t(\bmx F,\bmy F)\,s_{\bmy}=s_{\bmx}u_e.
$$
Choose an old generator $\mathbf o$ in each nonempty relative $\Spin$ class. A signed domain from
$\mathbf o$ to $\bmx$ subdivides to an array $z$ on $P$ with $m_{\bmx}-m_{\mathbf
o}=n_{\bmx}-n_{\mathbf o}=Cz$. Let $p_{\bmx}$ be the
comparison from $m_{\mathbf o}$ to $m_{\bmx}$ in Lemma~\ref{lem:cone}. Then
$p_{\bmx}u_e=p_{\bmy}$, so
$$
             t(\bmx F,\bmy F)=\frac{f(\bmy)}{f(\bmx)},\qquad
             f(\bmx)=\frac{a(\bmx F)p_{\bmx}}{s_{\bmx}}.
$$
This requires neither roots of coefficients nor connectedness of the old arrow graph in a
relative class.
\end{proof}

For example, a uniform even base allocation $2N^2+2N+2$ per missing quadrant suffices. A
smaller total is obtained by starting with $2N+2$ per missing quadrant, adding the delivery
demands at one missing quadrant per seed and rounding those allocations up to even. Then
include the extra pair per point of $F_0$ in Section~\ref{sec:enlarge}. Since the
total demand is at
most $N^2$, the number of additional members per color in the second enlargement is at most
$$
                      4N(2N+2)+N^2+N+|F_0| .
$$
This bound controls sizes of diagrams only. No enumeration of the enlarged
generator set is required.

\begin{prop}\label{prop:cycles}
On one connected ribbon take the underlying undirected
graphs $G_H,G_J$ of actual arrows, with their given
orientations used for chains. Attach a disk to $G_J$ along each selected square of
Lemmas~\ref{lem:bru} and~\ref{lem:pair}, for all the blocks and pairings used above, and call the
resulting complex $K_J$. The inclusion $\iota:\bmx\mapsto \bmx F$ kills the fundamental group of
each component of $G_H$ in $K_J$. In particular
$$
  \iota_* Z_1(G_H;\bbz)
     \ \subseteq\
  \sum_{\text{selected squares }D}\bbz\,\bd D
     \ \subseteq\ Z_1(G_J;\bbz).
$$
\end{prop}
\begin{proof}
Use paths modulo backtracking and replacement across an attached disk as transports,
composed in traversal order. Here are the details that allow this interpretation without
commuting factors. For Lemma~\ref{lem:bru}, each non-tree edge can be replaced by the other
three sides of its square. Recursing on target rank reduces every path to the tree, so the
path class is unique for fixed endpoints. For Lemma~\ref{lem:pair} slide the pairing edge past
one tree step at a time. This also proves the formula for an inverse step by adjoining
inverse paths and cancelling. The internal case follows from tree reduction.

In Lemma~\ref{lem:normal} the squares contract and the six-cycles contract across two squares.
The parent-edge reduction then takes every neighboring-swap loop into its tree, so it
contracts as well. Choose a representative of each orbit and a path of neighboring swaps
from it to each state in the orbit. For an arrow between orbits prepend the chosen path to
its source and append the reverse path from its target. Consecutive such paths cancel their
intervening choices. Each neighboring transposition now represents the constant path, and
every lift of a count move gives the same class between representatives by Lemma~\ref{lem:lift}.

Lemma~\ref{lem:reserve} identifies paths by disk reduction and permutations within visits,
allowing outputs to be reused. The feasible squares of Lemma~\ref{lem:unitsquare} compare paths
with the same endpoints. Lemma~\ref{lem:cone} fills each comparison triangle by these squares,
so each supplied loop contracts by taking a fan of triangles from one reference point.
Finally slide the delivery path through the original walk one step at a time, conjugating it
to the supplied loop. Undo the approach paths. This proves the claim on paths and, by taking
oriented edge counts, the integral inclusion.
\end{proof}

This supplies integral relations for the lifted fundamental walks of any forest in $G_H$. It
requires neither divisibility of the coefficient group nor extraction of roots. It does not
imply that all cycles of $G_J$ contract or that the same squares exist in $G_H$.

\section{The mixed cube and partial fillings}\label{sec:filling}

In this section we give alternative proofs of the results
of \cite[Theorems~6.10, 6.16, 7.2 and~8.7]{BLSY} needed for
the partial fillings of a nice ribbon. We use a basis in which just one surface meets
each active meridian and allow several parallel strands
of this surface. The partial filling argument uses
the full positive cube in the unfilled directions and is
independent of the comparison of edge complexes.

Let $K$ be a connected nice ribbon diagram as in
Section~\ref{sec:enlarge}, with a generator, at least one filled
face and injective corner map $C$. Write $B$ for its set of
filled faces. Drill once in each of them to obtain $X$, and
denote the oriented meridian sutures by $\mu_i$, $i\in B$.
For intersection numbers use the oppositely oriented
curves $m_i=-\mu_i$. We check the convention in
Section~\ref{subsec:annular}. For $V\subseteq B$
write $(M_V,\gamma_V)$ for the result of filling the faces of
$V$ and leaving the others drilled. We call the directions in
$V$ \emph{retained}. Each of these manifolds is strongly
balanced by Section~\ref{sec:enlarge}.

\subsection{The balls associated to the attaching circles}\label{subsec:balls}

Filling a face attaches $D^2\times I$ along its suture annulus
and removes that suture. We keep the attaching annuli marked.
A decomposition along disks missing these annuli can be made
before or after the filling. In the former case we attach the
same handles along the marked annuli after cutting.

Here is a local model of the crossing disks of \cite[Figure~2]{BLSY}. Thicken the ribbon in height
$t$, with horizontal $\alpha$ compressed below and vertical $\beta$ above. In a crossing
cube $[-1,1]^3$ cone the following polygon to its center. Use the edges $x=\pm1,t=1$, the
edges $y=\pm1,t=-1$, and the four vertical corner edges. The two sides of the cut cube are
cones on the bottom with the two $x$-end faces, and on the top with the two $y$-end faces.
Each is a ball attached to the strips of its color at opposite ends. The interface misses
the compression bands and has four transverse suture marks on its vertical edges after
rounding. Its copies in the separated pieces will be called feet.

Between the marks the two arcs at $t=1$ belong to $R_+$ and pair equal $x$, while the two
arcs at $t=-1$ belong to $R_-$ and pair equal $y$. In the convention of \cite[Definition
2.7]{J2}, a new suture on the cut runs between regions of opposite signs. Thus a negative
copy of the disk on the $\alpha$ side pairs equal $x$, and the positive copy on the $\beta$
side pairs equal $y$. Changing the orientation interchanges both pairings. This description
uses the signs of the copies and is independent of the initial orientation chosen for the
disk in the cube. Pairing at equal $x$ on the horizontal side and at equal $y$ on the
vertical side joins the two tracks at each incoming end on both pieces. The other choice
continues the tracks separately on both pieces. To determine the occupied choice, cut all
crossings of the drilled model. A cyclic label with no joins carries two sutures, and with
$a>0$ joins it carries $a$ sutures, one per interval between joins. The one-suture outcomes
are precisely one join per label. This is the matching convention of
\cite[(2.11)--(2.12)]{BLSY} and
\cite[Figure~15]{BLSY}. Thus occupation gives joins, independently of the sign of a crossing chart. The
two smoothings are drawn in Figure~\ref{fig:feet}.

\begin{figure}[!ht]
\centering
\includegraphics{figures/feet.pdf}
\caption{The two copies of a crossing disk. The occupied smoothing
joins the tracks at each end, pairing equal $x$ on the $\alpha$ side
and equal $y$ on the $\beta$ side. The vacant smoothing continues
the tracks separately.}\label{fig:feet}
\end{figure}

We describe more precisely the ball associated to a label,
before the crossing interfaces are identified.
Consecutive balls are connected by strips times the height interval. A linear string is a
ball. Closing it gives a solid torus and the compression handle goes once across the closing
strip, leaving a ball. This last calculation determines the underlying topology. We keep the
foot disks and tracks on its boundary sphere. Between consecutive feet take the rectangular
band on the strip face opposite the compression, including the side walls down to the two
tracks. For $\alpha$ this uses the top, for $\beta$ the bottom. The bands meet the feet on
opposite end arcs. The cyclic union of feet and bands, rounding corners, is an annulus on
the sphere. Its complementary regions are disks.

Orient the crossing disk $D_q$ at $q$ so that the cut along it
gives a join. We will use the following form of
\cite[(2.11)--(2.12)]{BLSY}. Write $o_q(\bmx)=1$ if
$q\in\bmx$, and $o_q(\bmx)=0$ otherwise.

\begin{lemma}\label{lem:drilled}
Also allowing $B=\varnothing$, the full crossing degrees of $\SHI(X,\gamma_\varnothing)$
give one line for each generator $\bmx$ of $K$, in degree
$(2o_q(\bmx)-1)_q$. The relative parity of these lines is the
relative intersection parity of the generators.
\end{lemma}

\begin{proof}
For the surface gradings we use \cite[Proposition~4.7]{TY},
with the same doubled indices as in \cite[Lemma~2.13]{BLSY}. Each
crossing disk has $c(D_q)=|\bd D_q\cap\gamma_\varnothing|/2-
\chi(D_q)=1$, so the only possible indices are $\pm1$. For
$\delta_q=\pm1$ the degree $\delta$ summand is precisely the
top summand for $\coprod_q\delta_q D_q$. Indeed its index
$\sum_q\delta_q\lambda_q$ is maximal precisely at
$\lambda_q=\delta_q$ for every $q$. The surface decomposition
theorem identifies it with the homology after the indicated
cuts. Every intersection with a thin suture annulus is a
spanning arc, and cutting along a four-marked disk adds one
to both Euler characteristics. All resulting balls have
sutures. The cut is therefore balanced.

A collection of such balls contributes one dimension if
each ball has one suture and zero otherwise. To see this using only the connected
case, join the balls by contact one-handles along a tree. The
belt disks are product disks, so their top summand is the
whole group. Each handle merges two sutures. The resulting
ball has one suture precisely in the stated case. A one-suture
ball is a product. With more sutures some complementary
planar region has at least two boundary components. An
essential circle in it bounds a compressing disk in the
ball, so the resulting balanced ball is not taut. Since a ball is
irreducible, its group vanishes by \cite[Lemma~3.4]{BLY}.
The preceding description of the tracks now gives exactly
one join at each label, hence a generator.

For the parity comparison in \cite[Section~4.1]{BLSY}
we use the graded Euler characteristic.
The drilled Heegaard diagram has no filled regions, so its
sutured Floer differential vanishes. In the spine of $X$,
orient the edges from the $\alpha$ balls to the $\beta$ balls.
The difference of the two trajectories for $\bmx,\bmy$ is
the edge cycle $o(\bmx)-o(\bmy)$, up to the common
orientation convention of \cite[Definition~4.6 and Lemma~4.7]{J1}. The crossing disks
are the edge cocores. Thus the generators have different
relative $\Spin$ structures. In surface coordinates on these
disks their degrees, up to a common translation, are twice
their occupancy vectors up to an overall sign. Indeed the
difference of first Chern classes is twice the difference of
the structures, and the normal pointing from the $\alpha$
side to the $\beta$ side gives the same smoothing at every
crossing. The rotation corrections cancel in each difference.

Stabilize the disks to be admissible. They generate
$H_2(X,\bd X;\bbz)$ since the cycle group of the spine is
a direct summand of its edge group. The graded Euler
characteristic comparison \cite[Theorem~1.2]{LYeuler}
applies. Stabilizations translate the two lists of indices
by constants \cite[Proposition~4.7]{TY},
\cite[Definition~4.7 and Propositions~4.9--4.10]{LY}. In undoubled indices the
two signed polynomials therefore agree up to a monomial and
a single sign. All their coefficients on the support are
$\pm1$.

For clarity, a translation preserving a nonempty finite set
is zero. Even if the two occupancy conventions differ by a
reflection, the relative signs are the same. Indeed if
$o\mapsto a-o$ permutes the matchings, it fixes the constant
coordinates and complements every varying coordinate. At a
label having a varying edge there must then be exactly two
varying edges, since both matchings use one. They form
disjoint even cycles, allowing a pair of parallel edges.
Complementation interchanges the two choices on every such
cycle. On a cycle of length $2s$ it changes the permutation
sign by $(-1)^{s-1}$ and the product of the local signs by
the product around the cycle. Both factors are independent
of the matching. This proves the assertion about parity.
\end{proof}

\subsection{A choice of surface coordinates}\label{subsec:cubedata}

We use the meridians and the band sums of
\cite[Data~7.1 and Construction~9.1]{BLSY}. Orient the tangle components from the positive to
the negative region. The orientation of a grading
surface will be specified by its pairing with $m_i$. In each component of $R_\pm$ join
the marked interior points to distinct suture points by
disjoint arcs $\zeta_{i,\pm}$, avoiding endpoints already
used on the other side. Slitting from the boundary to an
interior point leaves the component connected, so one can
choose the arcs successively. Keep the endpoints away from
the marks of the crossing disks.

For the grading construction we choose a rational basis of
$H_2(X,\bd X;\mathbb Q)$ represented by integral surfaces.
Each of these surfaces will meet at most one meridian.
We explain why this suffices to recover \emph{all} the
crossing degrees.

For $i\in B$ take a tangle Seifert surface $S_i$ with
$$
 \bd S_i\cdot m_j=a_i\delta_{ij},\qquad a_i>0,\qquad
 \bd S_i\cap m_j=\varnothing\quad(i\ne j).
$$
Indeed the cocore of the $i$th filling is rationally null
homologous relative to the boundary in the fully filled
manifold, by duality and $H_2=0$. Let $a_i$ be the order of
its relative class, with order one for the zero class.
The cohomology sequence of the pair $(M_B,X)$ contains
$$
 H^1(X;\bbz)\longrightarrow H^2(M_B,X;\bbz)
                       \longrightarrow H^2(M_B;\bbz).
$$
The middle group has one generator per filling, by
excision on the two-handles. Evaluation on their core
disks identifies the first arrow with evaluation on
the $m_j$, orienting the disks accordingly. The second
arrow takes the $i$th generator to the dual of the
$i$th cocore up to sign. Thus $a_i$ times this generator
lifts to an integral class on $X$.

Represent the lift by a map to the circle. On small
disjoint meridian annuli prescribe a map of degree $a_i$
in the $m_i$ direction on the $i$th annulus and constant
maps on the others. The restrictions have the prescribed
homotopy classes, so a collar homotopy followed by relative
smooth approximation suffices. Use a regular level, also
regular on the boundary and different from the constants.
We may choose the degree $a_i$ map so that the $a_i$
inverse images of this level lie in a short interval
and have the same sign. This gives $S_i$ with exactly
the stated strands, oriented so that
$\bd S_i\cdot m_i=a_i$. Discard closed components, which
represent zero since $H_2(X)=0$.

Complete the list by surfaces $T_j$ missing all the
meridians. In fact the annihilator of the meridians in
$H^1(X;\mathbb Q)$ is the image of $H^1(M_B;\mathbb Q)$
by the presentation in Section~\ref{sec:enlarge}. Represent
an integral basis of the latter group by dual surfaces,
using regular values of maps to the circle. Again take the
surfaces transverse to the cocores and remove the tangle
neighborhoods. This gives the additional surfaces. Closed
components can be discarded since $H_2(X)=0$.

Reserve an intersection with an old suture on each
boundary component, even on those already meeting a
meridian. Indeed every component has an interval off
the small meridian annuli, and each region there meets
an old suture. Run a finger from an unused interval of
that suture to the chosen interval and back. It can
cross other strands transversely on the way. Apply the
inverse isotopy to the curves, keeping the previously
reserved marks fixed. The paths can avoid the small
disks at the band endpoints, which are on the boundary
of the regions. Shrink the attaching intervals about
these endpoints if necessary. Thus the marks persist
under band surgery and twisting. We
choose the surfaces in general position. In the annulus
about $m_i$ only $S_i$ occurs, in $a_i$ parallel strands.
Write $\mathcal S$ for the resulting list. No primitivity
of the meridian span is required.

\begin{lemma}\label{lem:coordinates}
On $X$ with any of the drilled or integer sutures under
consideration, differences of the $\mathcal S$ degrees and
differences of the crossing degrees determine each other by
rational linear maps independent of the sutures. In particular
the simultaneous decompositions agree up to relabeling.
\end{lemma}
\begin{proof}
The crossing disks are disjoint and span relative homology
over the integers by the spine description. They may be
taken weakly admissible for the sutures in question. A disk
meeting a twisting annulus crosses the twisting strands for
large twist, and a disk missing all such annuli retains its
old marks. Alternatively one can arrange suture intersections
by a boundary isotopy of the whole disk system.

Represent any integral relative class by a union of signed
parallel copies of these disks. By \cite[Proposition~4.7(2)--(4)]{TY}
the degree of this union is the signed sum, up to a constant,
and any other representative gives the same differences
since $X$ has connected boundary. In particular any relation
among the disk classes gives zero on differences. Indeed a
union representing zero can be compared with two oppositely
oriented parallel copies of one disk, whose total degree is
constant. Thus on a simultaneous summand the difference from
a fixed nonzero summand is a functional on relative homology.
The assertion follows by evaluating on the two spanning lists.
If the group is zero there is nothing to check.
\end{proof}

Write $\lambda$ for the column of degrees in the basis
$\mathcal S$. For later use, if $[D_q]=\sum_{S\in\mathcal S}
r_{qS}[S]$, write
$$
    \lambda(D_q)=\sum_{S\in\mathcal S}r_{qS}\lambda(S).
$$
This gives the natural crossing degrees up to a translation.
For a collection of disks disjoint from the meridians in $V$
these expressions involve no $S_i$ with $i\in V$, by pairing
with $m_i$. We allow rational origins when taking these linear
combinations, and use the natural integral origins on the
drilled group.

\begin{lemma}\label{lem:handlecoordinates}
Suppose that contact one-handles are added to $X$ with
any one of these suture systems. A surface extended by
bands in these handles and a surface left in $X$ give
the same relative grading if they represent the same
class on restriction to $X$. Here restriction means the
map on $H^1$ under Poincar\'e--Lefschetz duality.
\end{lemma}
\begin{proof}
Move the crossing disks off the feet. In the enlarged
manifold these disks together with the cocores of the new
handles form a disjoint spanning list. Indeed the new
handles add free generators to first homology, with the
cocores dual to the new generators and zero on the old
ones. The boundary is still connected. The proof of
Lemma~\ref{lem:coordinates} thus applies to this list.
The cocores are product disks of bound zero, so all
differences of their degrees vanish. The difference of
the two surface classes belongs to the span of the
cocores, which proves the assertion.

Under the contact one-handle identification a disk kept
off the feet has unchanged grading. For example, choose
the auxiliary bands for the handles and for the stabilized
disks with connected complement, as in the proof of
Lemma~\ref{lem:bundle} below. Moving the handle bands from
the auxiliary piece to the sutured manifold leaves the
preclosure and all disk extensions unchanged. This
identifies the simultaneous relative degrees with those
on $X$.
\end{proof}

In particular we can add bands before making either
signed choice. To compare the origins we must count the
stabilizations of the same banded surface.

\subsection{The two bypasses at a meridian}\label{subsec:annular}

We give an alternative construction of the special closure of
\cite[Section~6]{BLSY} for the surfaces in
Section~\ref{subsec:cubedata}. A useful feature of these surfaces
is that only one of them meets any given meridian. We allow
the order $a_i$ to be greater than one.

Starting with the drilled sutures, do oriented band surgery
along both $\zeta_{i,+}$ and $\zeta_{i,-}$, prolonged to $\mu_i$
along the two ends of the tangle annulus. Thus one replaces
the two short attaching intervals of each band by its long
sides. Apply $n_i$ full twists about $m_i$. Denote the resulting
sutures by $\gamma_{\mathbf n}$. We count the twist induced by
$(-1)$-surgery with the boundary framing as positive. Put
these twists outside a smaller annulus $N_i$ about $m_i$.
In $N_i$ there are two straight longitudinal suture intervals.
We can arrange the $a_i$ strands of $\bd S_i$ in a thin strip
between them. All choices in the following construction are made
before passing to a face of the cube.

We describe the local picture, with the convention of
\cite[Figures~3--7]{BLSY} and \cite[Section~2.3]{TY}.
Write the annulus as $[-1,1]\times(\mathbb R/\bbz)$
with positive coordinates $(x,\theta)$ on $\bd X$.
Take $x$ increasing from the positive region at the
left end to the negative region at the right end.
The oriented drilled suture $\mu_i$, as the boundary
of the positive region, runs in the direction of
increasing $\theta$. Hence $m_i$ runs in the direction
of decreasing $\theta$. The condition
$\bd S_i\cdot m_i=a_i$ makes the strands run towards
decreasing $x$.

Arrange the band coming from the left to remove the
interval of $\mu_i$ running from $0$ to $1/2$ and the
band from the right to remove the complementary interval.
Here and below leave short connecting arcs at the two
ends and round the corners. The two through sutures
then point towards decreasing $x$ at $0$ and towards
increasing $x$ at $1/2$. Indeed the first side of the
left band leads from the beginning of the removed
interval to the old suture, and its other side leads
back to the end of that interval. Use the sector
$0<\theta<1/2$ for the central strip of strands.

Put $b_P=0$ and $b_N=1/2$. In the strip cover take
\[
  \eta^\sigma(t)=(u_\sigma+\epsilon t,b_\sigma+t),
  \qquad 0\le t\le1,\quad \sigma=P,N,
\]
with $\epsilon>0$ small and the two closed $x$-intervals
disjoint in the straight part. The three crossings have
$t=0,1/2,1$. To compare with \cite[Figures~2--3]{TY},
keep $x$ increasing to the right. The outward normal on
the visible side of their cylinder points into the page,
so increasing $\theta$ points down there. The upper
through suture in that picture is our level $0$.
Thus $\eta^P$ starts on the leftward suture and
$\eta^N$ on the rightward one. These are the positive
and negative arcs, respectively. Our maps on
$\SHI(X,\gamma)$ are the contact attachment maps for
$(-X,-\gamma)$ as in \cite[Section~4]{BSbypass}.
All surface and suture orientations in the drawings
are those on $X$.

\begin{figure}[htbp]
\centering
\includegraphics{figures/resolutions.pdf}
\caption{The attaching disk viewed from outside $X$.
The dashed arc runs from the first crossing to the third.
The framings in $J,K$ refer to its closure through the handle.
For $P$ the outside segment $l_3r_1$ closes the arc $r_1l_3$
in $K$ to $\mu_i$. For $N$ reverse all suture arrows.}
\label{fig:resolutions}
\end{figure}

Here is an orientation check for Figure~\ref{fig:resolutions}.
Write $b=b_\sigma$. At crossing $j$ use $l_j$ for the
end at smaller $x$ and $r_j$ for the end at larger $x$.
The page coordinates $(\theta-b,u_\sigma+
\epsilon(\theta-b)-x)$ on a thin lifted disk are positive
for $dx\wedge d\theta$. Thus the $l_j$ are at the top
and the crossings occur from left to right. For $P$ the
incoming ends are $r_1,l_2,r_3$. Number
$l_1,l_2,l_3,r_3,r_2,r_1$ clockwise from $1$ to $6$.
The three pairings are
\[
\begin{array}{c|ccc}
 I & l_1r_1 & l_2r_2 & l_3r_3\\
 J & l_1r_3 & l_2l_3 & r_1r_2\\
 K & l_1l_2 & r_2r_3 & r_1l_3 .
\end{array}
\]
Subtracting one modulo six sends $I$ to $J$, $J$ to
$K$ and $K$ to $I$. In these coordinates they are
$\gamma,\gamma_0,\gamma_1$ of \cite[Figure~1]{TY}.
This is the forward cyclic order on $X$.
Indeed the contact triangle on $-X$ uses the opposite
boundary orientation and the opposite cyclic convention
\cite[Remark~1.5]{TY}, \cite[Figure~11]{BSbypass}.
The orientations of the three arcs in each disk are
forced by the incoming ends.

Outside the disk the segment between the first and last
crossings joins $r_1$ to $l_3$. Read the through paths
in $J$ from the left end of the annulus to the right,
regardless of their suture orientations.
They are $l_1r_3$ and $l_2l_3r_1r_2$.
In the strip cover the first runs from
height $b$ to $b+1$ and the second from $b+1/2$ to
$b+3/2$. Indeed after $l_2l_3$ the lift of the outside
segment ends at the translate of $r_1$ at height $b+1$.
The last step uses the same translate of $r_1r_2$.
Both through paths therefore gain one turn for either
choice of $b$. The arrows at heights $0$ and $1/2$
remain leftward and rightward at the ends.

In $K$ the last pair closes to a meridian. Its orientation
distinguishes the two third terms. For $P$ the outside
segment on the suture at $0$ goes from $l_3$ to $r_1$.
Thus the new segment goes from $r_1$ to $l_3$, from
height $0$ to height $1$ in the lift. The resulting
circle is $\mu_i$. For $N$ the outside segment goes
from $r_1$ to $l_3$ and the resulting circle has the
opposite orientation. The first two pairs give the
return arcs at the ends of the annulus.
For the positive bypass the left return runs between
heights $0$ and $1/2$, and the right return between
$1/2$ and $1$. Up to sliding their ends these are the two
attaching intervals on the meridian of the bands along $\zeta_{i,\pm}$.
First slide the tip of each return back between its
two sides. On a twisting interval with profile $\phi$
the strip between them is parametrized by
$(x,w)\mapsto(x,\phi(x)+b+w)$, $0\le w\le 1/2$,
with $b$ replaced by $b+1/2$ for the other return.
It is embedded regardless of the number of turns.
Shortening the return inside it fixes the meridian
and the other return. For $P$ the left tip goes from
$1/2$ to $0$ and the right tip from $1$ to $1/2$.
They therefore run opposite to the two removed intervals
of $\mu_i$. Sliding back across the bands restores
the old oriented sutures, so the third term for $P$
is the drilled system in this direction.

For both forward resolutions straighten the through
arcs relative to the ends to the same model of one
additional turn. In fact the lifted through arcs have
the same endpoint pairs, and cutting along one of
them reduces the isotopy of the other to a disk.
The added turn can be moved to the interval containing
the preceding turns. If $u,v$ are two twist profiles
with identical lifted endpoint values, use the isotopy
$(x,\theta)\mapsto(x,\theta+t(v(x)-u(x)))$ for
$0\le t\le1$, fixing the end collars. We use the same
target profile for the two signs. These identifications
in different annuli commute.

\begin{lemma}\label{lem:annular}
After adding a contact one-handle for each $i$, one can
extend $S_i$ by bands to a surface with $a_i$ local
boundary circles. On each such circle there are two
choices of displacement, denoted by $P,N$, with the
following properties.
\begin{enumerate}[label=(\roman*)]
\item Each displaced circle has two suture intersections and
misses the bypass arc of the corresponding sign. The two
families of circles can be taken disjointly, with the same
remaining boundary for the two surfaces.
\item After the respective bypass attachments the two systems
of local circles agree up to an isotopy preserving the
outgoing sutures. The identification matches both marks of
each circle in their order along the outgoing sutures.
\item With the remaining boundary fixed, the difference of
the incoming grading labels, $N$ minus $P$, is $-2a_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use slightly wider annuli, still inside the straight part
of the sutures. At either end bend the entire strip of
strands out across the same one of the two sutures and
back. Put the two feet of a contact one-handle at the
crossings of the strip with this suture nearest $N_i$.
Each foot contains one short transverse interval of every
strand. Join corresponding intervals by parallel bands
through the handle. For example, bend across the suture at $0$.
At the left foot the levels farther from $0$ meet the
suture farther to the left, and at the right foot
farther to the right. Thus the orders on the two feet
are opposite in the suture direction, as required to
join corresponding levels by disjoint parallel bands
in an oriented one-handle. The crossing signs at
the two feet are opposite, so these bands extend the
surface orientation. Their inner sides close the
strands in order and their outer sides join up the
remaining ends. Each resulting exterior
boundary component can be given a pair of marks away
from the local circles, by a short suture isotopy
followed by its inverse on the curves. This separates off
$a_i$ parallel circles disjoint from the sutures, each
crossing $N_i$ once. We call this handle the return
handle. See also \cite[Figures~13--14]{BLSY}.

\begin{figure}[htbp]
\centering
\includegraphics{figures/displaced.pdf}
\caption{The two detours with $x$ increasing to the right
and $\theta$ upwards. Open circles mark the first endpoint
of $\eta^P$ and the last of $\eta^N$. Between the solid
dots each strand runs left. Its suture runs left for $P$
and right for $N$.}
\label{fig:displaced}
\end{figure}

Use adjacent thin strips for the two copies, with
the $P$ strip nearer $0$. In the sector $0<\theta<1/2$
the lift of $\eta^P$ begins at $0$, while a translate
of $\eta^N$ ends at $1/2$. Route the $P$ strip below
its first endpoint and the $N$ strip above its last
endpoint as in Figure~\ref{fig:displaced}. More precisely,
for $P$ let the two legs straddle the initial $x$-coordinate
and the crossing of the arc with the strip, stopping
short of $u_P+\epsilon/2$ on the right. For $N$ straddle
the crossing and the terminal coordinate, staying to
the right of $u_N+\epsilon/2$. Take the detours shallow
enough in the opposite sector that they miss the
other half of their respective arcs. This is possible
by the strict inequalities on the legs. Each strip
misses its own arc, crosses one suture twice and has
zero additional winding. Thicken each path to carry
the ordered parallel strands. The two families extend
disjointly through the return rectangle. Realize these
displacements in collars of the local boundary circles.
This proves (i).

For (ii), take the attaching disk thin enough to
miss the corresponding strip. The cancelling handle
pair can be identified with a collar relative to the
complement of this disk, so the two marks survive.
Straighten the outgoing sutures in both cases to
$\theta=v(x),v(x)+1/2$ with $v$ increasing from $0$
to $1$. Here we keep the added turn in $N_i$ until
the comparison is made. Match the ends of the two
strips in order by sliding within the sector and
through the return rectangle. For unbanded strands
one can take identical ends from the outset.

In the cover put $z=\theta-v(x)$. From left to right
each displaced strand starts with $0<z<1/2$ and ends
with $-1<z<-1/2$. Thus it must meet $z=0$ and then
$z=-1/2$. Since there are only two marks, it meets
each once and no other lift. In the strip $0\le z\le1/2$ the arcs from
the left end to $z=0$ cannot interleave their endpoints.
In the next strip $-1/2\le z\le0$ the arcs join
opposite sides in order. Thus the order at the left
end determines both lists of marks, including their
orders in the suture orientations. Slide them in order. Cutting along
the sutures leaves two disks in which corresponding
arc systems now have identical endpoint pairs.
Isotope them relative to their ends, successively
cutting off outermost arcs.

We explain why this also matches the surface collars.
Aligning the ends uses only the product strip of
returns, away from the marks, and extends by a product
across the bands. With the ends now fixed, concatenate
the displacement of the reference strands with the
straightening of the outgoing sutures. Write $h_t^\sigma$
for this ambient isotopy of the annulus starting at
the identity. Its trace gives the surface in a boundary
collar, since the bypass itself was off the displaced
surface. Let $g$ be the final suture preserving
identification from $N$ to $P$ just obtained. Then
$(h_1^P)^{-1}g h_1^N$ preserves each reference strand.
It is isotopic to the identity through such maps
relative to the ends. Indeed, straighten the restrictions
on the strands, fix their collars and cut along them.
The assertion reduces to the disk isotopy theorem
relative to a boundary collar \cite[Theorem~B]{Smale}. Write $k_t$ for the path
from the identity to this map. Then
$h_t^P k_t(h_t^N)^{-1}$ on successive collar levels
matches the traces and restricts to $g$ on the boundary.
Use product collars at the ends of the paths. This
construction is local and also works without the return
handle.

For (iii) we record the sign rule we will also use
in Lemma~\ref{lem:ranges}. Let $\alpha$ on the surface
boundary and $\beta$ on the suture bound an empty bigon,
with their given orientations. If the two arcs run
from the same initial point to the same terminal point,
the oriented boundary can be written $-\alpha+\beta$.
The stabilization creating the bigon is positive.
If the endpoints are traversed in opposite orders,
the boundary can be written $\alpha+\beta$ and the
stabilization is negative \cite[Definition~3.1]{Li}.
For a fixed summand the doubled label changes by
$+1$ and $-1$, respectively, on creation, by
\cite[Proposition~4.7(3)]{TY}. Removal reverses the change.

In Figure~\ref{fig:displaced} the surface arc between
the marks goes towards decreasing $x$ for both signs.
The suture interval between them has this direction
at $0$ and the reverse direction at $1/2$. Hence the
detours create positive stabilizations for $P$ and
negative ones for $N$. For a strip, introduce them
starting with the strand nearest the relevant suture.
Place each subsequent bigon strictly inside the previous
one along a shorter suture interval. Its interior is
empty at creation. Thus each of the $a_i$ strands
contributes once.

The undisplaced local circles have no marks, so we
must take care in applying the grading formula.
Before making the detours introduce an auxiliary pair
of marks on every circle in the return rectangle by
a finger of the adjacent suture across the parallel
strands, applying the inverse isotopy to the curves.
Take the finger across both strips before either
detour. The parallel copies can then be slid to one
another with the two marks moving in order along the
finger. Thus they give a common weakly admissible
reference grading.
Starting there, the two detours change its label by
$a_i$ and $-a_i$. Starting instead from either displaced
surface with just the original two marks on each local
circle, adding the auxiliary pairs is a sequence of
stabilizations in the return rectangle, ordered as above.
The contributions agree term by term since the returns
are parallel and coherently oriented. The two operations
have disjoint supports. Subtracting cancels the auxiliary
contribution and gives $\lambda_N-\lambda_P=-2a_i$.
No grading of an unmarked circle is used.
\end{proof}

\subsection{A common gluing}\label{subsec:commongluing}

We recall two elementary facts about surfaces. An arc is
always properly embedded. A dual to an arc in a disjoint
system is a closed curve in the interior which crosses that
arc once and misses all the others.

\begin{lemma}\label{lem:matcharcs}
Let $T,T'$ be connected oriented surfaces of the same
Euler characteristic, with a prescribed oriented boundary
identification. Suppose that two systems of disjoint arcs
have corresponding endpoint pairs under this identification.
If cutting each surface along its system leaves it connected,
the boundary identification extends to a diffeomorphism
matching the arcs. The connectedness condition holds if
each arc has a dual.
\end{lemma}
\begin{proof}
Cutting adds one to the Euler characteristic per arc.
The boundary circles of the cut surface are obtained by
following the original boundary intervals and the two
banks of the arcs. Their correspondence, including the
banks, is determined by the cyclic orders, the pairings
and the orientations. The two connected cut surfaces
therefore have the same genus. Extend the prescribed maps
on the intervals and compatible maps on the banks by the
classification of oriented surfaces, using product collars,
and reglue. For the last assertion a dual cut at its
intersection joins the two banks in the cut surface. Thus
regluing cannot decrease the number of components.
\end{proof}

We shall also use the analogous fact for labeled oriented
circles in the interior. Cutting along each circle then
adds two boundary circles and preserves Euler characteristic.
The labels and the orientations specify the correspondence
on the two banks.

Attach both bypass one-handles in each direction, with feet
at the ends of the two attaching arcs, in addition to the
return handle. Use small feet missing all displaced circles.
Denote the cocore disks of the bypass handles by $D_i^P,D_i^N$.
Take the two families of local circles of
Lemma~\ref{lem:annular}, the boundaries of the $D_i^\sigma$,
$\sigma=P,N$, and a single copy of the remaining boundary
of each surface of $\mathcal S$. We call the latter curves
the exterior curves. We use the same exterior curves for
both signs of a surface. A \emph{mark} is an intersection
with a suture.

For clarity we describe the division into local and exterior
pieces. Start on either side with the rectangle between
the two straight sutures in $N_i$. Extend it to the feet
of the return handle, stopping before the outer bends of
the strands. Along the return handle include a strip
adjacent to the suture going back between these feet on
the inside. On the side containing the returning strands
take this strip wide enough to include them all. Leave the
other side of the bands, which carries the exterior
curves, outside. Equivalently, in each of the two regions
of the handle cut the rectangle of the handle lengthwise
between the inner and outer edges, and continue the cut
to the other straight suture at either end of $N_i$.
Include both bypass handles locally. The local sutured
boundary thus contains the whole inner suture of the
return and an interval of the other straight suture, with
the modifications at the bypass feet. In particular the
frontier on either side consists of arcs with ends on
the sutures. The local pieces are disjoint. Every region
left on the exterior side meets an unused suture interval.
Indeed before inserting the handles the cuts across the
straight parts are cuts along proper arcs with distinct
ends. Each new side has a free interval at its ends.
The outer part of the return handle only adds a strip
along these intervals.

Attach an auxiliary product $T\times[-1,1]$ along the
sutures of this enlarged manifold. An auxiliary arc joining
two marks of opposite sign gives a band in the product.
The boundary curves on the two closed surfaces
$\overline R_\pm$ of the preclosure, obtained by alternating
boundary segments with copies of auxiliary arcs, will be
called traces. Orient them using the boundary orientation
of the extended surface on the top and its negative on
the bottom. Thus a gluing carrying oriented traces to
oriented traces closes the surface.

\begin{lemma}\label{lem:traceglue}
After changes of the exterior curves in a boundary collar,
there are auxiliary arcs and a gluing
$h\colon\overline R_+\to\overline R_-$ with the following
properties.
\begin{enumerate}[label=(\roman*)]
\item Each local circle and each $\bd D_i^\sigma$ has
one pairing arc. The arcs at $i$ have duals in a connected
auxiliary piece $\mathcal T_i$, disjoint from all other pieces and
from the exterior pairings. The exterior arcs have duals
outside these pieces.
\item The gluing matches the oriented traces for each
local circle and cocore separately and for each exterior
surface. It is the identity on a reserved one-holed torus
in the auxiliary surface.
\item There are pairwise disjoint neighborhoods $U_{i,\pm}$
on each side containing the local pieces and $\mathcal T_i$, with
$$
                h(U_{i,+})\cap U_{j,-}=\varnothing
                        \quad\text{for } i\ne j .
$$
The exterior traces avoid the neighborhoods.
\end{enumerate}
\end{lemma}
\begin{proof}
First fix the pairings, without specifying the topology
of the auxiliary surface. The local pairings are forced
by the two marks on each circle. We explain the choice
on the exterior, since there may be intersections between
different surfaces there.

Put the exterior boundary curves in general position.
For any two surfaces their oriented boundaries have
algebraic intersection zero on the boundary of the
three-manifold. This follows, for example, by taking the
boundary of the oriented one-manifold of intersection
of the two surfaces. All these intersections occur on
the exterior. Group them in pairs of opposite signs for
each pair of surfaces. Arrange that one member of each
pair lies on the positive side and one on the negative
side. Near each crossing arrange that the two crossing
segments have their four ends on the suture, without
any other crossing or mark on these segments.

Here are details of the last arrangement. In the region
containing the crossing take a thin finger of the suture
to a small disk about the crossing. Approach through an
open sector and surround the crossing by the tip of the
finger. Each branch now meets the tip twice and the
crossing has changed sides. If it was already on the
desired side, repeat inside the tip with a smaller finger.
The paths may cross regular segments, but avoid the finite
set of other crossings. The small disks already prescribed
can be avoided by going round them, leaving their tips
fixed. This construction takes place on the exterior
by the free interval property above. Apply the inverse
isotopy to the curves to keep the sutures fixed. The same
procedure at a regular point supplies marks to any
unmarked boundary component. Use identical changes for
the common exterior part of the two signs.

Pair the ends of each crossing segment with each other.
The signs are opposite. On the side containing the
crossing this produces two circles meeting once, disjoint
from all other traces. On the other side the pairing
arcs enter the remaining traces. Pair all unused marks
of each boundary component in opposite-sign pairs.
There are equally many of the two signs since each trip
round the component changes sides alternately. Each
crossing pair now gives a corresponding pair of
once-intersecting circles on the two closed surfaces.
Their oriented intersections agree, since the orientation
of the negative boundary region is reversed in forming
$\overline R_-$ and both trace orientations there are
reversed.

For each surface count the remaining disjoint exterior
traces on the two sides. If an extra negative trace is
needed, put a small detour across the suture in a regular
positive segment and pair the two new marks with each
other. On the positive side this replaces a subinterval
by a path with the same ends. On the negative side it
adds a circle. The reverse operation with the sides
exchanged supplies an extra positive trace. Use a short
segment next to an existing mark, outside the crossing
segments. Such segments on both sides can be reserved
before the pairing by putting a further small detour
at a regular point of the exterior curve. A surface
without exterior curves requires no adjustment.
This equalizes the counts independently for each surface.
It also gives admissibility. Indeed, after adding the
auxiliary bands the number of boundary circles on the
two sides is equal, so the Euler characteristic of the
extended surface is even. It equals the original Euler
characteristic minus half the number of marks.

Construct the auxiliary surface separately on the local
pieces and on the exterior. At $i$ close the local suture
interval by a free interval $I_i$. Use this circle and the
closed local sutures as the prescribed boundary of $\mathcal T_i$.
On the exterior replace each local interval by the
opposite copy of $I_i$ and keep the closed exterior
sutures. The two boundary lists will be joined along
the $I_i$ to give precisely the sutures of the enlarged
manifold.

For each list start with collars of its boundary circles.
Run the marks radially through the collars and join
each pair of inner ends by the core of a separate
oriented band. Glue a connected surface of large genus
to all remaining inner boundary circles. A transverse
interval across each band closes in this last surface to
a dual loop. The entire construction avoids the free
intervals. Gluing along them gives (i). In particular
the auxiliary arcs for parallel strands have separate
duals.

On each side the union of a local region with its $\mathcal T_i$
is connected. The complement of the union of all
these pieces is connected as well, since every
exterior region meets the connected exterior auxiliary
piece. Remove small regular neighborhoods of the pairs
of once-intersecting exterior circles. Each neighborhood
is a one-holed torus, so the complement stays connected.
The other exterior trace circles have duals there, using
one pairing band per circle. Thus we can also cut along
all these circles without disconnecting the complement.
Reserve a further one-holed torus for the marking.

Enlarge each local region to a subsurface $U_{i,\pm}$
with one boundary component. To do so join distinct
boundary circles by bands in the cut complement. Cutting
the complement along such a band leaves it connected
since the ends lie on different boundary circles. Use
spare handles of the complement to equalize the two
genera for each $i$. There is room to do this by taking
the last auxiliary genus large at the outset. These
enlargements avoid every exterior trace. Within each
enlarged region the local trace circles have duals and
therefore have connected cut complement. The circle
version of Lemma~\ref{lem:matcharcs} matches these
regions, label by label. Match each of the punctured
tori by matching its oriented crossing pair. What
remains on either side after cutting along the disjoint
exterior circles is connected, with corresponding
boundary and equal Euler characteristic by balance.
Extend the boundary maps there and reglue, using the
identity on the marking torus. This proves (ii) and
(iii), in fact with $h(U_{i,+})=U_{i,-}$.
\end{proof}

\subsection{Change of closure after a bypass}\label{subsec:merging}

Let $Y$ be the closure constructed with $h$. On the
reserved torus fix a point $p$ and a nonseparating curve
$\beta$ missing $p$. Use as bundle set the union of the
suspension of $p$ and $\beta$ in a distinguished fiber.
The latter fiber will be denoted by $R$. We can regard
$Y$ as a closure before adjoining the contact one-handles.
In fact a contact one-handle is a product of a band with
an interval and can be moved to the auxiliary product.
We keep the return handles on the sutured side throughout
the comparison.

\begin{prop}\label{prop:localclosure}
The closure $Y$ has the following properties.
\begin{enumerate}[label=(\roman*)]
\item There are framed knots $C_i^P,C_i^N$ giving the
two bypass surgeries. For each knot there is a torus
meeting it once and missing the other knots. These tori
are mutually disjoint.
\item The negative surgery output can be changed to the
positive one by marked excision. On $R$ the regluing in
direction $i$ is supported in
$U_{i,+}\cup h^{-1}(U_{i,-})$. These sets are disjoint
for different $i$.
\item In the excision at $i$ there is a cobordism from
the negative extension of $S_i$ together with vertical
tori to the positive extension. For each $S_j$, $j\ne i$,
either choice of extension is carried to itself, with
vertical tori on the additional input. The same holds
for each $T_j$ of $\mathcal S$. All these comparisons
use the same identification at $i$ and persist after
surgeries and changes of closure in other directions
with the corresponding choices of signs.
\end{enumerate}
\end{prop}
\begin{proof}
Close each bypass arc through its own handle by an arc
crossing the handle suture once. Push this circle into the
interior with the boundary framing. Use disjoint levels
for the pushoffs if necessary. The cocore $D_i^\sigma$
meets its knot transversely once and misses the others.
The rectangle on its pairing arc completes the disk to
an annulus and $h$ closes it to a torus. This proves
the intersection assertions. The corresponding displaced
surface misses the attaching arc, the handle and the
pushoff. Its pairing bands lie in the auxiliary product,
away from the attaching annulus of the two-handle. In a direction with no strands the surface is
unchanged.

Recall the contact two-handle description of the bypass
map \cite[Section~3.3]{BS}, \cite[Section~4]{BSbypass}. The annulus from the attaching
circle to its pushoff caps off by a meridian disk in the
surface-framed filling. The resulting disk is a product
disk, since the attaching circle has two suture marks.
Cutting along it compresses the boundary along the
attaching circle, giving the contact two-handle attachment.
Indeed, cutting the filling solid torus along its meridian
disk leaves the ball of the two-handle with the two disk
faces exposed. Reversing the cut adds a contact one-handle.
Consequently in the output of the surgery we can move
this recovered handle and the unused bypass handle to the
auxiliary product. The surgery trace, with product bundle
set, induces the bypass map under the contact one-handle
identifications. This also identifies the map with
the bypass on $X$ before adding the return handles.
In fact those handles have feet off the attaching
disk. Move their product bands to the auxiliary side
at both ends. This leaves the two closed manifolds,
the surgery trace and its bundle set unchanged. The
one-handle identifications are induced by the identity
in these closures \cite[Sections~3.2--3.3]{BS}. The
same argument works after operations in the disjoint
annuli. This proves (i).

We check the auxiliary surfaces \emph{after} this operation.
Fix $i$ and suppress it in the notation. For
$\sigma=P,N$ the outgoing local auxiliary piece $\mathcal T_i^\sigma$
is obtained from $\mathcal T_i$ by adding two boundary bands, for
the unused and the recovered handle respectively. For
the unused handle its feet miss the selected surface.
For the recovered handle the annulus and capping disk
just described miss it as well. Thus the chosen pairing
arcs still end on the suture boundary. Each dual loop in
the interior of $\mathcal T_i$ remains a dual in $\mathcal T_i^\sigma$.
Here we retain only the arcs of the selected local circles.
In particular no independence assertion about a system
obtained by sliding an arc across another curve is needed.

The identification on the sutured side in
Lemma~\ref{lem:annular}(ii) prescribes a boundary
identification of $\mathcal T_i^N$ with $\mathcal T_i^P$, fixed on the
interface with the exterior. To see that it is defined
on the whole boundary, read the portions attached to
the sutures on the outgoing annulus and the return
strip. These are identical on the two outputs, with
the same ends on the interface. All remaining portions
are the original free boundary. The Euler characteristics
on both sides are $\chi(\mathcal T_i)-2$. The correspondence on
the marks takes each pair to a pair by the order calculation
in Lemma~\ref{lem:annular}. The dual loops show that the
two cut surfaces are connected. Lemma~\ref{lem:matcharcs}
therefore gives a single diffeomorphism of the outgoing
pieces matching every selected arc. Extend it by the
identity elsewhere and take its product with the
interval. Together with the sutured identification this
gives an identification $\widetilde\kappa$ from the
negative to the positive preclosure. In particular it
matches the extended surfaces before gluing. This is
the point of choosing a separate dual for every strand.

Write $f_\pm^\sigma\colon\overline R_\pm\to
\overline R_\pm^\sigma$ for the boundary identifications
from the surgery description of the two preclosures.
The outgoing gluing maps and the positive gluing pulled
back to the negative preclosure are
$$
 h^\sigma=f_-^\sigma h(f_+^\sigma)^{-1},
 \qquad
 \widehat h^N=\widetilde\kappa_-^{-1}h^P\widetilde\kappa_+ .
$$
Put $G_\pm=(f_\pm^P)^{-1}\widetilde\kappa_\pm f_\pm^N$.
The handle transfers and the auxiliary identification
are fixed off the local pieces, so $G_\pm$ is supported
in $U_{i,\pm}$. We now refine the choice of $h$ in
Lemma~\ref{lem:traceglue}. This refinement will allow
us to use the very same parallel copies at subsequent
excision levels.

Let $c_\pm^N,c_\pm^P$ denote the local trace circles
on the original $\overline R_\pm$, with their strand
labels. The maps $G_\pm$ carry $c_\pm^N$ to $c_\pm^P$
with the prescribed orientations and labels. Indeed
the surgery products carry the corresponding extensions
and $\widetilde\kappa$ matches the selected pairing
bands and the sutured strips. The maps $f_\pm^\sigma$
and $\widetilde\kappa_\pm$ are defined on the cut-open
preclosures. Their construction used the pairing arcs
and the local pieces, independently of the identification
of the two boundary surfaces. Thus $G_\pm$ are available
before specifying $h$.

Choose $h$ first on small annuli about $c_+^P$, taking
them to annuli about $c_-^P$. On the inverse images
of the first annuli by $G_+$ prescribe
\begin{equation}\label{eq:annulusgluing}
                 h=G_-^{-1}hG_+ .
\end{equation}
The $h$ on the right has already been specified.
These inverse images are annuli about $c_+^N$. They
may be taken disjoint from the positive and cocore
annuli, and likewise for their images on the other
side. This uses the disjointness of the displaced
families and the use of distinct pairing arcs.
All prescriptions preserve the oriented circles.
Cutting out the annuli leaves the connected complements
of Lemma~\ref{lem:traceglue}. Extend over them as in
that lemma, still matching $U_{i,+}$ with $U_{i,-}$
and fixing the marking torus. The prescriptions for
different $i$ are disjoint. Fix this $h$ throughout.

Pulling back to the original positive boundary gives
\begin{equation}\label{eq:regluesupport}
 (f_+^N)^{-1}(\widehat h^N)^{-1}h^N f_+^N
               =G_+^{-1}h^{-1}G_-h .
\end{equation}
The inverse convention for the regluing has the same
support. Both factors on the right are needed for the
support estimate. Lemma~\ref{lem:traceglue}(iii) proves
(ii). In particular all changes fix the marking. Marked
excision with the mapping torus of the regluing, using
the suspension of $p$ on this extra component, gives
the canonical change up to a nonzero scalar by
\cite[Proposition~6.10]{Li}.

Finally $h^N$ and $\widehat h^N$ carry the same oriented
trace systems on the negative preclosure to their
partners on the other boundary. Their ratio preserves
each of these systems. In the original coordinates
\eqref{eq:annulusgluing} gives $G_+=h^{-1}G_-h$
throughout the negative trace annuli. Thus the ratio
in \eqref{eq:regluesupport} is the identity there.
For every transverse coordinate it is the identity near
the traces by support. In particular the suspended
traces are individual product tori, with no permutation
of the strands. In the excision
cobordism take the product of the surfaces on the
cut-open pieces and the product of the trace curves
with the saddle in the remaining piece. These products
glue along their collars and give precisely the claimed
ends. The marking lies off the traces. For a transverse
coordinate the regluing is the identity near its traces,
for both choices at once. The surgery neighborhoods in
different directions are disjoint and miss the cutting
levels. Use separate parallel levels for the excisions.
By \eqref{eq:regluesupport} a change at one level does
not alter the identification in any other local piece.
This proves the restriction assertion and (iii).
\end{proof}

\begin{lemma}\label{lem:third}
In the closure of Proposition~\ref{prop:localclosure},
$+1$-surgery on $C_i^P$ relative to the boundary framing
gives a closure of the drilled term in direction $i$.
The identification keeps the extensions missing the
positive attaching disk and can be made independently
in any set of directions.
\end{lemma}
\begin{proof}
Write $C=C_i^P$. The one-handle connects ends
of opposite orientations at the two feet, so the
through pieces are $l_1r_3$ and $r_1l_3$. Orient $C$
from the first crossing to the third in the disk and
back through the handle. Its closing arc crosses just
one through piece. The uncrossed piece survives
compression, so it is $l_1r_3$, the only through
pair in the bypass resolution $J$ of
Figure~\ref{fig:resolutions}. Thus $C$ crosses
$r_1l_3$ in the handle. Joining the two banks to
the middle strand gives $l_2l_3$ and $r_1r_2$.

For the third filling use coordinates $(u,v,t)$ with
$u$ along $C$, $v$ to its left in the oriented boundary
and $t$ outward. An arc crossing from $v<0$ to $v>0$
on the outer boundary differs from the corresponding
inner arc by a negative meridian of the pushoff. Indeed
the outer arc followed by the reversed inner one goes
clockwise in the $(v,t)$-plane. In the $+1$ filling the
meridian plus the surface longitude bounds a disk.
Thus on transporting the outer sutures inwards one
inserts one positive trip along $C$ at such a crossing
and the reverse trip at the opposite crossing. This is
the annular twist description of the filling, obtained
by cutting the collar along a transverse annulus and
using the filling disk to identify its two banks.

Read the two crossing paths from $r_1$ to $l_3$
and from $r_2$ to $l_2$, the latter against its
suture orientation. Both go from $v<0$ to $v>0$.
For the first path, the lower end at the first foot
lies on the right bank of $C$ and the upper end at
the third foot on its left bank. For the second path
use the upward direction in the disk.

For an explicit count parametrize $C$ by
$\mathbb R/\bbz$, putting the feet at $0$ and $s$
and the middle crossing at $p$, with $0<p<s<1$.
The disk part runs from $0$ to $s$. Take a strip
along the closing arc in the handle, reaching the
two feet and missing the uncrossed $l_1r_3$. The
first path runs backwards through this strip and the
second crosses the disk part at $p$. Rescale the
transverse coordinate of the full annulus to
$0\le t'\le1$. Up to isotopy we have the following
lifted $u$ coordinates before and after the shear
$u\mapsto u+t'$.
\[
\begin{array}{c|cc}
 &\text{before}&\text{after}\\ \hline
 r_1l_3 &(s-1)t'&st'\\
 r_2l_2 &p&p+t'
\end{array}
\]
Indeed the first path goes from $0$ to $s-1$ since
the handle part of $C$ runs from $s$ to $1$.
Straightening the first arc in the strip and the
second in the disk gives the first column. Corners
can be rounded off the cocore. The difference of
the two coordinates stays between $p$ and $p+1-s$,
strictly inside $(0,1)$. After the shear $0\le st'\le s$, so the first path
stays in the disk. The interval $[p,p+1]$ contains
exactly one copy of the handle interval $[s,1]$. Cutting the handle
along its cocore now joins $l_1$ to $l_2$ at the
first foot and $r_2$ to $r_3$ at the third, leaving
$r_1l_3$ in the disk. This gives $K$ with exactly
the orientations in Figure~\ref{fig:resolutions}.
The resolution calculation in Section~\ref{subsec:annular}
identifies the result. Moving the product handle into
the auxiliary surface gives the asserted closure. The
belt disk and the isotopies of the two paths
are disjoint from the displaced strands. On the auxiliary
side this adds a boundary band away from the selected
pairing arcs and their duals.
All the operations before straightening the sutures lie
in the attaching disk and handle. The straightening is
a boundary isotopy, and the attaching neighborhoods for
different directions are disjoint.
\end{proof}

\subsection{Signed intervals and their restrictions}\label{subsec:triangular}

Write $\mathcal I=(0\rightrightarrows1)^B$, with the two
arrows in each factor marked $+$ and $-$. A signed face
fixes some bits and chooses one arrow in each remaining
direction. For such a face $F$ put
$$
   E(F)=\{\alpha\in\{+,-\}^B:\ \alpha_j
              \text{ is the chosen sign whenever }j
              \text{ varies on }F\}.
$$
Thus $E(G)\subseteq E(F)$ for $F\subseteq G$. Two signed
cubes meet on a union of faces. In particular an arrow
$e\to e'$ is specified by its endpoints and the subset
$A\subseteq\{i:e_i<e'_i\}$ on which the sign is negative.

We record the grading convention for the common-face
construction of \cite[Section~5.3]{TY}. Let $\Lambda$ be
a lattice, let $f_i\in\Lambda$ and put
$$
        b_\alpha(e)=\sum_{\alpha_i=-,\, e_i=0} f_i .
$$
On a face $F$ the difference $b_{\alpha'}-b_\alpha$
is constant for $\alpha,\alpha'\in E(F)$. In the
category $\widetilde{\mathcal I}$ lift the arrow above
from $(e,m)$ to $(e',m+\sum_{i\in A} f_i)$, for
$m\in\Lambda$. This rule respects composition, since
successive arrows change disjoint sets of bits.

\begin{lemma}\label{lem:liftfaces}
On a signed face with completion $\alpha$ the lifts
are copies of that face indexed by $m+b_\alpha(e)$.
Diagrams on the copies, with coherent identifications
on restrictions using the translations
$b_{\alpha'}-b_\alpha$, give a diagram on
$\widetilde{\mathcal I}$.
\end{lemma}
\begin{proof}
On an arrow of the face,
$b_\alpha(e)-b_\alpha(e')=\sum_{i\in A}f_i$.
This proves the assertion about the indices. For the
gluing use the argument of \cite[Lemma~3.1 and (5.16)]{TY}.
Every simplex of $\mathcal I$ determines a smallest
signed face, by the bits changed and the signs actually
used. The initial label of a lift determines a unique
lift of this smallest face. Hence the poset of lifted
faces containing a given lifted simplex has an initial
object. This proves the colimit description degreewise
for simplicial spaces and hence for $\infty$-categories.
Mapping out gives the asserted limit of diagram
categories. In particular one must identify diagrams
along flags of subfaces.
\end{proof}

Use a representative in the differential graded nerve
with vertex complexes the vertex homologies over $\bbC$.
We assume finite support in $\Lambda$ over each vertex.
Such representatives are obtained as in the last step
of \cite[Section~5.3]{TY}. Equivalently one can contract
the acyclic summands at each vertex and use the finite
triangular perturbation series. The contraction at a
vertex is chosen only once.

\begin{lemma}\label{lem:signedtot}
The direct sum over the lifts has a strictly triangular
interval matrix $D$ on the vertex homologies $\mathcal C_e$.
Its entry from $e$ to $e'$ is of the form
$$
           \sum_{A\subseteq\{i:e_i<e'_i\}} t_A D_{e,e'}^A,
                 \qquad t_A=\prod_{i\in A}t_i ,
$$
where the $t_i$ commute and $D_{e,e'}^A$ has degree
$\sum_{i\in A}f_i$. We have $D^2=0$ coefficient by
coefficient. Restriction to a signed face computes its
totalization, up to a common suspension and vertex signs.
An equivalence on a graded face induces a graded triangular
isomorphism of its homology models, with the prescribed
vertex maps on the diagonal.
\end{lemma}
\begin{proof}
Sum the representatives over the lifts of each simplex.
The initial degree determines all subsequent degrees,
including on a composite arrow. Thus taking faces and
composing structure maps use the same lifts. For an
interval take the oriented sum over its maximal chains,
using the order on $B$, as in \cite[Construction~7.7]{Ye}.
All decompositions contributing to the coefficient of
$t_A$ in $D^2$ occur on this one signed interval. Its
totalization squares to zero, giving the assertion.
Keeping one sign in a direction discards the other
sign only on intervals changing that bit.

For use with face restrictions, we spell out the signs.
For an interval $e\le e'$ the coefficient of the oriented
sum of maximal chains is $(-1)^{\sigma(e,e')}$, where
$$
  \sigma(e,e')=|B|-|e'|+
       \sum_{l<j}(1-e'_l)(e'_j-e_j)
$$
by \cite[Construction~7.7]{Ye}. If some bits are fixed, let
$z$ be the number fixed at zero and let $z_j$ count those
before $j$. The difference from the exponent computed in
the smaller cube is
$$
                   z+\sum_j z_j(e'_j-e_j).
$$
The first term is the common suspension, and the second
is accounted for by multiplying the vertex $e$ by
$(-1)^{\sum_j z_j e_j}$. Thus the two conventions agree
after this identification.

A map of diagrams gives a triangular chain map. Indeed,
append its interval as the last coordinate. Its two
diagonal blocks in the totalization are $-D_0,D_1$,
where $D_0,D_1$ are the original total differentials.
On a vertical edge the two contributions to $\sigma$
are equal, so the off-diagonal block $F$ has the given
vertex maps. The equation for this block is
$D_1F-FD_0=0$. With two extra coordinates the block from
$00$ to $11$ gives the homotopy between the two composites.
All these calculations hold coefficient by coefficient
in the $t_A$. In particular an equivalence inducing the
identity at the vertices gives a triangular isomorphism
with identity diagonal in the homology models.

\end{proof}

\begin{remark}\label{rem:commonmodel}
Agreement on vertices and edges alone is insufficient.
For example, on a square put a line at each of $00$
and $11$, of opposite total parities, and zero at
the other two vertices. Both the zero differential
and a nonzero map from $00$ to $11$ have the same
edges, but their homologies have different dimensions.
\end{remark}

\subsection{Surface operators on signed faces}\label{subsec:operators}

We use the joint eigenspace argument of Tang and Ye
\cite[Section~5, especially (5.16)--(5.19)]{TY}.
We make one change in the order of the construction.
We pass to the lifts of Lemma~\ref{lem:liftfaces}
\emph{before} choosing the cobordisms. A negative
step joins a mapping torus to the principal component.
We keep track of this component on the lift, so that
on a common face even the disconnected manifolds
agree. We index each insertion, including each point
and fiber, by the full lifted cube on which it is
first specified. A face carries the lists of all
its completions. Thus we use the proof of
\cite[Theorem~2.15]{TY} on the lifted faces. The
argument below for common auxiliary choices is
needed in addition to the construction on one cube. We remove the resulting one-dimensional factors
only on vertex homology and in the calculation of a
positive face.

\smallskip
\noindent\emph{The finite part of the lift.}
Write $\Lambda=\bbz^{\mathcal S}$. For the moment use
the degrees $f_i$ with entry $-2a_i$ on $S_i$ and
zero elsewhere. They are independent. Use the all-positive
extensions for the simultaneous labels at every vertex.
Their construction and the calculation of the other
labels are given below. The union of the supports at
the vertices is finite. In each coset of $\sum_i\bbz f_i$
meeting this union, take a box
$$
       m=m_0+\sum_i k_i f_i,\qquad 0\le k_i\le N_i
$$
with integral $k_i$, containing the support in its
interior. Thus every edge incident to a nonzero
summand occurs in the box. Include all bits $e$ at every such $m$, even
when the indicated summand vanishes. In direction $i$
the lifted arrows have the form
$$
 (0,t)\xrightarrow{+}(1,t),\qquad
 (0,t)\xrightarrow{-}(1,t+1),
$$
where the entries are $(e_i,k_i)$. Thus the indexing
category in a box is a product of paths with alternating
orientations. A face is a product of vertices and edges
of these paths. Its set $E(F)$ now consists of the
completions to full cubes \emph{in the box}. For each
sign vector there is at most one such completion, and
the constant coordinates can always be completed
positively. Each signed interval between vertices of
the box lies wholly in the box. Consequently we may
extend by zero after taking the prescribed summands.

For $0\le t<N_i$ set aside one labeled copy $T_{i,t}$
of the mapping torus in direction $i$. Choose a different
cutting level $z_{i,t}$ for every copy, with the levels
in successive disjoint intervals in the order on $B$.
At $(e,m)$ use the closed manifold
\begin{equation}\label{eq:liftmanifold}
             Y_e^{\mathbf +}\ \sqcup\
                 \coprod_{i}\coprod_{k_i\le t<N_i} T_{i,t}.
\end{equation}
Here $Y_e^{\mathbf +}$ is the positive surgery closure.
The arrow $(0,t)\to(1,t+1)$ uses exactly $T_{i,t}$,
and a positive arrow uses none. In particular the two
arrows into $(1,t)$ have exactly the same output list.
No choice of generator of a line enters this equality.

For example, let two other coordinates vary and fix
$(e_i,k_i)=(1,t)$ with $0<t<N_i$. This square lies
in two three-dimensional faces in direction $i$.
The positive face starts with the factors $T_{i,u}$
for $u\ge t$. The negative face starts with those
for $u\ge t-1$ and joins precisely $T_{i,t-1}$.
Thus on their common square the same factors are
present on all four vertices, and $T_{i,t-1}$ is
already part of the principal component in both
descriptions. Below we identify the families for the
square itself.

\smallskip
\noindent\emph{The cobordisms.}
Use the sutured manifold obtained by adding the return
handles in Lemma~\ref{lem:annular}. They are fixed in
all directions. The bypass one-handles, on the other
hand, are initially part of the auxiliary product. Moving
them to the sutured side gives the preclosure used in
Proposition~\ref{prop:localclosure}. In the notation of
\cite[Section~2.3]{TY}, $\eta_i=m_i$, the two arcs are
$\eta_i^P,\eta_i^N$, and the sutures at $e$ are
$\gamma_{\mathbf n+e}$ with the return handles added.
The small annuli meet the sutures in the two intervals
of Section~\ref{subsec:annular}. In particular the
bypass in direction $i$ changes exactly $e_i$.

For a complete sign choice $\alpha$ first do just the
surgeries with $e_i=1$ on $C_i^{\alpha_i}$, writing
$C_i^+=C_i^P$ and $C_i^-=C_i^N$. The result is the
closure $Y_e^\alpha$ of \cite[Assumption~2.13(2)]{TY}.
Indeed, the product disk cuts and the two handle
transfers of Proposition~\ref{prop:localclosure}(i)
can be made in any order in the separate pieces.
Only the signs on the operated bits enter. For a
negative operated bit the marked excision of part (ii)
changes just that sign to positive, giving the maps of
\cite[(2.18)--(2.19)]{TY}. We describe the simultaneous
identifications in \eqref{eq:cuttransport} below.

Start each face at its initial vertex in
\eqref{eq:liftmanifold}. In direction $i$ the positive
step is surgery on $C_i^P$. The negative step is surgery
on $C_i^N$ followed by excision with $T_{i,k_i}$. Use
the marked identification with the positive closure
on the output. Compose the two pieces as in
\cite[(2.22), (5.1)--(5.2)]{TY}. All other separate
components carry products.

Use a thin slab at each cutting level and a corresponding
slab on the separate mapping torus. For a positive step
only the surgery neighborhoods are needed. For a negative
step allow also the two slabs and the local piece at $i$
away from the other cutting slabs, as specified below.
Different regions are disjoint. The regluing after
excision is supported on the subsurface of $R$ in
Proposition~\ref{prop:localclosure}(ii). In particular
the surgery neighborhoods in a different direction are
unchanged. For the cutting levels we give the
identifications below. We use the disjoint regions of
\cite[Definition~7.8, Construction~7.11 and
Remarks~7.12--7.13]{Ye}.

Use the product bundle set for each surgery and the
suspension of the marked point across the excision saddle,
keeping the marking curve in the product part. In each
component a parallel fiber outside the slabs and surgery
regions pairs oddly with the bundle. Surgeries preserve
components and excisions join components, so there is
such a witness after every subcollection of attachments.
For \cite[Construction~8.4 and Definition~8.12]{Ye}
use based generators of the fundamental group of each
witness fiber and paths in its product collar. Use
separate small pushoffs of the systems of curves for
the different insertions, in general position with the
surface traces. On a merged component we may keep the
principal witness.
Distinguish the witness curves, which stay in the
common product complement, from the additional curves
needed for suitable neighborhoods. For a disconnected piece expand each homology
insertion over its components, taking the basepoints
and paths on the respective components as in
\cite[Table~1 and Theorem~8.17(4)]{Ye}. In particular
there is no path joining two different components of
an incoming manifold. On each boundary component
augment the witness curves by based loops generating
the remaining mod two first homology. Push these
boundary systems into collars and complete them on
each cobordism piece to generators of its mod two
first homology, with paths to the components of the
insertion as in \cite[Construction~8.6]{Ye}. For a
surgery cube the boundary generators can be taken
from its link exterior, since filling solid tori
introduces no first homology generators relative to
the exterior. For general pieces only the witness
curves and their connecting paths are required to
lie in the common product complement. Take the
additional paths and curves in general position as
in \cite[Definition~8.12]{Ye}.

All pieces meet both ends. Each component of a preceding
cobordism has just one outgoing component. Its restriction
in $H^0$ to the gluing boundary is therefore onto. The
Mayer--Vietoris sequence gives injectivity of the joint
restriction in $H^1$ with mod two coefficients. Thus the
subgroups $\Phi$ in the composition law are trivial, as in
\cite[Section~5.1]{TY}.

\smallskip
\noindent\emph{Identifications at the other cutting levels.}
We record explicitly how the identification in
Proposition~\ref{prop:localclosure} acts on the data for
a second excision. This matters even when the supports
of the two regluing maps are disjoint, since both
excisions use the whole cutting surface.

Identify the levels in the gluing cylinder with
$R=\overline R_+$, going from $\overline R_+$ towards
$\overline R_-$, with $h$ at the far end. For each $i$ put
$$
       A_i=G_{i,+},\qquad B_i=h^{-1}G_{i,-}h,\qquad
       Q_i=B_i^{-1}A_i ,
$$
where we have restored the index $i$ on $G_\pm$.
In this direction of travel the change from $h^N$ to
$\widehat h^N$ inserts $Q_i$, the inverse of the
right side of \eqref{eq:regluesupport}. We use
$\varphi_i=Q_i$ with the convention
$(x,1)\sim(\varphi_i(x),0)$, traversing the cylinder
from $0$ to $1$. Thus $B_iQ_i=A_i$.
By \eqref{eq:annulusgluing} the two maps $A_i,B_i$
coincide on the negative trace annuli, so $Q_i$
fixes these annuli pointwise.
All three maps are supported in $U_{i,+}$, by the last
assertion in the proof of Lemma~\ref{lem:traceglue}.
Maps with distinct indices commute. No commutation at a
single index is needed.

Within a face write $z_i=z_{i,k_i}$ for each
varying negative step, using the initial $k_i$.
Let $L$ be the set of negative steps already completed
in this face.
On the cut-open preclosure use the product of the
identifications $\widetilde\kappa_i$, $i\in L$, in their
disjoint pieces. At a level $z$ between cuts use
\begin{equation}\label{eq:cuttransport}
 H_L(z)=
 \prod_{\substack{i\in L\\z<z_i}}A_i
 \prod_{\substack{i\in L\\z>z_i}}B_i ,
\end{equation}
where $z_i$ is the level of the $i$th excision. The
values at the ends are just the two boundary maps of
the preclosure identification in these coordinates.
The equation
$$
                 H_L(z_i^+)\,Q_i=H_L(z_i^-)
                 \qquad (i\in L)
$$
shows that the maps glue. Here the superscripts refer
to the two sides of the cut. We suppress the lengths
of the inserted product collars.

On a remaining $T_{j,t}$ use the same formula at
$z_{j,t}$ omitting the factor with index $j$, acting
on the fiber and fixing the circle coordinate.
This commutes with $Q_j$. The omission is important
for unused copies in a direction already operated on.
At any other negative step $j$ which is still
to be made the map on its input torus is exactly
$H_L(z_j)$. It intertwines
the two descriptions of the $j$th saddle, since the
same change of fiber coordinates is made on both
inputs. It carries a suspended trace to the suspension
of its image. In particular the data at $j$ include the
change of coordinates on its mapping torus even when
the trace being changed belongs to some $i\in L$.
The marked point and curve are fixed.

For disjoint $L,L'$ the formula for $H_{L\cup L'}$
is the product of the two formulas on the remaining
levels. The same holds on the cut-open pieces and on
the remaining mapping tori. Consequently identifying
the completed negative steps and then restricting to
a smaller face gives the same marked data as making
all the identifications at once. The only collar
choices are increasing interval reparametrizations
fixed near the ends, as in \cite[Construction~7.11]{Ye}.

\smallskip
\noindent\emph{Tangential data on the lift.}
We give details about the almost complex structures
in \cite[Definition~7.8]{Ye}. A diffeomorphism of
marked closures alone gives no identification of such
structures. The path in each coordinate lets us prescribe
them backwards through a negative step. We always use
the cobordism map in its original direction.

Use collars in which a plane field tangent to the
fibers of the gluing cylinder is specified up to
homotopy. To start, this plane field extends over
the piece $Y_R$ cut open along $R$. The normal points
in at one end and out at the other, so the relative
Euler obstruction is $\chi(Y_R)-\chi(R)=0$. This is
the only obstruction since $Y_R$ is connected and has
dimension three. At the vertex with $k_i=N_i$ and all
bits zero realize the field by an overtwisted contact
structure in its homotopy class. Keep a homotopy on
the cylinder to the fiber planes. Here and below we
use relative existence in \cite[Theorem~1.1]{BEM},
with a genuine contact germ on the closed set where
the data are fixed. We may keep an overtwisted disk in
a ball off all the local pieces. We specify oriented
plane fields and such homotopies, taking compatible
complex structures and normals in their contractible
spaces of choices.

For the local construction take disjoint neighborhoods
$V_i$ of the supports of the handle changes in the
cut-open preclosure, continued across the cylinder
by $U_{i,+}$ times the interval. Use the corresponding
pieces after surgery. These neighborhoods exist by
Proposition~\ref{prop:localclosure} and the equality
$h(U_{i,+})=U_{i,-}$. Use slightly larger neighborhoods
for collars. The supports of the coordinate changes
are in their interiors. In a negative step the allowed
region on the principal component consists of the
$i$th neighborhood with the closed slabs of the
\emph{other} directions deleted, together with the
open slab of the step across the whole fiber. Use
nested slabs, leaving a margin on either side of each
cut. Thus the regions of distinct varying directions
are disjoint. In particular on a slab in another
direction a change by $A_i$ or $B_i$ is only a change
of coordinates on a product.

Fix $i$. Proceed in the order
$$
 (0,N_i)\longrightarrow(1,N_i)\longleftarrow(0,N_i-1)
 \longrightarrow(1,N_i-1)\longleftarrow\cdots
 \longleftarrow(0,0)\longrightarrow(1,0).
$$
At a positive arrow apply \cite[Example~7.9]{Ye} to
the framed knot and its two successive meridians,
using small neighborhoods off the selected extensions
and off the cylinder. The contact framing adjustments
can use overtwisted disks in adjacent balls, made by
full Lutz twists on transverse unknots
\cite[Lemma~4.5.3]{Geiges}, inside the same neighborhoods.
Keep a further disk unused. These choices can be
made when choosing the contact germ at the source,
before using it on either incident arrow. The induced
structure at the target is unchanged on the cylinder.

Suppose now that the structure at $(1,t+1)$ is given.
We construct the data for the negative step from
$(0,t)$. On the surgered negative piece off the
excision slab pull back the target data by the
preclosure identification and the two maps in
\eqref{eq:cuttransport}. In particular on every other
slab pull back also the chosen homotopy to the fiber
planes. In the $i$th slab the end germs so obtained
on $U_{i,+}$ are joined through the fiber planes,
using their homotopies. Off $U_{i,+}$ leave the
original plane field and homotopy unchanged. For
precision, the datum being extended in the slab is
a path of plane fields \emph{ending} at the fiber
planes, with the initial value free. Its fiber is
contractible by shortening paths towards the endpoint.
It therefore extends relative to the two end collars
and the lateral collar where the maps are the identity.
One can use the same contraction on the homotopies
for the almost complex data, with a fixed splitting
at the vertical end up to contractible choices.
This gives the formal incoming data on the principal
component of excision.

Extend backwards across the surgery trace. Relative
to the outgoing end and the product exterior this
attaches one dual two-handle. In an oriented
trivialization on the handle the space of positive
orthogonal complex structures is $S^2$. The extension
obstruction is in $\pi_1(S^2)=0$. The collar at the
new incoming end can be made cylindrical. We now
have an almost contact structure on the source,
already contact outside the local piece and on the
reserved slabs of the other directions. Apply relative
existence there, changing the formal structure only
in the free part of $V_i$. Incorporate the resulting
homotopy in an incoming collar of the trace and
concatenate its restriction on the cylinder with
the homotopy to the fiber planes. This also permits
the local choice for the next positive surgery.
No Legendrian condition is needed for the negative
trace.

On $T_{i,t}$ the complement of its excision slab
maps to a subinterval of the outgoing slab. Give
this complement the pullback contact germ and
homotopy. Extend through the missing slab by the
same path construction, using the gluing $Q_i$
at the seam, and realize the extension by a contact
structure relative to the complement. A full Lutz
twist in a ball inside the slab makes this component
overtwisted within the same formal homotopy class. On the
excision cobordism itself use the prescribed products
off the two slabs. In the slabs deform to the fiber
planes on the collars of the saddle and use the
direct sum of the tangent bundles of the fiber and
the saddle there. On the outgoing side use the
reverse homotopy. On the product strips the prescribed
paths agree by pullback, so this interpolation may be
cut off before reaching the outer edges of the slabs.
In particular it does not change the product structures
on the witness collars.

Here are the compatibility details for doing this in
several directions. Perform the recursion for each $i$
with the other coordinates at their starting values.
On the principal component combine the choices on
the disjoint $V_i$, keeping the original structure
elsewhere. On the parts over $U_{i,+}$ in another
cutting slab the successive changes are exactly
pullbacks by $A_i$ or $B_i$, according to the side
of the cut. On a separate $T_{j,t}$ start with the
choice just made for its own negative step and
transport it, including the homotopy, by the other
coordinates along their paths. For the $i$th
coordinate this is the change at $z_{j,t}$ in
\eqref{eq:cuttransport}, inverted when the path
is followed backwards. It is independent of the
position in the $j$th path while the component is
separate. Indeed all levels of direction $j$ are
on the same side of every $i$th cut. The changes
for distinct coordinates commute. On an active
$j$th slab use this same transport on both inputs,
the saddle and its output. Its restriction on the
principal cylinder agrees with the prescribed one
because the other recursions used pullback on that
slab. Hence on every remaining attachment the
transport of the entire cobordism data agrees with
the data there. No invariance of a fixed complex
structure under a mapping class is required.

All product collars in this description can be fixed
first, including the subinterval receiving the cut-open
torus in each output slab. The identifications have
disjoint changes of interval coordinate. Auxiliary
choices of compatible metrics on the plane bundles
can be made on the same pieces and transported with
them. More explicitly, start at the same upper vertex
and extend the metrics along each coordinate path,
keeping the prescribed products in the exterior.
On the cut-open part of the extra torus pull back
the metric of the output, as for the contact germ.
On the remaining handle and saddle pieces extend
relative to these collars using positive Hermitian
metrics. Over an unrelated slab use pullback, so
the extensions in different directions have the same
product restrictions. In particular no diffeomorphism
around a loop is required to preserve a chosen metric.
This gives the supported data of
\cite[Definition~7.8 and Construction~7.11]{Ye}
on every face. In particular the positive faces are
restrictions of surgery cubes of Example~7.9, one
for each $m$.

Write $\mathcal C_e=\SHI(X,\gamma_{\mathbf n+e})$,
with labels given by the all-positive extensions.
In the following statement a block means a restriction
to one simultaneous source degree and the prescribed
target degree.

\begin{prop}\label{prop:gradedcube}
There is a single signed interval matrix $D$ on the
$\mathcal C_e$ as in Lemma~\ref{lem:signedtot}.
Each component with negative set $A$ has simultaneous
degree $\sum_{i\in A}f_i$, where
\begin{equation}\label{eq:surfaceweights}
                     f_i(S)=-2\bd S\cdot m_i .
\end{equation}
Each edge block is the corresponding bypass block
up to multiplication by a nonzero scalar. On an
all-positive face the complex in each degree $m$ is
isomorphic to the homology model of the degree $m$
summand of the corresponding positive surgery face
in \eqref{eq:liftmanifold}, with the distinguished
summands understood. The scalars on different
blocks of an edge need not be specified simultaneously.
\end{prop}

\begin{proof}
We verify the remaining hypotheses of the common-face
construction for the entire basis of
Section~\ref{subsec:cubedata}.

\smallskip
\noindent\emph{Extensions and labels.}
First fix one coordinate $\ell$ corresponding to $S$.
We check \cite[Assumption~2.13(1)--(3)]{TY}.
If $S=S_i$, let $S^+,S^-$
be the displaced surfaces of Lemma~\ref{lem:annular},
with the common exterior of Lemma~\ref{lem:traceglue}.
For $T_j$ use one surface for both signs. Every boundary
component has marks. The local circles contribute one
trace on each side apiece and the exterior trace counts
agree. Thus the parity calculation in
Lemma~\ref{lem:traceglue} gives admissible surfaces.
It is these surfaces which are extended. The intermediate
banded surface with unmarked boundary circles is used
only for the local calculation of the difference of
the labels.

For $\alpha\in\{+,-\}^B$ let $\overline S^\alpha$ be
the closed extension, using $S^{\alpha_i}$ for $S_i$.
It misses $C_j^{\alpha_j}$ for every $j$. At $j=i$
this follows from the displacement and the choice of
feet. At any other meridian the boundary is outside
the attaching picture. Thus surgery carries the
extension by a product. For a fixed completion the pairing arcs are disjoint
and have separate duals after all the handle transfers,
by Proposition~\ref{prop:localclosure}. Intersecting a
relation on the relative classes of the arcs with these
loops shows that every coefficient vanishes. The arcs
miss the marking, and $h$ matches the traces. These
are the strong arc conditions of \cite[(6.8), (A1)--(A3)]{BLSY}.
They are imposed separately for each surface. Different
closed grading surfaces may intersect. The extensions on
$Y_e^\alpha$ therefore give the gradings in
\cite[Proposition~4.7]{TY} and the relative gradings
on $X$ by Lemma~\ref{lem:handlecoordinates}.

If $\alpha_j=-$, let $F_j^\alpha$ denote the suspension
of the oriented traces of $\overline S^\alpha$ at $z_j$.
The excision at $j$ carries the extension together with
$F_j^\alpha$ to the extension obtained by changing
$\alpha_j$ to $+$, by
Proposition~\ref{prop:localclosure}(iii). For an
additional sign choice agreeing on the operated bits
the same construction works. In fact the extension
misses all the same operated knots, and changing a
sign at an unoperated bit only changes the local
choice there. Formula~\eqref{eq:cuttransport} carries
the remaining suspended traces as well. This proves
the assertion for \cite[(2.20)--(2.21)]{TY} at every
partial surgery.

Write $\lambda_\ell$ for the label from the positive
extension in the positive closure at $e$. In those
coordinates the label for $\alpha$ is
$\lambda_\ell+(b_\alpha(e))_\ell$, where for $S_i$
$$
 (b_\alpha(e))_\ell=
 \begin{cases}
     -2a_i & \alpha_i=-,\quad e_i=0,\\
     0 & \text{otherwise},
 \end{cases}
$$
and $(b_\alpha(e))_\ell=0$ for $T_j$. The intersection
number in \eqref{eq:surfaceweights} is computed with
$m_i=-\mu_i$ before banding. It is unchanged after
banding since the core circle lies off the feet and
can be pushed into the interior of $X$. Indeed
Lemma~\ref{lem:annular}(iii) compares the two incoming
displacements with the same exterior. At the outgoing
end their extensions match. In particular a negative
edge preserves the label $\lambda_{\rm in}-2a_i$ of
its source in its own extension, so
$\lambda_{\rm out}=\lambda_{\rm in}-2a_i$ in the
positive coordinates. All transverse operations leave
the comparison unchanged. This gives exactly
\cite[(2.15)]{TY}, the label comparison used in
Step~III of their proof.

\smallskip
\noindent\emph{Simultaneous representatives on a face.}
We verify the support and intersection conditions of
\cite[Assumption~2.13(4)]{TY} for the indexed lists
used in the proof of their Theorem~2.15. We include
every index of \cite[(2.24)]{TY} present on a lifted
face. Two
different indices can specify the same extension on
the principal component and different collections of
tori on the other components. We keep them separate.

Use a normal interval to each oriented extension.
We describe compatible choices of these intervals.
Near $R$ take the product of a normal interval to the
oriented trace in $R$ with the interval in the gluing
cylinder. At the active meridian the local traces of
the two signs are disjoint, and each is matched
separately by the gluing. Choose annular coordinates
there. The matching maps in
Lemmas~\ref{lem:matcharcs} and~\ref{lem:traceglue}
may be taken to preserve the normal coordinate.
Indeed one first matches the two banks with product
collars and then extends over the cut complement.
The same choice is available for the outgoing
identification. On a paired arc use a rectangle, with
end intervals prescribed by the ordered marks, and
extend over the complement as in
Proposition~\ref{prop:localclosure}. On the sutured
side use the corresponding parallel strips in
Lemma~\ref{lem:annular}(ii). The handle transfers
are off these strips. Thus $A_i$ and $B_i$ carry
the negative local traces to the positive ones
preserving the signed normal coordinate. In particular
$Q_i$ preserves each level of the negative traces.
Off this local piece the maps are the identity.

Choose the normal intervals on the positive extension
in the cut-open piece, with these collars, and pull
them back by $\widetilde\kappa_i$ for the negative
extension. This is possible before surgery, since the
selected extension and a small neighborhood miss the
surgery region of their sign. On the common exterior
use the same intervals. The prescribed collars extend
by the tubular neighborhood theorem, using the
coorientation of the surface. For a transverse
meridian the regluing is the identity near these
traces, and for $T_j$ this holds at every meridian.
Thus all the surface cobordisms just described carry
parallel copies at any sufficiently small constant
normal parameter. In the saddle piece one uses the
parallel trace times the saddle.

Choose distinct small parameters $r_\alpha$, one for
each full lifted cube, before taking any restrictions.
On a face we denote the full cubes containing it by
their signs $\alpha\in E(F)$. The parameter belongs
to the full cube throughout.
Write $\overline S^\beta(r)$ for the copy of the
extension with sign $\beta$ at level $r$. For the
index $\alpha$ at $e$ in positive coordinates use
$$
        \overline S^{\beta(e,\alpha)}(r_\alpha),
        \qquad
        \beta(e,\alpha)_j=
        \begin{cases}
        \alpha_j & e_j=0,\\
        + & e_j=1 .
        \end{cases}
$$
The suspended traces use this same choice. Indeed
\cite[(2.20)]{TY} holds at each fixed level $r$ by
the collar construction. A negative step changes
the geometric sign at $j$ to $+$ and retains
$r_\alpha$. Thus two completions can give distinct
parallel copies of the positive extension on a
terminal face. These copies are homologous, so their
$\mu$-operators agree on vertex homology. The index
of a copy and its geometric sign play distinct roles.
If $\alpha'$ changes $\alpha_j=-$ to $+$, the target of
the cobordism for $\alpha$ at $j$ uses the positive
extension at $r_\alpha$, even if the index $\alpha'$
is also present on that face. The latter index uses
$r_{\alpha'}$. We retain both operators there and
compare their joint eigenspaces below. We never identify
chain operators simply because the two surfaces are
isotopic.

We describe explicitly the version of Step~III of
\cite[Section~5.3]{TY} that we use. At each fixed
$r$, \cite[(2.20)--(2.21)]{TY} compares geometric
signs at that same $r$. When forming the joint list
on a face, we take from the family at $r_\alpha$
only the insertion indexed by $\alpha$, for every
coordinate. Thus the auxiliary index for an operator
on the face is $(\alpha,\ell)$, with $\alpha\in E(F)$.
There is no requirement that two different indices
use the same geometric representative at a common
target. We check the product and restriction assertions
for this list directly.
In the positive coordinates at its initial vertex,
a copy for $S_i$ uses sign $\alpha_i$ if $e_i=0$
and sign $+$ if $e_i=1$. Use the components of
\eqref{eq:liftmanifold}. At each vertex include a
suspended trace on $T_{j,k_j}$ precisely when $e_j=0$
and $\alpha_j=-$. This torus exists by the definition
of a completion. All other separate copies in that
direction have no insertion for this coordinate.
Thus a positive step carries a product, and a negative
step uses exactly the suspended trace on the component
which enters the saddle. In a fixed direction the
rule is unchanged throughout the face.

For each full lifted cube $C$ choose also its own
point and distinguished fiber on the principal component
and its own such pair for every label $(j,t)$.
The pair for $(j,t)$ lies on $T_{j,t}$ off the cut
if $k_j\le t$, and on the principal component in the
output slab at $z_{j,t}$ if $k_j>t$. In the joining
step the latter pair is the image of the former by
the product cylinders in \cite[Example~8.22]{Ye}.
For a label already joined at the initial vertex of
$C$, use a parallel pair in this same slab. All the
earlier images in a direction lie off its current slab.

Here are simultaneous choices. In each cut-open torus
reserve a small product interval away from its cut and
the corresponding interval in its output slab. Use
distinct levels in these intervals for the finitely many
$C$, with the same level on both sides of a join.
Use a further interval off all the slabs for the
principal fibers. A transverse step transports a whole
level to a whole level by \eqref{eq:cuttransport}.
Take distinct points in the fixed marking region off the
bundle set, the fibers and all other insertions. Thus
the pairs are products in the required pieces. Even
when two fibers in an output are parallel, we keep
both indices until we take spectral summands.

In particular the incoming list of surfaces, including
the vertical tori, is independent of which varying
direction is taken first. In each such direction the
surface cobordisms are those of \cite[(2.22)--(2.24)]{TY}
with the indicated parallel copies. They are
products off the regions specified above. This is
the support condition in \cite[Definition~8.18]{Ye}.

\smallskip
\noindent\emph{Intersections for the full list.}
We check the condition in \cite[(2.24)]{TY} with
\emph{all} the surface coordinates and all completions
on the face present at once. The reason for using a
basis with only one coordinate at each meridian is the
following separation property.

For $S_i$ the two displacements can be made in boundary
collars of its local circles. Their attaching strips, the
two choices of local pairing bands and their traces in the
gluing cylinder are confined to the $i$th local piece.
All other coordinates miss these sets. Indeed their
boundary curves avoid the straight annulus and return
handle there, their pairing bands are exterior or in
other pieces, and their traces miss $U_{i,\pm}$ by
Lemma~\ref{lem:traceglue}. Take the collars thin enough
to miss the interiors of the other surfaces as well.
The two displacements agree on the remaining part of
$S_i$. We take this part literally the same, with the
same normal coordinate, for both signs. The transition
where the two displacements come together lies inside
the collar just chosen. This choice persists at the
outgoing end since $\widetilde\kappa_i$ is the identity
off the local construction. At the other meridians it
preserves the common part, by \eqref{eq:cuttransport}.

On the common parts put the central surfaces in joint
general position in the three-manifold, relative to
the product collars at the cuts. On a cutting surface
the exterior traces already have transverse double
points only, by Lemma~\ref{lem:traceglue}. Near a double
point take the two trace coordinates as a chart and
use the same chart on the matched pair. This is
compatible with the gluing by matching the neighborhoods
of the two crossing pairs first. The interior perturbations
can be made once in the cut-open manifold, away from
all the prescribed local pieces. In particular they do
not move an extension across any of its surgery knots.
Take the normal intervals there after this perturbation.

The following bounds now hold for small distinct levels
$r_\alpha$. On the common parts there is at most one
sheet per coordinate through a point, even for different
signs, since there is just one normal interval for that
coordinate there. Four different central surfaces have
empty intersection, and three different traces have
empty intersection on a cut. These properties persist
for sufficiently small parallel copies by compactness.
In each local collar, including its transition, only
one coordinate occurs. Its copies of either sign are
disjoint among themselves, so at most two sheets occur.
The same reasoning applies to the suspended traces
on each mapping torus. To obtain transversality where
the two families of one coordinate meet, take the
pair of their normal coordinate functions on their
overlap and choose $(r_\alpha,r_{\alpha'})$ a regular
value for every pair of different completions using
the two signs. This is possible by Sard's theorem,
also on the cutting surfaces, since the list is finite.

Thus the product pieces have no quadruple intersections
and in the saddle piece the trace curves times the
saddle have no triple intersections. Put the distinguished
fibers at separate levels in the product collars off
the active cuts, where there are at most two sheets,
including the fibers in previously joined pieces. Put the
point insertions off these surfaces. Adding these
operators still gives no quadruple intersection
\cite[Example~8.22]{Ye}. All conclusions hold in
particular on a single varying edge with every other
bit fixed at zero in the interior of a box. This
includes the entire list with $\alpha_j$ prescribed
in direction $j$ in \cite[(2.24)]{TY}. A boundary
face only requires a sublist. For the all-positive list the
extensions and their cylinders are in the common
surgery complement.

\smallskip
\noindent\emph{Restriction of the operators.}
For $F\subset G$ we have $E(G)\subset E(F)$.
We compare the restriction of the list on $G$ with
the sublist on $F$ indexed by $E(G)$. It suffices to
fix one varying bit $j$. At its source retain
\eqref{eq:liftmanifold} and all the prescribed
insertions. At the target a positive step changes no
separate factor. A negative step from $(0,t)$ removes
$T_{j,t}$, moves its distinguished pair to the specified
slab for each retained index, and gives the positive local surface at the
unchanged level $r_\alpha$. These are precisely the
data at $(1,t+1)$, including the pairs for all the other
copies. At any remaining active negative step $l$ use
$H_{\{j\}}(z_l)$ on both inputs of the saddle. It carries
the trace and its suspension to the prescribed ones,
even for the coordinate $S_j$. The same calculation
applies to a fixed zero bit with a suspended trace.
Fixing several bits gives \eqref{eq:cuttransport},
independently of the order. In particular there is no
deletion of a tensor factor in any face comparison.

For the surface cobordisms the additional choices in
\cite[Construction~8.9]{Ye} can be made on these same
pieces. Indeed the local change to the product is the
trace circle times the saddle, with a product collar
by \eqref{eq:annulusgluing}. Take the spin structure
induced on the circle from the cut surface and a spin
structure on the saddle, gluing the product to the
unchanged parts along its interval seams. More
precisely, cut the incoming principal surface along
the traces at all negative steps of a fixed completion.
Choose a spin structure on the original surface.
The two banks at a cut inherit the same circle spin
structure under the collar identification. Thus the
product spin structure on the circle times the saddle
restricts to the prescribed ones on the seams, which
are annuli. Glue on these disjoint annuli and use the
induced structures on the additional tori and on the
output. This construction restricts to any subcollection
of the cuts, since their collars are disjoint.
The surface cobordisms for the grading
coordinates miss the bundle set and its trace, so
one may use the trivial lift there in the bundle
set model of \cite[Construction~7.10]{Ye}.
The distinguished fibers have product cylinders and use fixed lifts along those cylinders.

For each insertion use the endpoint identifications of
\cite[Constructions~8.5 and~8.9]{Ye} on its own full
cube. In particular the isomorphism in \cite[(8.16)]{Ye}
on a broken family is the composite of the pullbacks
on its pieces. We use the choices on the ordered pieces
and their identified faces in the proof of
\cite[Theorem~8.21, p.~116]{Ye}. Each insertion occurs
on just one full cube and its restrictions. Thus, for
a given insertion, all the requirements on these
identifications already occur in that one construction.
We never have to compare two isomorphisms of determinant
lines chosen for different completions.

\smallskip
\noindent\emph{The diagram to be constructed.}
Write $P_C$ for the indices of the grading surfaces and
the point and fiber pairs of $C$, counting a pair as two
indices. For a face $F$ in the box put
$$
                  P(F)=\coprod_{C\supseteq F} P_C,
             \qquad K=\Delta^1/\partial\Delta^1 ,
$$
where $C$ runs over full lifted cubes. In particular,
$P(G)\subseteq P(F)$ for $F\subseteq G$. In the product
of the box with $K^{\coprod_C P_C}$ form the simplicial
subset
$$
                    A=\bigcup_F F\times K^{P(F)}
$$
by using the vertex in the unused factors. We use
\cite[Theorems~8.20--8.21]{Ye} in the form of
\cite[Section~5.3, following (5.19)]{TY}. We specify
the common auxiliary data on $A$ before taking
eigenspaces. In particular, on $F\subseteq G$ the
comparison is on $F\times K^{P(G)}$. In general neither
full list of two different completions is the list
on their intersection.

\smallskip
\noindent\emph{Parameter faces.}
A nondegenerate simplex of $A$ is described by its
initial lifted vertex and successive nonempty blocks
$B_1,\ldots,B_s$ of changes. A change is a geometric
arrow in a coordinate of the box or a traversal of the
edge of one $K$ factor. No coordinate changes twice.
Indeed a nonconstant simplex of $K$ is a unique
surjection onto $\Delta^1$ followed by the quotient.
The geometric changes span a smallest face $H$, a
vertex if there are none. The active insertion indices
form a subset $T\subseteq P(H)$. Every occurrence of
this simplex uses precisely the data on $H$ with these
indices. An inactive insertion has no section condition
and no parameter.

Use the normalized charts of
\cite[Definition~5.8, Construction~7.14 and the proofs
of Theorems~8.20--8.21]{Ye}. In chronological order
the gap between $B_i$ and $B_{i+1}$ is $q_{s-i}$ on
$Q=[0,\infty]^{s-1}$. A tie is a single block. At
$q_{s-i}=0$ merge the two blocks. At $q_{s-i}=\infty$
split the word there, starting the second piece at the
lifted vertex reached by the first. An insertion belongs
to exactly one piece, the one containing its change.

More generally fix disjoint sets of zero and infinite
gaps. Merge at the former and cut at the latter, obtaining
words $I_0,\ldots,I_b$ in chronological order. Write
$H_j$ for the geometric interval traversed by $I_j$
and $T_j$ for its active indices. Then
$$
 H_j\subseteq H,\qquad T=\coprod_{j=0}^b T_j,\qquad
 T_j\subseteq P(H_j).
$$
On this stratum prescribe, in the order of
\cite[(5.15)--(5.16)]{Ye}, the family
$$
  Q_{I_b}\times\cdots\times Q_{I_0},\qquad
  \big(\operatorname{pr}_b^*a_{I_b},\ldots,
              \operatorname{pr}_0^*a_{I_0}\big),
$$
where $a_{I_j}$ includes the data for $T_j$ alone.
This includes the case in which $H_j$ is a vertex
and $T_j$ is nonempty. The piece is then the family
of insertions on a cylinder of \cite[Theorem~8.20]{Ye}.
In particular an insertion going down a long neck
can be at unbounded distance from both adjacent handle
attachments. It then belongs to an intervening cylinder,
with the full component list at that vertex.

The prescription agrees under further restriction.
Merging consecutive blocks takes their union, and
cutting records the same intermediate lifted vertices
in either order. Each factor retains the same indices.
The identifications of the surfaces, bundles and
cobordisms on $H_j$ are the restrictions already checked,
including on components which have joined before $I_j$.
The parameter projections compose, and the compositions
of the bundle identifications agree by associativity
on each ordered list of pieces. This proves compatibility
at corners. It also shows why a subdivision by the
geometric times alone would not suffice.

\smallskip
\noindent\emph{Relative choices on the charts.}
We explain in detail the use of the relative construction
in \cite{Ye}. For a fixed $H$, all the indices of $P(H)$
can be used together. Their incoming data are independent
of the first direction, their cobordisms are supported
as in \cite[Definition~8.18]{Ye}, and the intersection
bound was checked for the whole list. Order the geometric
faces by increasing dimension. The restrictions of
the list for $H$ to the earlier faces are on
$\partial H\times K^{P(H)}$. On a proper face $H'$ these
come from the sublist $P(H)\subseteq P(H')$. They agree
on intersections by restriction to the same indices.
Here $\partial H$ denotes the union of the proper cubical
faces.

First choose the geometric data without sections. Fix
the metric and primary perturbation at each lifted vertex
once. Use \cite[Construction~7.11]{Ye} on the geometric
intervals, with the product collars and bundle
identifications above. Treat a negative step as the
composite supported cobordism, keeping its intermediate
collar. Choose the boundary curves and suitable
neighborhoods of \cite[Constructions~8.4, 8.6 and~8.9]{Ye}
on each piece for every index present there. On a
cylinder translate its boundary curves with its
neighborhood. Use the common link exterior for the
positive surgery list. The conditions on smallness
and general position are finite, also on the intermediate
pieces of the negative steps.

For the ordinary charts use the smoothing and secondary
perturbation construction of \cite[Definitions~5.19--5.20
and proof of Proposition~5.23]{Ye}. First do the charts
without insertions. In the charts with insertions use
the translated unperturbed cylinders, cutoffs and
remaining end collars of \cite[proof of Theorem~8.20,
p.~113]{Ye}. Keep the data without insertions fixed.
In either construction use each chart only once. Within
$H$ take smaller active sets first and, for the same set,
shorter block words first. Zero faces have shorter words.
At an infinite face each piece either has smaller
geometric interval or, if it contains all the geometric
changes, has fewer insertions. In the latter case the
other pieces are insertion cylinders. The same rule
starts the construction at a vertex.

Thus the prescription on the boundary of a new chart
is already given. The cobordisms on both sides of a
break have no closed components. Near an infinite
gap use the common
primary perturbation at the intermediate end and the
two secondary terms on the adjoining collars in
\cite[(5.47)]{Ye}. For several breaks use separate
necks. Extend relative to the identified faces by
\cite[Proposition~5.1 and proof of Proposition~5.23]{Ye}.
For disconnected cobordisms over a common parameter
space impose regularity for each subunion as there.
With the matching critical points fixed, the different
broken pieces have independent parameters and their
regular spaces form a product. Components sharing
one parameter instead use the fiber product over
that parameter.

For the sections use the joint choice in
\cite[Definition~8.12 and proofs of Theorems~8.20--8.21]{Ye}.
This choice is made after the preceding construction
on \emph{all} the charts.
Fix one dimension bound larger than
$1+\sum_p(4-\deg\beta_p)$ for all the lists, with
$\beta_p$ the point or surface class. On a family
$G\times I^S$ of that definition the metric and
perturbations are independent of $I^S$. A section
for $p$ uses only $G$ and its own parameter $t_p$,
if present. Use the common endpoint sections, and
glue the successive interpolations for a single index
as in \cite[p.~116]{Ye}. On a broken piece use the
pullback from that piece. In the componentwise
expansion of \cite[Theorem~8.17(4)]{Ye} a term
for an insertion selects one component of the piece.
The index stays on that piece in every term.

To check the indexing of these pullbacks for $p$,
erase the other insertion changes, retaining all
geometric changes. On the finite part empty blocks
drop out and the intervening gaps add. At a stratum
a break separates the surviving blocks exactly when
a gap between them is infinite. A piece left with
no change disappears. In particular, cutting off a
cylinder carrying only other insertions prescribes
no new endpoint of the interpolation for $p$.
This rule only locates $p$ on the pieces. We use
the product collar construction above for the
smooth data near multiple breaks. We do not pull
back the perturbations by adding compactified gap
coordinates.

Here is the simultaneous regularity argument.
Include every incident chart in the tests for the
endpoint sections before fixing them, and then for
the interpolating sections relative to the endpoints,
as in \cite[Definition~8.12]{Ye}. In the first step
include all tests involving only endpoint values.
For mixed tests the subcollection already at endpoints
is therefore transverse. On this locus one varies
the remaining sections in the second step.

Indeed a local variation in the allowed variables of
one index can be made on its representative and pulled
back at every occurrence. It gives the same fiber
values under the specified bundle identifications.
To extend it, first use a cutoff on the representative
away from its proper faces. Extend to incident families
in increasing order of dimension, on their individual
parameter spaces before taking the pullbacks for
other indices. For an endpoint start with its extension
on the interpolation collars. On each further boundary
the prescriptions agree on intersections by the
merging and cutting rule. Extend by collars and a
partition of unity, keeping the zero section fixed in
degree two \cite[Construction~8.9]{Ye}. This is a
linear extension problem for variations of sections
in fixed bundles. On a piece obtained by translation
use the translate of the variation. For a single
index all of these extensions take place within the
one full cube carrying that index, with the extra
surgery families below for a positive cube.

In any one transversality test each active index
occurs just once. In particular identifying occurrences
of the same variable on different charts never
identifies two variations in one test. The variations
just described give the independent normal directions
to the rank strata or zero sections used in
\cite[Definition~8.12]{Ye}. Apply its parametric
transversality argument simultaneously for all
subcollections and lower-charge strata. There are
finitely many charts and lists, so the intersection
of the residual conditions is residual. On broken
strata the conditions separate over the independent
factors displayed above, with each insertion on only
one factor. This proves the required relative assertion
without prescribing an independently chosen enhanced
diagram on the boundary of a cube.

\smallskip
\noindent\emph{Counts and restrictions.}
The compactness estimate of \cite[proofs of
Theorems~8.20--8.21]{Ye} applies on each piece.
A bubble can remove conditions of total codimension
at most six, by the intersection bound and the
general position of the auxiliary curves. With $l>0$
bubbles the remaining expected dimension is at most
$1-8l+6l<0$. For ordinary trajectory breaking at the
ends, the restrictions on the compact piece ignore
the end trajectories as in \cite[(8.11)]{Ye}. These
terms give the two internal differentials in
\cite[(8.25)]{Ye}.

Orient the charts in the order $q_1,\ldots,q_{s-1}$.
At a break in $q_j$ the outward normal contributes
$(-1)^{j-1}$, at zero $(-1)^j$. The remaining coordinates
at a break are in outgoing-to-incoming order. Thus the
broken count with product orientation is the outgoing
map composed with the incoming map, summed over the
matching critical points, by \cite[(6.4) and
Theorem~8.17(4)]{Ye}. Further breaks give the iterated
composition with the same ordering.

More explicitly, let $M(I)$ be the oriented count for
the word $I$ of $s$ blocks. Write $I_{\le i},I_{>i}$
for its two parts at $i$, and $I/i$ for the word
merging blocks $i,i+1$. Then
$$
 \partial_+ M(I)-(-1)^{s-1} M(I)\partial_-
 =\sum_{i=1}^{s-1}(-1)^{s-i-1}
 \big(M(I_{>i})M(I_{\le i})-M(I/i)\big).
$$
At a corner the two boundary orientations differ
by the interchange of the normals. No choice of
completion enters these signs or the complex normal orientations of the
section conditions.

For example, fix one coordinate at $(1,t)$ and
vary two others, $x,y$. The two orders of the bare
square have the same zero face. Each infinite face
uses the edges through its own intermediate vertex.
The homotopy on this square is the very same count
whether the fixed bit came from $(0,t)$ or $(0,t-1)$.
For a retained insertion $p$ consider the word
$x|p|y$. At the corner $q_1=q_2=\infty$ both orders
of restriction give
$$
                 M(y)\,M(p)\,M(x),
$$
where $M(p)$ is the cylinder operator at the vertex
after $x$. The two incident faces give opposite signs.
The marked count agrees between the square and
each completion carrying $p$. An insertion of the
other completion has its own index. Counts involving
both indices are made on the square with its enlarged
list. The same argument applies to every word.
The dg nerve identities and agreement on opposite
insertion faces now follow as in
\cite[Theorems~8.20--8.21]{Ye}. We have constructed
one diagram on $A$.

The extra families for the positive surgery triangles
use just the list of the full positive cube. We include
these families in the relative choices above, as in
\cite[proofs of Theorems~7.16 and~8.21(3)]{Ye}. All
insertions for this list are in the common product
complement. On an additional $S^3$ face the local
punctured piece is fixed and every section condition
is on the complement. The lower bound on dimension
there is $0-1+3=2$ as in \cite[p.~114]{Ye}. These
faces therefore contribute no boundary term. Only
the original positive surgery diagrams are shared
with the mixed construction. In particular, at a
corner with an ordinary breaking face, the fixed
punctured piece is unchanged and the complementary
pieces have precisely the restrictions just described.

\smallskip
\noindent\emph{Coherent endomorphisms.}
Replace the $K$ factors in $A$ by the nerve $B\mathbb N$
of the free monoid and denote the resulting union by
$A'$. A finite intersection of the pieces is empty or
the common geometric face times the factors indexed
by the intersection of the lists. Indeed two different
edges of a coordinate path meet in at most one vertex.
The map on each such intersection is a categorical
equivalence by \cite[Definition~2.6]{Ye}. The inclusion
$A\to A'$ is therefore a categorical equivalence by
induction on finite unions, since the pushouts along
these monomorphisms compute homotopy pushouts in the
categorical model structure. Extend once along this
trivial cofibration into the dg nerve over $\bbC$.
Writing $\mathcal D$ for the derived $\infty$-category
of two-periodic complexes over $\bbC$, we obtain
$$
 \mathcal X_F\colon F\times B\mathbb N^{P(F)}
                      \longrightarrow\mathcal D .
$$
For $F\subseteq G$, restriction of $\mathcal X_G$
agrees on all simplices with forgetting the indices
$P(F)\setminus P(G)$ of $\mathcal X_F$. Restriction
along $K^r\to B\mathbb N^r$ induces an equivalence of
functor categories, also in the presence of the
surgery parameters. Thus the positive comparison
of \cite[(8.29)]{Ye} is preserved.

\smallskip
\noindent\emph{The mixed condition.}
For every distinguished pair prescribe the eigenvalues
$2,2g(R)-2$. Each completion alone supplies at
least one pair on every component. On vertex homology
the further pairs on that component impose redundant
conditions, since the points are homologous and the
fibers are parallel \cite[Corollary~2.10]{TY}. Each
separate mapping torus contributes its distinguished
line by \cite[(5.7)]{TY}. For a grading surface the
operator on homology is the sum of the principal
operator and the operators of the suspended tori on
the indicated factors, with identities on the other
factors. These latter operators have only eigenvalue
zero on their lines \cite[Section~5.3, (5.15)]{TY}.
These statements are used to determine the joint
spectrum at a vertex. The tensor factors are still
present in $\mathcal X_F$.

For each completion prescribe the vector
$m+b_\alpha(e)$ at $(e,m)$. It is constant along
the lifted face by Lemma~\ref{lem:liftfaces}.
Take the joint summand $Z_F$ for all these labels.
For $F\subseteq G$, the joint summand for $P(G)$ on
$F$ is the direct sum of the finer summands with
those labels by \cite[Corollary~2.8]{TY}. Even one
completion determines the whole vector $m$ at a
vertex, by the comparison of labels above. Hence
every other summand in this sum vanishes pointwise
and so vanishes in the diagram category. This gives
an equivalence $Z_F\to Z_G|_F$.

We include the coherence of these equivalences.
Before forgetting the retained operators, the map
is the factorization of the inclusion into the
underlying diagram through the indicated spectral
summand. The projection to that summand is right
adjoint to the inclusion of its full subcategory
\cite[Theorem~2.7 and Corollary~2.8]{TY}. The
factorization with the prescribed composite thus
has contractible space of choices. On a flag, first
forget to the shortest list. All the composites
factor the same counit into the original diagram.
The same universal property supplies their homotopies
and all higher compatibilities, by extension over
successive simplices in this contractible space.
This is the common-face argument of \cite[(5.16)--(5.18)]{TY}
on the finite lift.

Glue by Lemma~\ref{lem:liftfaces}. On vertex homology
choose homogeneous generators of the separate lines
in a fixed tensor order. This identifies the prescribed
summand with $(\mathcal C_e)_m$ as a vector space.
On any lifted arrow first take the entire distinguished
summand. Its map is the original bypass up to a unit
by Proposition~\ref{prop:localclosure} and the marked
excision isomorphism. The joint inclusions at the ends
are the inclusions of the specified blocks of that
map. The choice is made at
each lifted vertex, so the scalar is allowed to depend
on $m$. Put constant tensor factors in the same order
at the two ends of each arrow, using graded interchange
\cite[(6.3)]{Ye}. For an active negative component
use the ordinary insertion $x\mapsto x\otimes a$
of its generator, in the order principal component
first as in \cite[(2.18)]{TY}. Moving this line
next to the principal component permutes only
separate lines. Thus the permutation sign is
independent of $x$. The identifications on the
other separate components act on their lines by
units. This comparison is on vertex homology. With the incidence signs of
Lemma~\ref{lem:signedtot} the direct sum gives $D$.
On a positive face retain just the list of its full
positive completion, including the pairs in that list.
The same equivalence
identifies its degree $m$ diagram with that summand
of the positive surgery diagram at $m$. Totalizing
gives the asserted isomorphism by
Lemma~\ref{lem:signedtot}.
\end{proof}

Use this representative from now on. Denote its all-positive
differential by $D^+$ and the specialization $t_i=1$ for
$i\in V$, $t_i=0$ otherwise, by $D(V)$. Both square to
zero by the signed interval equations. We write $\psi_i^\pm$
for the signed edges in direction $i$. Write
$\Psi_i^\pm$ for fixed representatives of the geometric
bypasses. Thus on each source summand $\psi_i^\pm$
is a nonzero scalar times $\Psi_i^\pm$, with no
condition on a zero block. This distinction will be
important in using surgery triangles.

\subsection{The positive faces}\label{subsec:positive}

For $V\subseteq B$ put $E=B\setminus V$. For a bit vector
$e$ on $V$, let $A(e)$ be the homology of the all-positive
$E$ face with $V$ fixed at $e$. Here we take the totalization
with all its higher maps. Write $W(\mathbf t)$ for the
sutured instanton group with the directions in $E$ at the
drilled sutures and those in $V$ at the integer sutures
$\mathbf t$. We also allow an index in $V$ to be filled
by the corresponding two-handle.

\begin{lemma}\label{lem:positiveface}
We have
$$
                \dim A(e)=\dim W(\mathbf n|_V+e).
$$
For any fixed face this equality holds in the crossing
degrees, up to a translation. Here the indices on $A(e)$
are the linear combinations $\lambda(D_q)$ of
Section~\ref{subsec:cubedata}. In particular there is an
isomorphism
$$
          H(\mathcal C,D^+)\cong\SHI(X,\gamma_\varnothing)
$$
respecting relative parity and the surface degrees up to
translation.
\end{lemma}
\begin{proof}
Work first in one degree $m$ of
Proposition~\ref{prop:gradedcube}. The separate
components in \eqref{eq:liftmanifold} are constant on
this positive face. Keep them and all the distinguished
pairs of the positive completion during the cofiber
calculation. Fixing the bits in $V$ gives
the surgery cube on the remaining knots in the closure
obtained by the indicated surgeries. This is restriction
before taking cofibers \cite[Remark~7.12]{Ye}. The
distinguished surface, point and all-positive extensions
are in the common complement and are carried by products
by Proposition~\ref{prop:localclosure}. Use the trivial
subgroups as above. Here we use precisely the sublist
with completion $\mathbf +$ of Proposition~\ref{prop:gradedcube}.
We first forget the other completions, including when a
fixed bit is zero. Thus no surface carried by an excision
is needed for the surgery calculation. The positive
extensions, the distinguished fiber and the point lie off
the surgery regions, including the meridians used in the
triangles. The no quadruple intersection assertion was
checked for this same list. Apply \cite[Theorem~8.21(3)]{Ye}
in decreasing order in $E$ as in \cite[Remark~7.18]{Ye}. The cofiber
square is compatible with the remaining surgery directions
and the indicated operators. Passing to simultaneous
generalized eigenspaces preserves it by the direct sum
decomposition \cite[Sections~3 and~4.2]{TY}. The dual
tori of Proposition~\ref{prop:localclosure}(i) for the remaining
curves survive the fixed surgeries. Puncturing each such
torus gives a surface bounding the extra meridian in the
link exterior. Thus the extra bundle sets can be removed
at the final vertex by \cite[Remark~7.19]{Ye}.
Equivalently, the punctured tori persist in the
simultaneously filled manifold and show that the two
bundle sets define the same second Stiefel--Whitney
class. An isomorphism of bundles over the identity
intertwines the point and surface operators. No
identification of the other two maps of a surgery
triangle with bypass maps is needed here.

At this final vertex use the tensor product on
homology \cite[Proposition~6.1]{Ye}. The separate
components contribute only their distinguished lines.
On the principal component each extra pair is redundant
and the all-positive grading operators have no insertion
on any separate component. The resulting graded group
in degree $m$ is thus the degree $m$ part for the
principal filling alone.

We check that the reference for these degrees is
independent of $m$. In the positive coordinates the
principal marked closure, the framed positive link
and the all-positive extended classes are fixed.
The contact approximations are transported back by
framed isotopies off these extensions. The parallel
levels at different lifts give homologous surfaces in
the link exterior, hence also after the third fillings.
Consequently all degrees use the same closed surfaces
in homology on one fixed principal output. A degree
outside the boxes is zero there as well. Indeed apply
the positive surgery calculation to the whole grading
table of any one positive cube before selecting $m$.
If the vertex support is empty, use the ordinary
positive surgery cube without extra components.
In either case a degree absent at every vertex is
absent on the output. This justifies taking the sum
of the comparisons over $m$.

The third sutures for the positive bypasses are the drilled
ones by Lemma~\ref{lem:third}. For the surface comparison use
the stabilized representatives disjoint from the positive
bypass arcs. The contact handles for each local replacement
can be taken off these representatives. Away from the
boundary collar their parts in $X$ are unchanged, and the
isotopy identifying the third sutures preserves their relative
classes. If a temporary contact one-handle carries bands
on the extension, use Lemma~\ref{lem:handlecoordinates}
before removing it. The bands are in the collar and in
the added handle, so evaluation on each closed curve in
the interior of $X$ is unchanged. This gives the relative
version of the disjoint surface comparison in
\cite[Theorem~1.4]{TY}. The boundary of $X$ is connected.
Consequently the change to the chosen representatives of
the same classes translates their degrees by constants
\cite[Proposition~4.7(3)]{TY}. Apply
Lemma~\ref{lem:coordinates} on $X$ with these sutures to
read off the crossing degrees. In particular one vector
translates the entire degree table on the face. A linear
functional of the crossing degrees has the corresponding
scalar translation. This argument gives no relation between
translations on different faces.

For $E=B$ we also check the parities under this
sum. Fix reference parities on the principal positive
cube, including the third vertices of the surgery
triangles, from one choice of almost complex data
with the cone suspensions. For another lift first
compare the principal complexes without the constant
tensor factors. Changing the complex reference on
an end changes the parity by a constant, the index
modulo two of the interpolation between the two
references \cite[(6.1)]{Ye}. These constants agree
at the two ends of each fixed surgery cobordism.
Indeed use the same connection with fixed limits
on the identified trace and apply index additivity
with the two choices of complex references as in
\cite[(6.5)]{Ye}. The capped indices are both even.
This calculation only uses the linearized operators,
so the cobordism map need not be nonzero. Thus the
change is constant over the positive cube and its
successive third terms. The separate distinguished
lines contribute another constant throughout this
calculation. Shifting back by the common constant in
each $m$ gives the reference parities both at the
vertices and at the final term. In particular $D^+$
is odd in these parities and the isomorphism for
$E=B$ preserves relative parity.
\end{proof}

\subsection{Large twists}\label{subsec:large}

We use two single-direction facts. Write $H_i$ for the
surgery edge and $F_{i,n+1}$ for the map to the filled term
when the $i$th twist goes from $n$ to $n+1$. To use the
formulas stated for $\SHI(-N,-\delta)$, apply them to
$(-X,-\gamma)$ so the maps point forward on
$\SHI(X,\gamma)$. Orient the grading surface by the
convention $\bd S_i\cdot m_i=a_i$ on $\bd X$.
The surgery triangle and bypass relation are
$$
 W(n)\xrightarrow{H_i}W(n+1)\xrightarrow{F_{i,n+1}}
 W(\text{filled})\longrightarrow W(n),\qquad
 H_i=u_i\Psi_i^++v_i\Psi_i^-,\quad u_i,v_i\ne0 .
$$
Here all other entries are fixed, and the scalars may
depend on the edge. This formula uses the geometric
representatives $\Psi_i^\pm$. See \cite[Lemma~3.6]{LY}
and \cite[Proposition~4.1]{LYsurgery}. To check the
framing, in the coordinates of Lemma~\ref{lem:third}
take $u=\theta$, $v=-x$ along the meridian. Replacing
$+1$ by $-1$ reverses the inserted trip. Hence a
crossing in the direction of increasing $x$ gains one
turn in $\theta$. This is $+1$ surgery on $-X$ in
\cite[Lemma~3.6]{LY}. The two attaching arcs in that relation
start at the two suture heights. We use the names
$P,N$ of Section~\ref{subsec:annular} throughout,
independently of the order of the two summands. We give a uniform version of the
injectivity in \cite[Lemma~3.8]{LY}, together with
estimates for the two summands.

\begin{lemma}\label{lem:ranges}
The single-direction surgery edges are injective for large
twists, uniformly when any other directions are filled,
drilled or at large integer twists. In the original mixed
cube set $x_i=-\lambda_i/2$ where $\lambda_i$ is the
normalized $S_i$ degree. Then $\psi_i^+$ preserves $x_i$
and $\psi_i^-$ increases it by $a_i$. For each $i$ either
$\psi_i^++\psi_i^-$ is an isomorphism on every parallel
edge, or both bypasses are nonzero on every parallel edge
and the following holds. For a constant $c_i$ independent
of the twists one can choose
$n_i-c_i$ disjoint integer intervals $[k,k+a_i)$ with the
following property on every parallel $i$-edge. For each
such $k$, the map $\psi_i^+$ is an isomorphism for $x_i<k$
and $\psi_i^-$ is an isomorphism from $x_i$ to $x_i+a_i$
for $x_i\ge k$.
\end{lemma}
\begin{proof}
Fix $i$ and abbreviate $a_i,n_i$ to $a,n$. We give the
local calculation underlying the ranges of
\cite[Lemmas~3.3--3.5]{LY}. We need bounds on the
\emph{positions} of the two exceptional intervals in
one source grading. A bound on their widths alone would
not suffice.

\smallskip
\noindent\emph{The two third terms.}
Work on $X$ before adding any return handles. Use the
unbanded $S_i$, with $a$ strands directed towards
decreasing $x$ in the coordinates of
Section~\ref{subsec:annular}. Put
$r=-\lambda(S_i)/2$ in its natural, weakly admissible
grading at the source. Use a thin strip about
$\theta=1/4$ for the strands. Keep an old mark on
each boundary component outside all the twisting
and bypass annuli. Put all $n$ turns to the left of
the attaching picture. There the sutures have lifts
$$
           \theta=\phi(x),\quad \theta=\phi(x)+1/2,
$$
where $\phi$ increases from $0$ to $n$ with
$\phi'>0$ in the interior of the twisting interval. The orientations
on the two graphs are towards decreasing and increasing
$x$, respectively.

We specify the graded triangle calculation, since the
direction of its edge matters. Write $I,J,K$ for the
three suture systems of Figure~\ref{fig:resolutions}
for either arc, and assume first that the surface is
admissible and misses the whole attaching disk. Write
$W_I(d),W_J(d),W_K(d)$ for the groups on $X$ in its
doubled degree $d$.

Use \cite[Theorem~1.4 and its proof in Section~4.2]{TY}
with one direction on $-X$. In their notation take
\[
              (\gamma,\gamma_0,\gamma_1)=(-K,-J,-I).
\]
To check this identification, reflect their picture
across the horizontal axis. This fixes the pairing $I$
and interchanges $J,K$. Then add one to the clockwise
numbers of Section~\ref{subsec:annular}, which takes
$I,K,J$ to $K,J,I$. The reflection accounts for
the orientation of $\bd(-X)$, and the suture arrows
are reversed throughout. All three local arcs can be taken in the
same disk, so they still miss the surface.

Use the filtered complex in that proof \emph{before}
the last dualization and reversal of the cube.
Its edge goes from $\SHI(X,I)$ to $\SHI(X,J)$
and its abutment is $\SHI(X,K)$. The special closure
in that proof gives the contact bypass for $(-X,-I)$
up to a unit. Its attaching arc in $I$ joins the
two outside strands across the middle one and hence
is isotopic to our arc in the disk. The special closure ensures that there is no
extra bundle on this edge \cite[Remark~4.8]{TY}.
The last dualization would replace $d$ by $-d$
at all three vertices
\cite[Proposition~4.7(2)]{TY}. We need no identification
of a dual bypass with a separately constructed contact
map. With only two columns this gives
\begin{equation}\label{eq:twocolumns}
    \dim\ker\psi_d+\dim\operatorname{coker}\psi_d
                         =\dim W_K(d),
\end{equation}
where $\psi_d:W_I(d)\to W_J(d)$ is the actual bypass
in this grading. For a weakly admissible surface
stabilize once if necessary at a reserved mark off
the disk. The intersection counts agree at the three
vertices because the disk misses the surface. The same
stabilization therefore suffices and changes all three
indices by the same amount, so the formula holds
in the original labels by \cite[Proposition~4.7(3)]{TY}.

To estimate the right side, we use a different
representative for each sign. Write $b=0$ for $P$ and $b=1/2$
for $N$. In the twist interval and the straight part
just after it use strands with
$$
                   \theta=b+3/4+\delta\pmod 1
$$
for distinct $\delta$ with $|\delta|<1/8$. Here we use
the sector $(b+1/2,b+1)$ for \emph{both} signs. Make
the detour around the last endpoint at $b+1$ as in
the upper detour of Figure~\ref{fig:displaced}, translated
to the last endpoint of the chosen arc. This is a different choice from the lower
detour when $\sigma=P$. Keep the left leg of the detour
strictly to the right of $u_\sigma+\epsilon/2$, the
middle crossing. This is possible since even the
leftmost intersection with the strip of strands has
$x>u_\sigma+5\epsilon/8$. The right leg is beyond the
last endpoint. Choose the disk about the arc still
thinner, so it misses the detour.

In $K$ put the left return $l_1l_2$ just along the
left bank of the first half of the arc. This cap
and the region between its sides back to the twisting
interval are free of strands. Indeed the undisturbed
strands are outside the sector $[b,b+1/2]$, and
the part of a detour projecting into that sector
has $x>u_\sigma+\epsilon/2$. The other connections
are beyond the cap. More explicitly, the outside
segment $r_1l_3$ lies beyond the lower bank at
height $b$, and the inner arc joining these ends
and the right return lie on the far side of $l_1l_2$
in the disk. Thus we can retract the tip into the
straight part without crossing any mark.

These representatives change the incoming doubled
grading from $-2r$ by a bounded constant. The detour
and the change of sector are only used to read the
support of the third term. They do not change either
attaching arc. Indeed slide
the straight strands together from $1/4$ to $3/4$ for
$P$, using $1/4$ for $N$, and interpolate back to their
old positions in the two exterior collars. In
the interior turns the strands are transverse to both
graphs throughout the slide since $\phi'>0$. For $n\ge2$
choose the first and last turns, up to integer translation
of $\phi$, and the two exterior interpolations once and
for all. Use a longer product coordinate for the intervening
turns, then rescale $x$. Perturb the slide in the fixed
end regions to have isolated ordinary tangencies at
distinct times. Their number, including those of the detour,
is bounded independently of $n$.
Each adds or removes one stabilization, with the
reserved marks untouched. By \cite[Proposition~4.7(3)]{TY}
we may thus write the incoming index as
$d=-2r+\epsilon_\sigma$ for $\sigma=P,N$,
where $|\epsilon_\sigma|\le C_0$ uniformly.

In the third resolution shorten the left return across
the twist interval. Its two sides are the graphs at
$\phi+b$ and $\phi+b+1/2$. They bound an embedded strip
whose tip initially misses the strands. In the strip
coordinate $w=\theta-\phi(x)-b$, a strand traverses
$0\le w\le 1/2$ in the direction of increasing $w$
exactly once per turn. Indeed these traversals occur at
$$
    j+1/4+\delta\le\phi(x)\le j+3/4+\delta,
                       \qquad 0\le j<n .
$$
Within this strip the arc for $(j,\delta)$ has equation
\[
           \phi(x)=j+3/4+\delta-w .
\]
Retract from the right, first in decreasing $j$ and
within a turn in decreasing $\delta$. The rightmost
remaining arc is rightmost at every $w$. It and the
tip therefore bound an empty bigon, as in
Figure~\ref{fig:tip}. After crossing the arc put the
tip just to its left, following the same graph with
a slightly smaller constant. This works even when
the $x$-projections of consecutive arcs overlap. The $w$ coordinates of the
surface endpoints in traversal order are $0,1/2$,
since $x$ decreases. The suture on the lower side
of the strip is leftward for $P$ and rightward for $N$.
Thus its tip goes from $1/2$ to $0$ for $P$ and from
$0$ to $1/2$ for $N$. The endpoint test in the proof of
Lemma~\ref{lem:annular}(iii) gives
\[
\begin{array}{c|c|c|c}
 & \text{bigon removed} & \text{change on removal}
      & \text{label after shortening}\\ \hline
 P & \text{negative} & +1 & d+na\\
 N & \text{positive} & -1 & d-na
\end{array}
\]
Indeed there are $a$ arcs per turn. At every step one
can fix the suture by the inverse ambient isotopy and
remove the bigon from the surface. The reserved marks
remain, so all intermediate surfaces are weakly admissible.

\begin{figure}[htbp]
\centering
\includegraphics{figures/tip.pdf}
\caption{The left return in coordinates $(\phi-j,w)$. Both strands
run towards increasing $w$. Retracting to the left removes
the shaded bigon first, changing the doubled label by $+1$
for $P$ and $-1$ for $N$.}
\label{fig:tip}
\end{figure}

The shortened picture has bounded suture intersection
number. The other twisting annuli miss the surface and
the other bands contribute at most a fixed number of
intersections. The Euler characteristic is unchanged.
Thus \cite[Proposition~4.7(5)]{TY} bounds the absolute
doubled degree after shortening by a constant $C$.
By the stabilization formula the original third term
can be nonzero only if
$$
 \begin{array}{ll}
      P: & |-2r+\epsilon_P+na|\le C,\\
      N: & |-2r+\epsilon_N-na|\le C .
 \end{array}
$$
By \eqref{eq:twocolumns} the maps are therefore
isomorphisms in the respective ranges
\begin{equation}\label{eq:localranges}
      P:\quad r<na/2-C',\qquad
      N:\quad r>-na/2+C'
\end{equation}
for $C'>(C+C_0)/2$. The target in this assertion
has the same $d$ in the displaced grading. In
particular both kernel and cokernel vanish even
when the source in that degree is zero.

\smallskip
\noindent\emph{Injectivity.}
To compare the shifts, return to the same central strip
for both bypasses and make the two detours of
Figure~\ref{fig:displaced}, without adding a handle.
The incoming doubled labels are $-2r+a$ and $-2r-a$.
The outgoing representatives agree by the strip argument
of Lemma~\ref{lem:annular}(ii), which is relative to the
ends for these strands. Write $y$ for minus half this
common outgoing label. Applying the one-direction
theorem to these detours gives
$$
              P:\ y=r-a/2,\qquad N:\ y=r+a/2.
$$
For clarity, the support calculation used a different
surface at $P$. On either end its class is unchanged,
since the change is a boundary isotopy. By strong
balance and \cite[Proposition~4.7(3)]{TY} its label is
$-2r+\epsilon_\sigma$ at the source and
$-2y+\epsilon'_\sigma$ at the target for some translation
$\epsilon'_\sigma$. Thus \eqref{eq:localranges} gives
injectivity on the stated sources even before we know
$\epsilon'_\sigma$. If the bypass is nonzero, compare
on one nonzero block. Equating the two labels gives
$\epsilon'_\sigma-\epsilon_\sigma=2(y-r)$, equal to
$-a$ for $P$ and $a$ for $N$. The equality of the
translations then fixes the target throughout the
isomorphism range, also for zero summands.

For a nonzero source vector, if its largest $r$ lies in
the second range, the component there has nonzero image
under $N$ and no $P$ image can cancel this highest term.
Otherwise use the smallest $r$ and $P$. The two ranges
overlap for large $n$. This proves injectivity of every
combination with both coefficients nonzero.

The argument applies after any prescribed partial filling.
Indeed each remaining cocore is still vertical and its
arcs to old sutures persist, since the bands have disjoint
supports. For the one-component surgery triangle we take
the ambient manifold with $i$ filled and all other sutures
as prescribed. It has $H_2=0$ by independence of the
attaching classes. For the estimate choose the surface
before changing the other drilled sutures to integer ones.
Apply the relative cohomology construction in
Section~\ref{subsec:cubedata} to the pair consisting
of $M_B$ and the manifold with just the prescribed
fillings. It gives coherent strands at $i$ and avoids
all other remaining twisting annuli. The order for the
one-component triangle may differ from the strand
count. Rational null homology suffices for that
triangle, and only the strand count enters the estimate. There are only finitely many choices of the
filled and drilled sets, so we may take common bounds.

\smallskip
\noindent\emph{Parallel edges.}
We next separate the case of a zero filled group. Increase
the bounds to include the predecessor twists. In any
direction vanishing at $n$ is equivalent to vanishing at
$n+1$. Indeed vanishing at $n$ forces vanishing at $n-1$
by injectivity and hence of the filled group by the triangle
at $n-1$. Apply the triangle at $n$ for the forward
implication. The converse follows from injectivity. With
$i$ filled we can vary the other bits one at a time. Thus
the filled terms on the parallel $i$-edges either all vanish
or are all nonzero. In the first case $H_i$ is an
isomorphism. The same holds for $\psi_i^++\psi_i^-$.
Indeed one may multiply each sign by a different unit
on each simultaneous source summand in the largest and
smallest index argument. Within one $r$ these
multipliers act by a diagonal automorphism before
applying the relevant bypass, since $x_i$ differs
from $r$ by a constant by Lemma~\ref{lem:handlecoordinates}.
This proves injectivity, and dimensions agree.

For the second case we give a rank calculation.
With the other entries fixed, put $w_t=\dim W(t)$,
$f=\dim W(\text{filled})$ and let $\rho_t^\sigma$
be the rank of the bypass of sign $\sigma$ from $t$
to $t+1$. For each sign the \emph{ungraded} third
term is independent of $t$. Indeed the twists occur
only on the two sides of the left return. The strip
is embedded, and shortening the return to the left
end of the twisting interval leaves the same cap
there for every $t$, relative to the two outer ends.
Neither the meridian nor the right return moves.
This argument works separately in the two sectors.
The resulting suture systems for the two signs need
not agree.

Write $d^\sigma$ for this constant dimension. Summing
\eqref{eq:twocolumns} over the degrees gives
$$
                 2\rho_t^\sigma=w_t+w_{t+1}-d^\sigma.
$$
The two injective surgery edges give
$w_{n+1}-w_n=w_n-w_{n-1}=f$. Subtraction yields
\begin{equation}\label{eq:bypassgrowth}
             \rho_n^\sigma-\rho_{n-1}^\sigma=f
                         \qquad(\sigma=P,N).
\end{equation}
In particular if $f>0$ then both bypasses are nonzero.
No comparison of the grading origins at consecutive
twists is involved.

Suppose now that $f>0$ on the parallel edges.
On the source of each $i$-edge write $x_i=r+c_e$. This is a translation by
Lemma~\ref{lem:handlecoordinates} with the given
orientation of $S_i$. Across a transverse edge the
unbanded surface misses the attaching disk, so $r$ is
preserved by both bypasses by the two-column
construction above. Here the common stabilization, if needed, is at a
reserved mark. The coordinate $x_i$ is
preserved by Proposition~\ref{prop:gradedcube}. Every
source group is nonzero by \eqref{eq:bypassgrowth},
and at least
one bypass on a transverse edge is nonzero by injectivity
of its surgery map. Testing it on one nonzero component
shows that the $c_e$ agree. This compares only the
vertices with $i$ bit zero.

Write $c$ for the common source translation and
$x_i=y+c'_e$ on the target. By \eqref{eq:surfaceweights}
the $P$ and $N$ shifts in $x_i$ are $0$ and $a$.
On a nonzero block of $P$ we get
$r-a/2+c'_e=r+c$, and on one of $N$ we get
$r+a/2+c'_e=r+c+a$. Both give $c'_e=c+a/2$.
Thus \eqref{eq:localranges} gives the claimed target
indices. Choose the constants uniformly over all
parallel edges. Every integer $k$ satisfying
$$
             c-na/2+C'< k \le c+na/2-C'
$$
works simultaneously, even though $c$ may depend
on the twists. Starting with the smallest such integer
and advancing by $a$ gives at least $n-c_i$ disjoint
intervals for a constant integer $c_i$ independent of
the twists. The isomorphisms for this one coordinate restrict
to isomorphisms in the simultaneous degrees, since on
each edge each sign acts by a fixed translation of the
whole degree vector. Multiplication by units on the
individual blocks preserves these isomorphisms.
\end{proof}

\subsection{Comparison of the edge complexes}

We give an alternative proof of the comparison in
\cite[Proposition~8.22]{BLSY} for independent shifts. The
following observation allows the composition of two specified
bypasses to vanish.

Let $U$ be a finite set. Suppose $H,L$ are two edge
differentials on a cube of finite dimensional vector spaces
$C_S$, $S\subseteq U$, graded by a lattice $\Lambda$. Write
the two maps on an edge $e$ in direction $i$ as
$$
 H_e=u_e p_e+v_e n_e,\qquad L_e=p_e+n_e,\qquad
 u_e,v_e\in\bbC^\times,
$$
where $p_e,n_e$ have degrees $0,f_i$, respectively.
Both systems include the signs of the totalization.

\begin{prop}\label{prop:edgecomparison}
Suppose the $f_i$ are linearly independent. If each $H_e$
is injective and each square of $H$ is exact at the sum of
its two middle vertices, there is a chain isomorphism
$(C,H)\to(C,L)$ preserving the vertices and the grading
modulo $\sum_i\bbz f_i$.
\end{prop}
\begin{proof}
For the edge $e_i$ entering $U$ in direction $i$, set
$z_i=u_{e_i}/v_{e_i}$. Choose a representative $\lambda_0$
in each coset of $\sum_i\bbz f_i$. At each vertex $S$
let $T_S$ act in degree $\lambda_0+\sum_i r_i f_i$ by
$\prod_i z_i^{r_i}$. The $r_i$ are unique. Then
$$
 T_U H_{e_i}=u_{e_i}L_{e_i}T_{U\setminus\{i\}} .
$$
Thus $T_U$ matches the images of all the incoming edges.
Applying the same argument to a single edge shows that
each $L_e$ is injective.

Remove the standard cube signs from both systems so the
squares commute. Denote the path maps from $C_S$ to $C_U$
by $h_S,l_S$, with $h_U=l_U=1$. Put
$U_i=\im h_{U\setminus\{i\}}$. We claim that
$$
                      \im h_S=\bigcap_{i\notin S} U_i .
$$
Indeed, for distinct $i,j\notin S$, exactness on the square
based at $S$ gives
$\im h_S=\im h_{S\cup\{i\}}\cap\im h_{S\cup\{j\}}$,
since the map from the top of the square to $C_U$ is
injective. More explicitly, two preimages of a common
element give, after negating one, a middle cycle in that
square, hence come from the bottom vertex. Now induct on $|U\setminus S|$. Consequently
$$
         \im l_S\subseteq \bigcap_{i\notin S}T_U U_i
                  =T_U\im h_S .
$$
Both sides have dimension $\dim C_S$, so they agree.
Define $\Phi_S=l_S^{-1}T_U h_S$, taking the inverse on
the image. Postcomposing with $l_{S\cup\{i\}}$ verifies the
edge equation for $S\to S\cup\{i\}$. Restoring the signs
gives the required isomorphism. All maps in the construction
preserve the quotient grading.
\end{proof}

We give also the comparison needed if the units
vary from block to block. Let $H$ be any anticommuting
system of the surgery edges, and let $L$ consist of
the signed sums $\psi_i^++\psi_i^-$ above. The latter
anticommute by the length two part of $D(B)^2=0$.
The following argument does not require an edgewise
constant ratio between these two systems.

For either system the edge complex on \emph{every}
face has homology only at its last vertex. Work
modulo the shift lattice throughout. If one direction
consists of isomorphisms, filter by the other bits.
Otherwise choose the cutoffs of Lemma~\ref{lem:ranges}
and fix a varying direction $i$. Write $x=x_i$,
$a=a_i$, $k=k_i$. The part $x\ge k$ is a subcomplex.
The quotient is acyclic by filtering first by the
other bits and then by $x$, since the remaining maps
are the positive isomorphisms. In the subcomplex
each $i$-edge is injective and its cokernel is represented
uniquely by the target in $[k,k+a)$. Indeed eliminate
the largest target index $x'\ge k+a$ by the inverse
of the negative block at $x'-a$. The largest index
of a nonzero source vector proves uniqueness.
The indicated target subspaces are preserved by
the remaining directions. Their inclusion induces an
isomorphism on homology by the filtration by the
other bits. Iterate, since restricting a transverse
degree preserves all these isomorphisms. This proves
the assertion for every face, including faces based
away from the initial vertex.

In fact the complexes are isomorphic preserving
vertices and the quotient grading. Remove the cube
signs. For each vertex $S$ choose a graded complement
$P_S$ to the sum of all incoming images. For $T$
map $\bigoplus_{S\subseteq T}P_S$ to $C_T$ by the
commuting path maps. The map is onto by induction.
In each quotient degree $\dim P_T$ is the alternating
sum of vertex dimensions on $[\varnothing,T]$, with
positive sign at $T$, by the preceding concentration.
Summing this formula over $T\subseteq T'$ gives
$\dim C_{T'}$. Thus all the surjections are isomorphisms,
and the arrows in these coordinates are the inclusions
of summands. The dimensions of $P_S$ are the same for
both systems. Matching them and restoring the signs
gives the assertion.

For partial fillings we give a direct proof which also
compares the dimensions in the required surface gradings.
It will not require an identification of the maps induced
on the positive faces with surgery maps.

\subsection{A closure for one surgery}\label{subsec:closure}

For the surface degrees in the filling argument we need to
remove a bundle curve in the presence of several disks.
We give an alternative proof of this special case of
\cite[Lemma~6.4]{BLSY} by choosing the closure before
applying the surgery theorem.

\begin{lemma}\label{lem:bundle}
Let $(N,\delta)$ be balanced, let $\eta\subset\bd N$ be a
simple closed curve transverse to $\delta$ in two points,
and let $Q$ be a disjoint family of weakly admissible disks
missing $\eta$. There is a marked odd closure in which the
disks, after admissible stabilizations off $\eta$, extend
simultaneously and
$$
                         [\eta]=0\in H_1(Y;\bbz/2).
$$
In this closure adding an interior pushoff of $\eta$ to
the bundle set does not change the dimensions in any of
the simultaneous disk degrees.
\end{lemma}
\begin{proof}
Make the stabilizations in disjoint neighborhoods of
suture intersections. There are now $2n$ marks on the
boundary of each disk, where $n$ is odd since the bound
of the disk is $n-1$. The integer $n$ may depend on the
disk. In cyclic order pair mark $j$ with $j+n$ modulo
$2n$. This pairs opposite intersection signs. Pair also
the two marks of $\eta$.

Choose the auxiliary surface $T$ so that the pairing arcs
are disjoint with connected complement. To do this start
with collars of the prescribed boundary circles. Join the
inner ends of the marked radial arcs by oriented bands
according to the pairing. Glue one connected surface of
large genus to all the remaining inner boundary circles.
Every region of the collars and bands cut along the arcs
meets this last surface. In particular for any one pairing
arc there is a closed curve in the interior of $T$ meeting
it once and missing the others. We reserve a one-holed
torus away from these choices for the marking.

In the preclosure add the product bands on the pairing
arcs for the disks. For each disk we obtain one circle
on each of the two closed boundary surfaces $\overline R_\pm$.
Indeed on either side we alternate a pairing arc with a
boundary segment of the disk. On even labels this advances
by $n+1$ or $n-1$ modulo $2n$, of order $n$ since $n$ is odd.
Likewise close each of the two segments of $\eta$ by the
corresponding copy of its pairing arc $b$, obtaining
circles $c_+,c_-$.

On either side the resulting circles are disjoint with
connected complement. In fact a dual curve in $T$ for
one pairing arc of each circle proves their independence
modulo two. A disconnected complement would give a relation
by taking the boundary of a complementary component.
The two closed surfaces have equal genus by balance.
Cutting along the circles and using the classification of
surfaces therefore gives a gluing diffeomorphism matching
the labeled circles. Choose the identifications on the
disk circles so that the extended disks close up as oriented
surfaces. On the reserved torus use the identity and take a
marked point and a nonseparating curve there, disjoint from
one another. The point gives the transverse bundle curve
and the nonseparating curve gives the marking in the
distinguished surface.

The rectangle $[-1,1]\times b$ in the auxiliary product
shows that $[\eta]=[c_+]+[c_-]$ modulo two in the closure.
The two terms agree by the gluing. Thus adding the pushoff
does not change the second Stiefel--Whitney class. The two
$\mathrm{SO}(3)$ bundles over the three-manifold are
isomorphic over the identity. Such an identification
intertwines the point and surface operators, including
those of the closed disks. This proves the dimension
assertion. Undoing the stabilizations translates the labels
on both sides by the same amounts.
\end{proof}

\subsection{The dimension formula for partial fillings}

\begin{prop}\label{prop:partial}
For all sufficiently large twists and all $V\subseteq B$,
put $L=H(\mathcal C,D(V))$. Then
$$
                      \dim L=\dim\SHI(M_V,\gamma_V).
$$
For any collection $Q$ of crossing disks geometrically
disjoint from the meridians in $V$, the two dimension
tables in the $Q$ degrees agree up to a single translation.
We use $\lambda(D_q)$ on the cube and the disk gradings
on the filled manifold.

In the original cube coordinates, for every $Q$ degree
$\lambda$ and every $e\in\{0,1\}^V$ we also have
\begin{equation}\label{eq:everyface}
 \dim L_\lambda
   =\sum_{v\in\{0,1\}^V}(-1)^{|V|-|v|}\dim A(v)_\lambda
   \ \le\ \dim A(e)_\lambda .
\end{equation}
The same holds after grouping the degrees by any linear
functional. This assertion uses no grading on a filled
manifold.
\end{prop}

\begin{proof}
When $V=\varnothing$ this is the all-positive identification.
Suppose $d=|V|>0$. Filter by the number of bits equal to one
in $V$, using the subcomplexes where this number is at least
a given integer. This filtration only needs a vector space
with a square-zero endomorphism. For instance, repeat it
in every chain degree with this same differential and
filtration. The resulting spectral sequence repeats in
the chain degree and converges by finiteness of the
filtration. The first page has vertices $A(e)$ as in
Lemma~\ref{lem:positiveface}. Its edge in direction $i\in V$
is $p_i+n_i'$, where the two maps are induced by the positive
and negative choices on $i$, with all choices on $E$ positive.
Indeed the terms changing just the $i$th bit among those in
$V$ give the map between the two positive totalizations.
The contributions of the two signs separately anticommute
with the vertex differentials by the signed cube equations.
Indeed these are the coefficients of $1$ and $t_i$ in
the block of $D^2$ changing just $i$ among the $V$ bits,
after setting $t_j=0$ on $E$. Writing $D_r$ for the part raising the number of
$V$ bits by $r$, the equation
$D_1^2=-D_0D_2-D_2D_0$ gives square zero on the first
page. In particular $D_1$ here includes terms changing
several $E$ bits.

Keep the degrees $x_i$ of Lemma~\ref{lem:ranges} for $i\in V$
and the $Q$ degrees. Both maps preserve $Q$, the map $p_i$
preserves $\mathbf x$, and $n_i'$ increases $\mathbf x$
by $a_i e_i$.

Suppose first that all original sums $\psi_i^++\psi_i^-$
in some direction $i\in V$ are isomorphisms. Filter the
map of the two totalizations by the number of ones in $E$.
On the associated graded the map consists of these sums.
Hence every first-page edge in direction $i$ is an
isomorphism. Filtering this page by the other bits shows
that its homology vanishes in every $Q$ degree. Thus
$L=0$ and the alternating sum in \eqref{eq:everyface}
vanishes separately in each degree. The total
dimension calculation below gives $\SHI(M_V,\gamma_V)=0$,
which proves both assertions in this case.

Henceforth the second case of Lemma~\ref{lem:ranges} holds
in every direction in $V$. Its isomorphism ranges hold
for $p_i,n_i'$ as well. To see this, take the indicated
degrees at source and target and filter the map of
totalizations by the number of ones in $E$. On the associated
graded the map consists of the original signed edges in those
degrees, since every term changing an additional $E$
bit has strictly positive filtration change. The assertion
follows by finite filtered comparison. More explicitly,
negate the source differential to turn an anticommuting
map into a chain map. The associated graded of its cone
is acyclic in these indices, so the cone is acyclic.
This uses the uniform range on all parallel edges. It
requires no identification of $p_i,n_i'$ themselves
with bypass maps on a new closure.

\smallskip
\noindent\emph{The homology of the first page.}
Choose one of the intervals $I_i=[k_i,k_i+a_i)$ of
Lemma~\ref{lem:ranges} in each direction $i\in V$. We claim
that the inclusion of
\begin{equation}\label{eq:box}
          A(\mathbf 1)\big|_{\mathbf x\in\prod_{i\in V}I_i}
\end{equation}
induces an isomorphism on homology, preserving $Q$.

Fix $i$. The part with $x_i\ge k_i$ is a subcomplex. The
quotient is acyclic. Indeed, filter first by the other bits
and then by $x_i$. The remaining maps are the isomorphisms
$p_i$. In the subcomplex filter by the other bits. With
these bits fixed, $p_i+n_i'$ is injective, since a largest
nonzero source index has nonzero image $a_i$ steps higher.
The cokernel is represented uniquely by the target in
$I_i$. Starting at the highest target index outside $I_i$,
subtract images using $(n_i')^{-1}$. This terminates, and
the largest index argument also proves uniqueness.

The indicated target summand with bit $i$ equal to one is a
subcomplex under the remaining maps. Its inclusion induces
the preceding isomorphism in the filtration by the other
bits, so it is a quasi-isomorphism. The other directions
preserve the restriction on $x_i$ and their isomorphism
ranges persist on this summand. Iterating proves the claim.

The second page is thus supported at filtration degree $d$,
so it is the last page of this filtration. Its value in
each $Q$ degree is the corresponding summand of $L$,
since only one filtration quotient survives. Taking Euler
characteristics in this degree proves the equality in
\eqref{eq:everyface}.

For the inequality choose two of the allowed cutoffs
$k_i<k_i'$ in every direction, increasing the lower
bound on the twists so that $n_i-c_i\ge2$. Set
$\mathcal B=\prod_{i\in V}[k_i,k_i+a_i)$. The intervals
are disjoint in each direction, so $k_i+a_i\le k_i'$.
In particular $x_i<k_i'$ throughout $\mathcal B$.
The larger cutoff makes $p_i$ an isomorphism on
$\mathcal B$ at every parallel edge, preserving all
the other indices. Along any increasing path from $e$
to $\mathbf 1$ we therefore obtain
\begin{equation}\label{eq:interiorbox}
   A(e)|_{\mathcal B}\ \cong\
   A(\mathbf 1)|_{\mathcal B}\ \cong\ L
                    \qquad\text{in the $Q$ degrees}.
\end{equation}
The second isomorphism uses the smaller cutoffs in
\eqref{eq:box}. Only existence is asserted. There is
no need for path independence, or for the mixed edge
$p_i+n_i'$ to map the box to itself. This proves
\eqref{eq:everyface}. Grouping degrees amounts to
summing the equalities and inequalities.

Taking total dimensions and varying the disjoint
boxes in \eqref{eq:box} give, respectively,
\begin{align}
 \dim L&=\sum_{e\in\{0,1\}^V}(-1)^{d-|e|}\dim A(e),
       \label{eq:firstchi}\\
 \prod_{i\in V}(n_i-c_i)\,\dim L_\lambda
       &\le\dim A(\mathbf 1)_\lambda .
       \label{eq:pack}
\end{align}
Here $\lambda$ denotes the $Q$ degree. The first equality
uses ordinary dimensions in the bit grading, independently
of the instanton parity. The second follows since every
box contributes the full dimension of $L_\lambda$ in the
same degree of the terminal vertex.

\smallskip
\noindent\emph{The total dimension.}
Replace each $\dim A(e)$ in \eqref{eq:firstchi} by
$\dim W(\mathbf n|_V+e)$ using Lemma~\ref{lem:positiveface}.
The surgery triangle and Lemma~\ref{lem:ranges} give
\begin{equation}\label{eq:onediff}
  \dim W(\mathbf t+e_i)-\dim W(\mathbf t)
          =\dim W(\mathbf t\text{ with }i\text{ filled}).
\end{equation}
This holds also after filling any of the other directions.
Taking the successive differences proves the ungraded
assertion.

\smallskip
\noindent\emph{The surface degrees.}
We compare the grading origins at just one vertex. First
take representatives of the disks in $Q$ off small annuli
of the $m_i$ for $i\in V$. Intersections with the band
arcs $\zeta_{i,\pm}$ are allowed. The integer twists are
supported in the annuli. Thus we can arrange the suture
intersections and admissible stabilizations once for all
integer twists. The old intersections persist if the band
endpoints miss them and the bands are sufficiently thin.
After filling $i$, keep the representatives with the
two bands still visible. The twist about $m_i$ extends
over the attaching disk. Undo it in the attaching
neighborhood, off the chosen representatives. Thus the
marked filled term used in the inequality below is the
same for every $t_i$. The other attachments are disjoint
and the same convention can be used successively. Only at
the end isotope the two bands back along their arcs. This
boundary isotopy preserves the relative surface classes
even when the arcs cross the boundaries of the disks.
By \cite[Proposition~4.7(3)]{TY} the resulting degrees
agree with the prescribed ones up to translation.

With these representatives we have
\begin{equation}\label{eq:onebound}
 \dim W(\mathbf t+e_i)_\mu
 \le \dim W(\mathbf t)_\mu+
                \dim W(\mathbf t\text{ with }i\text{ filled})_\mu .
\end{equation}
Here is a proof of the inequality. Let $K_i$ be an interior
pushoff of the $i$th meridian in the integer sutured
manifold. The meridian meets the sutures twice, once on
each band. Take the closure of Lemma~\ref{lem:bundle} for
this meridian and the disks in $Q$. Use the one-component
case of \cite[Theorem~1.1 and its proof]{TY} in this closure.
Take the framing for which the two consecutive surgeries
are the twist increasing the integer by one and the surface
framing surgery. In the forward convention these have
coefficients $-1,0$ in the boundary framing. The first
identification follows by the collar calculation in
Lemma~\ref{lem:third}, with the sign of the twist reversed. The order of the
two columns will be immaterial.

The first of these groups is $W(\mathbf t+e_i)$. The
identification is supported in the twisting annulus.
The second group is the one with $i$ filled. In detail,
surface framing surgery gives the contact two-handle
attachment together with a temporary contact one-handle
\cite[Section~3.3, (9)--(10)]{BS}. This description agrees
with the original manifold outside the attaching
neighborhood, hence fixes the stabilized disks. The
one-handle does not change their degrees. Indeed in
constructing a closure of the filled manifold use one
additional auxiliary arc between the feet, disjoint from
the disk arcs and with the complement of all arcs connected,
as in Lemma~\ref{lem:bundle}. Moving the product of a
neighborhood of this arc into the sutured manifold attaches
the one-handle and gives the same preclosure with the
same disk extensions. We can use this closure to identify
the second group by independence of the admissible surface
gradings \cite[Proposition~4.7]{TY}.

On the surgery cobordisms the closed extensions are carried
by products. Thus at each degree $\mu$ the two columns have
the dimensions on the left and in the last term on the
right of \eqref{eq:onebound}, respectively. If these are
$u$ and $v$, the limiting dimension is
$u+v-2\operatorname{rank}d_1\ge |u-v|$, since there are
only two columns. The limit has the extra bundle curve
$K_i$. By Lemma~\ref{lem:bundle} its dimension is exactly
$\dim W(\mathbf t)_\mu$. The stabilizations are the same
at all three ends, so this proves \eqref{eq:onebound} in
the original degrees as well.

Write $R_\mu$ for the dimension in degree $\mu$ at the
fully filled end of this calculation, namely $M_V$.
Start with a fixed large twist $t_0$ in each direction.
Apply \eqref{eq:onebound} successively up to $n_i+1$.
By Lemma~\ref{lem:positiveface} at $\mathbf 1$ there is
one translation $b$ such that
$$
 \dim A(\mathbf 1)_\lambda\le
 \left(\prod_{i\in V}(n_i+1-t_0)\right)R_{\lambda+b}
 +O\left(\sum_{i\in V}\prod_{j\in V\setminus\{i\}}(n_j+1)\right).
$$
Indeed the first term comes from filling in all directions.
Each other term leaves at least one direction at $t_0$.
After expansion its group is bounded by one of finitely
many ungraded dimensions. The error is uniform in $\lambda$
and $b$. Dividing by the factor in \eqref{eq:pack} gives
$$
             \dim L_\lambda\le R_{\lambda+b}
                       +O\left(\sum_{i\in V}n_i^{-1}\right).
$$
For sufficiently large twists the error is less than one.
Integrality gives the inequality without error. Since the
total dimensions agree, equality holds in every degree.
There are only finitely many choices of $V$ and $Q$, so
the twists can be chosen simultaneously.
\end{proof}

\subsection{The parity on the enlarged diagram}

We need the parity assertion of \cite[Proposition~8.6]{BLSY}
only on $J$. We give an alternative proof on this diagram
using nonzero edges. The argument for one tile works also
for two tiles.

\begin{lemma}\label{lem:avoid}
For $K=J$, if $V$ consists of one or two tiles, then
$\SHI(M_V,\gamma_V)\ne0$.
\end{lemma}
\begin{proof}
Choose a generator $\bmx F$ and cyclically permute the
members of each $\alpha$ bundle, keeping the $\beta$ members
and the grid of every point fixed. Every grid is complete,
so this gives another generator. A specified crossing forbids
at most one permutation among these cyclic shifts of its
$\alpha$ bundle. Indeed its $\beta$ member is used just once.
There are at most eight corners to avoid, and every bundle
has at least $2b+1>8$ members. We obtain a generator avoiding
all corners of $V$.

Cut along just the occupied crossing disks, with the join
orientation. Their boundaries miss all the retained attaching
annuli. To identify the result, first work on the separate
label balls of Section~\ref{subsec:balls}. Every label has
one join. Its remaining feet, in order starting after the
join, form a linear string. Keep these feet, the bands
between them and short margins at the ends. They form a disk
on the sphere. In the complementary disk the tracks pair at
the two ends of the string, with no closed component, since
there is exactly one join. This is the ball for an interval
with free ends and no compression. Indeed the two arc systems
in the complementary disk are isotopic relative to the
boundary, and the resulting identification extends over the
ball. A label with no remaining feet gives a separate
one-suture ball.

Every retained circuit runs on remaining feet and the
bands between them, since neither endpoint of any side
was cut. The identifications preserve these bands. Gluing
the remaining feet and filling the circuits therefore gives
the product of an interval with the ribbon surface of the
strings capped along the retained circuits. Each component
still has free ends, so each surface has boundary. The cut
is balanced and gives a product sutured manifold. By
\cite[Proposition~4.7]{TY} its group occurs as the top
summand for the oriented disks. It has dimension one.
\end{proof}

\begin{lemma}\label{lem:parity}
For $K=J$ all signed face maps can be taken odd in the
vertex parities of the all-positive totalization, in the
representative of Proposition~\ref{prop:gradedcube}.
\end{lemma}
\begin{proof}
Fix a direction $i$. With $i$ filled and all the others
drilled the group is nonzero by Lemma~\ref{lem:avoid}.
It stays nonzero on replacing any of the other drilled
sutures by large integer sutures. Indeed the positive
bypass triangle with third term the drilled group shows
that at least one of the groups at $n,n+1$ is nonzero.
The surgery triangles starting at $n-1,n$ and
Lemma~\ref{lem:ranges} show that they vanish together.
Induct on the number of replacements.

Thus the filled term on every original $i$-edge is nonzero.
By \eqref{eq:bypassgrowth} both bypasses are nonzero.
The surgery map
$H_i$ is homogeneous in relative parity. Its expression
as a linear combination of $\Psi_i^+,\Psi_i^-$ with
both coefficients nonzero implies that the two
homogeneous bypasses have the same parity. Indeed if their parities differed, the two parity
components of $H_i$ would both be nonzero.

Use the positive reference parities of
Lemma~\ref{lem:positiveface} with the cone suspensions.
Both geometric bypasses are odd in these parities.
On any full lifted cube first use its own parities
and cone suspensions. Before selecting the surface
degrees, take just the distinguished summands.
At each vertex its parity differs from the reference
by a constant, including the contribution from the
separate lines. The entire edge on these summands is
a geometric bypass up to a unit by marked excision and
the choice of generators on the separate factors.
It is nonzero and odd for both parity conventions.
Thus the constants coincide along every edge of
this lifted cube. It is essential to do this before
selecting a degree, since individual blocks may vanish.
Passing to the joint summands and to the equivalent
diagrams on common faces is even. Consequently every
totalized component, odd in the lifted parities by
\cite[Construction~7.7]{Ye}, is odd in the reference
parities as well.

Taking vertex homology in the joint summands preserves
this calculation. Indeed the summands are graded by
parity and the contractions at their vertices may be
taken odd. Each transferred term has one more differential
factor than contracting homotopies.
\end{proof}

\subsection{The differentials for the partial fillings}\label{subsec:transfer}

We now work on the drilled generator lines. We give the
transfer explicitly to compare its entries for different
$V$. This is the construction of \cite[Sections~8.1 and~9.1]{BLSY}
with a common choice of splitting.

Split $(\mathcal C,D^+)$ into representatives of homology,
boundaries and a complement of the cycles in each surface
degree. When using Lemma~\ref{lem:parity}, refine the
splitting by parity. Fix this splitting before choosing
the retained set $V$. Write $\iota,p$ for inclusion of
representatives and projection to homology. On the boundaries
take $h$ to be minus the inverse of $D^+$ from the complement,
and set $h=0$ on the other two summands. Thus
$$
 D^+h+hD^+=\iota p-1,\qquad p\iota=1,\qquad
                h^2=h\iota=ph=0 .
$$
For $\Delta=D(V)-D^+$ put
$$
        I_V=\sum_{r\ge0}(h\Delta)^r\iota,\qquad
        T_V=p\Delta I_V .
$$
Every term of $\Delta$ raises $\sum_{i\in B}x_i/a_i$ by at
least one, whereas $h$ preserves this sum. The series is
therefore finite. We have $p I_V=1$ and
$$
 D(V)I_V=\iota T_V-hD^+\Delta I_V
        =\iota T_V+h\Delta D(V)I_V .
$$
Applying $(1-h\Delta)^{-1}$ after rearranging gives
$D(V)I_V=I_V T_V$. Here $D^+\Delta=-\Delta D(V)$
by the two square zero identities. Hence $T_V^2=0$. For
the filtration by the same sum, $I_V$ induces $\iota$ on
the associated graded, so it is a quasi-isomorphism. This
works separately in the $Q$ degrees of
Proposition~\ref{prop:partial}.

Choose one graded isomorphism $\mathcal F_*$ from the
all-positive homology to the drilled group as in
Lemma~\ref{lem:positiveface}. Transport $T_V$ by
$\mathcal F_* T_V\mathcal F_*^{-1}$, using the same bases
of the lines of Lemma~\ref{lem:drilled} for all $V$.
We give a direct verification of the domain assertion in
\cite[Theorem~9.4]{BLSY} for this construction, keeping track
of the direction convention.

At a crossing $q$ the meridian of a face passes a mark of
$D_q$ once per incident sector of the face. In the model of
Section~\ref{subsec:balls} the four vertical edges of the
oriented polygon run alternately up and down in cyclic order
around the crossing. All the grading meridians $m_i$ have the
orientation opposite to their drilled sutures $\mu_i$.
This is a single reversal at every puncture. Their intersection signs with $\bd D_q$
therefore alternate in exactly the same order as the signs
in the corner map. The join orientation is fixed by the
horizontal lower side and the vertical upper side. All the
charts can be taken oriented with these colors, independently
of the orientations of the individual circles. Consequently
there is one $\eta\in\{1,-1\}$ such that
$$
                  -\bd D_q\cdot m_i=\eta C_{qi}
                   \qquad(q\text{ a crossing},\ i\in B).
$$
Repeated sectors are counted with multiplicity on both sides.

For a term of the transferred matrix let $b_i$ count its
negative choices in direction $i$, including repetitions.
Its shift is $\sum_i b_i f_i$ since the contraction preserves
all surface indices. Evaluating on $[D_q]$ by
Lemma~\ref{lem:coordinates} and \eqref{eq:surfaceweights}
gives $f_i(D_q)=-2\bd D_q\cdot m_i$ by linearity. On
the crossing coordinates the difference between the
target and source degrees is twice
the difference of occupancies by Lemma~\ref{lem:drilled}.
Hence a term from $\bmx$ to $\bmy$ has
$\bmy-\bmx=\eta Cb$. Use the matrix as it stands if
$\eta=1$. If the opposite convention is used, transpose all
the matrices at once in the generator bases, keeping the same
labels on the dual lines. This leaves square zero and all
the homology dimensions unchanged, including on each
preserved $Q$ summand, since a matrix and its transpose
have the same rank. Denote the resulting differential by
$d_V$ and put $d_K=d_B$. By Proposition~\ref{prop:partial},
\begin{equation}\label{eq:partial}
 \dim_{\bbC} H_*(\SFC(K;\bbC),d_V)
                =\dim_{\bbC}\SHI(M_V,\gamma_V).
\end{equation}
The equality holds in the $Q$ degrees up to one translation.

\begin{lemma}\label{lem:retention}
Each nonzero entry of $d_K$ has a positive domain and
strictly lowers the Maslov grading in a relative $\Spin$
summand. The matrix of $d_V$ is obtained by keeping exactly
the entries with domains supported in $V$. For $K=J$ all
the drops are odd.
\end{lemma}
\begin{proof}
Every term from $\bmx$ to $\bmy$ has $Cb=\bmy-\bmx$,
where $b$ is nonnegative and nonzero. By injectivity of $C$
this determines $b$ uniquely, including for terms which
cancel. Thus $b$ is the required domain. A term is retained
precisely when $b_i=0$ outside $V$. Either the entire entry
is unchanged or all its terms are removed.

The domain criterion of Section~\ref{sec:domains} gives the
relative $\Spin$ assertion. The Euler measure is nonnegative
and some changed corner has a positive sector average, giving
a positive index. On $J$ each term of $T_V$ is odd by
Lemma~\ref{lem:parity}, since $h$ is odd and the number of
factors $\Delta$ exceeds the number of factors $h$ by one.
By Lemma~\ref{lem:drilled} the parity difference is the
relative intersection parity, which is the Maslov difference
modulo two. Dualizing does not change this difference.
\end{proof}

Write $d_K^{(1)}$ for the part lowering the Maslov grading by
one. This part squares to zero by strict decrease.

\section{The coefficient of an empty polygon}\label{sec:support}

We retain the notation of Section~\ref{sec:filling}. We give
an alternative proof of the nonvanishing assertion in
\cite[Theorem~10.1]{BLSY} for the differential chosen in
Section~\ref{subsec:transfer}. We will apply it on each
component of $J$.

\begin{prop}\label{prop:polygon}
Suppose the parameters are sufficiently large. For
$\bmx,\bmy\in\states(K)$ we have
$[\bmy]d_K^{(1)}\bmx\ne0$ if and only if there is an empty
embedded bigon or rectangle from $\bmx$ to $\bmy$.
\end{prop}

Let $D$ be such a polygon from $\bmx$ to $\bmy$. Following \cite[Section~4.2, pp.~35--36]{BLSY},
we first fix the disk gradings outside $D$. If a circle containing a side of $D$ returns
through its interior, the remaining generators need not
be just $\bmx$ and $\bmy$.

\begin{example}\label{ex:return}
Take three $\alpha$ circles $A,B_0,C$ and three $\beta$ circles
$L,R,T$. Specify the following cyclic orders of their crossings
and take all local intersection signs positive.
$$
\begin{array}{ll}
 A=(l_0,r_0,l_2,r_2),&L=(l_0,l_1,l_2,l_3),\\
 B_0=(l_1,r_1,w),&R=(r_0,r_1,r_2,r_3),\\
 C=(l_3,r_3),&T=(w).
\end{array}
$$
For $0\le i\le 2$, the circuit
$(l_i,r_i,r_{i+1},l_{i+1})$ follows consecutive edges and turns
left at each corner. Fill just these three circuits. They give
three squares whose union is the embedded rectangle $D$ in
Figure~\ref{fig:return}. The corner columns are independent, as
one sees by reading the coefficients at $l_0,l_1,l_2$ in order.
Thus the diagram is balanced and nice, with $H_2=0$, by
Section~\ref{sec:enlarge}.

\begin{figure}[!ht]
\centering
\includegraphics{figures/return.pdf}
\caption{The two blocks in Example~\ref{ex:return}, with $w$
omitted. The move from solid to hollow points uses all of $D$ on
the left and only the top square on the right, at the other visit of $A$.}
\label{fig:return}
\end{figure}

The point $w$ is forced by $T$ and is the only crossing outside
$D$. The four generators, with $w$ suppressed, are
$$
 \{l_0,r_3\},\quad \{r_0,l_3\},\qquad
 \{l_2,r_3\},\quad \{r_2,l_3\}.
$$
The first pair is connected by $D$ and the second by the top
square. All four have the same exterior disk grading by
Lemma~\ref{lem:drilled}. Each small square has four
distinct labels. The bottom and third rows of $D$ both lie on
the attaching circle $A$.
\end{example}

We also fix the occupied row and column occurrences in $D$,
as in Section~\ref{sec:disk}. In Example~\ref{ex:return} this
separates the four generators into two blocks of size two.
In general we will show that the differential for the partial
filling along $D$ preserves each block and that its homology
is accounted for by the blocks of size one. The block
containing $\bmx$ and $\bmy$ must then be acyclic.

\subsection{Filling the faces of a polygon}\label{subsec:fillpoly}

Let $D$ be any closed embedded rectangle or bigon as in
Section~\ref{sec:disk} and let $V_D$ be its set of tiles.
We use the word \emph{strand} for a component of the
intersection of an attaching circle with $D$, including its
boundary. In a rectangle these are the rows and columns of
the developed array. In a bigon each strand lifts to two
opposite rows or two opposite columns. In particular, every
strand is an arc. It gives a consecutive string of feet on
the ball of its attaching circle.

Recall that a block for $D$ is specified by the points of a
generator off $D$ and its occupied strands in $D$. If $k$ rows
and $k$ columns are occupied, its size is $k!$ in a rectangle
and $2^k k!$ in a bigon. Write $s(D)$ for the number of blocks
of size one.

\begin{lemma}\label{lem:polygon-rank}
We have
$$
 \dim_{\bbC}\SHI(M_{V_D},\gamma_{V_D})=s(D).
$$
\end{lemma}
\begin{proof}
We calculate the left hand side by decomposing along disks.
We describe the disks in the drilled manifold $X$ and keep the
attaching annuli for $V_D$ fixed throughout.

\smallskip
\noindent\emph{The disks.}
Take the crossing disks at all crossings outside $D$. In
addition, take one disk $E_s$ for each strand $s$ of $D$.
To construct $E_s$, work first in the ball of the corresponding
attaching circle, before identifying the feet. On its boundary
sphere take the feet of $s$ together with the bands between
successive feet described in Section~\ref{subsec:balls}.
They form a disk, since the string is linear. Enlarge this
disk slightly past the two tracks and a short distance beyond
the two ends of the string. Its boundary now crosses both
tracks at either end. Push its interior into the ball to get
$E_s$.

Distinct strands on one circle are separated by open intervals
outside $D$. Indeed, in the developed disk each end leaves
$D$ on continuation along its attaching circle, also at a
corner. Even if a strand contains all the crossings of the
circle, there is such an interval between its ends. We can
therefore choose the enlarged disks disjointly on each sphere,
with their boundaries missing all feet. After the feet are
identified, the $E_s$ are properly embedded, pairwise disjoint
and disjoint from the chosen exterior crossing disks.
See Figure~\ref{fig:strand}.

Each side of a tile in $V_D$ runs between consecutive feet of a
single strand. All its corners are in $D$. Thus each retained
circuit stays within the strings and their intervening bands,
away from the ends where the disks cut the tracks. In particular
one can choose the thin attaching annuli disjoint from the
whole disk system. After filling, the disks still have four
suture intersections each. In thin suture annuli every
intersection arc spans the annulus and meets its core once.

\smallskip
\noindent\emph{The pieces of a label ball.}
Cut along all these disks, with either orientation on each.
In the ball of a given label, each $E_s$ cuts off a ball
containing the string of $s$. The remainder is a ball, since
the cuts push in disjoint disks of its boundary sphere.
All feet at crossings of $D$ are on the balls cut off in
this way. The remaining feet have been separated by the
exterior crossing disks.

At the two ends of a string number the four track endpoints
$1,2,3,4$ in cyclic order, with $1,2$ at the same end.
The two faces of $E_s$ give complementary pairings
$$
 (1,4),(2,3)\qquad\text{and}\qquad (1,2),(3,4).
$$
Indeed the four intervening arcs alternate between $R_+$ and
$R_-$. The new positive disk face pairs across the negative
arcs, and the negative face across the positive arcs, by
\cite[Definition~2.7]{J2}. Reversing $E_s$ exchanges the two
pairings. Call $s$ \emph{active} if on the ball of its string
the pairing continues the tracks separately from one end to
the other. Otherwise it joins the tracks at either end.

\begin{figure}[!ht]
\centering
\includegraphics{figures/strand.pdf}
\caption{The dashed curve $\bd E_s$ encloses three feet.
On the ball containing the string the active pairing is $(1,4),(2,3)$
and the inactive pairing is $(1,2),(3,4)$. The remaining ball receives
the other pairing.}
\label{fig:strand}
\end{figure}

It follows that on the remaining ball of the label, an active
strand gives a join and an inactive strand a continuation.
At an exterior crossing let us call the choice giving a join
on both balls an occupation, as in Figure~\ref{fig:feet}.
Consequently, this remaining ball has a single suture if and
only if
\begin{equation}\label{eq:onejoin}
 \#\{\text{active strands of the label}\}
 +\#\{\text{exterior occupations on the label}\}=1.
\end{equation}
Indeed its tracks still have the original cyclic order, with
the string of each strand replaced by one pairing.

\smallskip
\noindent\emph{The piece over $D$.}
On the ball cut off by $E_s$, the string with short margins
is a disk on its boundary sphere. The complementary disk
contains two arcs with the specified pairing and no closed
component. For an active strand this is the ball of a circle
obtained by closing the strand through a new gap and compressing
on the side of its color. For an inactive strand this is the
ball of an interval with free ends and no compression.
In fact, both models agree with the given ball on the whole
string, including the parametrized feet. On the complementary
disk two systems of disjoint arcs with the same pairing are
isotopic relative to the boundary, by cutting along the arcs.
The signs of the regions are fixed by the track collars.
Extend the resulting boundary identification over the ball.
In particular, the identifications agree on the feet to be
glued and preserve the marked filling annuli.

Glue the feet of all the crossings in $D$ and perform the
retained fillings. In the ribbon surface the crossing squares
and intervening strips form a neighborhood of the subdividing
arcs and the boundary of $D$. Capping the tile circuits
restores the characteristic disk $D$ with a collar and the
short ends of its strands. This is still a disk. The ends are
on disjoint attaching intervals in the collar, including the
two ends of different colors at a corner. The only additional
bands are the new closing gaps of the active strands.
In particular, different active visits of one original
circle are closed separately at this stage.

Let $a,b$ be the numbers of active horizontal and vertical
strands, respectively. The resulting oriented surface $R$ is a disk
with $a+b$ bands. The three-manifold over it is $R\times I$
with a two-handle for each active strand, on the bottom for
$\alpha$ and the top for $\beta$. The cocores of the closing
bands times $I$ cut $R\times I$ into a ball. Each attaching
circle meets the boundary of its corresponding disk once
and is disjoint from all the other disks. Thus the two-handles
cancel the corresponding one-handles and we get a ball. Its suture is $\bd R$ at middle
height.

The closed active strands form a basis of $H_1(R;\bbz)$,
since they are dual up to signs to the cocores of the bands. In this basis the
intersection form has matrix
$$
  \begin{pmatrix}0&P\\-P^{\mathsf T}&0\end{pmatrix}.
$$
In a rectangle orient the horizontal strands to the right and
the vertical strands upwards. Then $P$ is the $a\times b$
matrix of ones. In a bigon, fix one lift of a horizontal strand.
It meets both lifts of each vertical strand, and these lifts
are oppositely directed by the half-turn. The two intersections
downstairs have opposite signs, so $P=0$. There are no other
intersections in the closing bands. Since the rank of the
intersection form is twice the genus of $R$ and
$\chi(R)=1-a-b$, we get
$$
 |\bd R|=
 \begin{cases}
    a+b-1 & \text{if $D$ is a rectangle and $ab>0$,}\\
    a+b+1 & \text{otherwise.}
 \end{cases}
$$
In particular the ball has a single suture precisely for
$(a,b)=(0,0)$ or, in the rectangle case, $(a,b)=(1,1)$.

\smallskip
\noindent\emph{Summing the gradings.}
For every choice of orientations the cut manifold is balanced. Each ball has
sutures by the preceding computation. At each disk the Euler
characteristic of each of $R_+$ and $R_-$ increases by one.
Indeed, cutting along the two arcs on that side adds two,
and gluing in the corresponding disk face along two intervals
adds $1-2$. This also computes the change for the simultaneous
cut since the disks are disjoint.

Let $E_1,\ldots,E_t$ denote all the cutting disks with fixed
reference orientations. The spanning arcs verified above
give the decomposing surface condition of
\cite[Definition~2.7]{J2} for every orientation of the union. They are weakly admissible, each with
$c(E_i)=4/2-1=1$.
By \cite[Proposition~4.7(1),(5)]{TY} their simultaneous grading
is supported on $\{\pm1\}^t$. For $\delta\in\{\pm1\}^t$
put $E_\delta=\coprod_i\delta_i E_i$. By parts (2) and (4)
of the same proposition, the summand of degree $\delta$ is exactly
the summand of degree $c(E_\delta)=t$ for $E_\delta$, since
$\sum_i\delta_i\lambda_i=t$ forces $\lambda_i=\delta_i$ for
all $i$. By part (6) this summand is the sutured instanton
homology of the corresponding cut.

By the ball calculation in the proof of
Lemma~\ref{lem:drilled}, the contribution is one if
every ball has a single suture and zero otherwise.
The tree of product handles in that argument only
requires balance of the union.

Condition \eqref{eq:onejoin} selects exterior points and
occupied strands using each label exactly once. The condition
on the ball over $D$ then leaves either no points to assign,
or one row and one column in a rectangle. In both cases these
data specify a block of size one. Conversely, every block of
size one has one of these forms and determines all the disk
orientations uniquely. Summing the contributions proves the
lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:polygon}]
Lemma~\ref{lem:retention} and the index-one classification
\cite[Theorem~7.4]{J2} give one inclusion. Conversely, let $D$
be an empty embedded bigon or rectangle from $\bmx$ to $\bmy$.
By Lemma~\ref{lem:retention}, every nonzero entry of $d_{V_D}$
has domain supported in $D$. Such an entry fixes the
occupations off $D$ and preserves the total on each strand.
Indeed, each tile in $D$ has corner sum zero on each strand,
by cancellation of the two ends of each side of the given
color. This holds separately on different occurrences of one
label. Hence $d_{V_D}$ splits over the blocks for $D$.

The differential vanishes on a block of size one. If $C_b$
denotes the complex of a block $b$, then
$$
 s(D)+\sum_{|b|>1}\dim_{\bbC}H_*(C_b)
   =\dim_{\bbC} H_*(\SFC(K;\bbC),d_{V_D})
   =\dim_{\bbC}\SHI(M_{V_D},\gamma_{V_D})=s(D),
$$
by \eqref{eq:partial} and Lemma~\ref{lem:polygon-rank}.
Thus every block of size greater than one is acyclic. The extra disks $E_s$ were used only to
compute the right hand side of \eqref{eq:partial}. We need
no comparison of their gradings across the filling.

All points common to $\bmx$ and $\bmy$ lie outside $D$.
There are none in the interior by emptiness and none on the
sides since the boundary labels are already used. In a
rectangle the occupied rows and columns are the two boundary
rows and the two boundary columns. In a bigon the two boundary
strands meet twice. In either case the block consists of
$\bmx$ and $\bmy$. By Lemma~\ref{lem:retention}
the only possible nonzero entry in this block is from $\bmx$
to $\bmy$, since the reverse domain is $-D$ and the differential
strictly lowers the Maslov grading.
Acyclicity forces its coefficient to be nonzero. By
Lemma~\ref{lem:retention} this is the coefficient in $d_K$,
and $\mu(D)=1$.
\end{proof}

\begin{remark}
In Example~\ref{ex:return} the partial filling along $D$ is the
full filling. Lemma~\ref{lem:polygon-rank} gives dimension zero.
The two blocks are acyclic separately. Thus the coefficient
of the whole rectangle and that of the top square are both
nonzero, although the exterior disk grading does not
distinguish the two blocks.
\end{remark}

\section{Recovering the instanton homology of the original diagram}\label{sec:instant}

We return to the enlargement $H\to P\to J$ of
Section~\ref{sec:enlarge}. We will apply
Section~\ref{sec:support} to $K=J$ for two sets of faces.

Let $(M_H,\gamma_H)$ be the sutured manifold associated to a
connected component of the ribbon of $H$. We assume that this
component has a generator and use $H$ for the restricted diagram. We use the product decompositions of
Section~\ref{sec:enlarge}. In the nice case drilling once in each filled face leaves an annular
collar there, so there are no further cuts needed in those faces. Edges incident to no
filled face are kept. If there are no filled faces, we take the differential to be zero
by Lemma~\ref{lem:drilled}, whose proof includes the case
of no fillings. In the rest of this section we assume
that there is at least one filled face.

Recall that $U$ is the set of faces of $J$ subdividing the
original filled faces of $H$. Let $d_U$ and $d_J$ be the
differentials for this partial filling and the full filling
as in Section~\ref{subsec:transfer}. In particular, both
are obtained from the same graded mixed cube.
Using the drilled identification, we write $d_{U,A}$ for the block of
$d_U$ on the lines $\bmx A$ associated with a choice $A$ of one diagonal in
each exterior tile $R_i$. We prove the following proposition.

\begin{prop}\label{prop:recovery}
For the enlargement $H\to P\to J$ of Section~\ref{sec:enlarge} one can choose a
single graded mixed cube on $J$ for which the following hold.
\begin{enumerate}[label=(\roman*)]
\item Each $d_{U,A}$ is a direct summand of $d_U$ and agrees entry by
entry with the principal matrix of $d_J$ on the lines $\bmx A$.
\item The summand preserves the relative $\Spin$ splitting of $H$ and
lowers the original Maslov grading by positive odd integers. Its
drop-one part is supported precisely on the lifted arrows of $H$.
\item All choices of $A$ give filtered isomorphic complexes in the old
grading, with
$$
        \dim_{\bbC} H_*(\SFC(H;\bbC),d_{U,A})
                       =\dim_{\bbC}\SHI(M_H,\gamma_H).
$$
\end{enumerate}
\end{prop}

We first compare the two differentials on the generators
$\bmx A$. To determine the dimension of the homology, we use the
two opposite choices $F$ and $G$ from Section~\ref{sec:enlarge}.

\subsection{The two fillings}

\begin{lemma}\label{lem:selection}
For each choice of $A$, the generators $\bmx A$ span a direct
summand of the complex with differential $d_U$. On this summand,
the differential agrees with the corresponding submatrix of $d_J$.
\end{lemma}

\begin{proof}
A domain in $J$ from $\bmx A$ to $\bmy A$ has corners only
at the original crossings. By Lemma~\ref{lem:descent} it is
supported on $U$. Thus Lemma~\ref{lem:retention} gives
equality of the two entries.

Let $Q=F\cup G$ consist of the four corners of each exterior
tile. For any diagonal
choice $A$ let $c_A$ be its occupied and vacant labels on $Q$ in the natural disk
coordinates of Lemma~\ref{lem:drilled}. The specified occupations already exhaust all
new labels, so these
degrees select precisely the lines $\bmx A$. Even an old crossing off the closed subdivision
remains available. A retained meridian follows the circuit of a face of $U$ and meets a
crossing disk only at a sector on that circuit. Hence the disks in $Q$ are geometrically
disjoint from all retained meridians and thin attaching annuli. The surviving shifts have
zero $Q$ coordinates. The contraction and perturbation preserve these degrees, and each
selection is a direct summand.
\end{proof}

\subsection{The relative gradings}

Write $d_A=d_{U,A}$. By Lemma~\ref{lem:selection}, $d_A$ is the
principal submatrix of $d_J$ on the generators $\bmx A$.

\begin{lemma}\label{lem:choices}
The differential $d_A$ preserves the relative $\Spin$ structures
of $H$ and lowers the Maslov grading by positive odd integers.
The nonzero entries of $d_A^{(1)}$ correspond to the empty
embedded bigons and rectangles in $H$. For any two choices of
$A$, the resulting complexes are filtered isomorphic.
\end{lemma}

\begin{proof}
Write $d=d_J$ for the full differential on $J$. For any domain between $\bmx A$ and $\bmy A$ the
corner vector is supported at old crossings. Hence every such array is a subdivision,
including for signed arrays, by Lemma~\ref{lem:descent}. Conversely every old array lifts. The
domain criterion of Section~\ref{sec:domains} gives exactly the original relative $\Spin$
equivalence. By Lemma~\ref{lem:retention} a nonzero full entry
has a positive domain of odd index. Its descended array is
nonnegative. A square has only square descendants and a bigon has exactly one bigon
descendant, so Euler measure is unchanged. All old sector averages are unchanged and the new
selected points contribute zero. Thus the Maslov drop agrees with the old index. Every old
empty polygon lifts to an empty polygon because $A$ misses the closed
subdivision. By Proposition~\ref{prop:polygon} on $J$ and the index-one
classification on $H$, this proves the assertion about $d_A^{(1)}$.

Index selections by bit strings, with 0 at the input diagonal of each tile. For any path of
nonzero entries of $d$ from $\bmx A$ to $\bmy B$ let $T$ be the sum of their positive domains.
Subtract the signed tile changes and apply Lemma~\ref{lem:descent} to get
$$
  T=\widehat W+\sum_i(B_i-A_i)R_i,\qquad C_H W=\bmy-\bmx .
$$
The supports in the sum are disjoint from one another and from $U$. Thus $W\ge0$ and $A\le
B$. At every intermediate state the partial domain is bounded by $T$. At each changed tile
its coefficient is zero or one and alone controls all four corner changes. These occupations
exhaust the new labels, so every intermediate state is $\mathbf z C$ for some $A\le C\le B$.

Consequently the principal matrix of $d$ on any interval of selections squares to zero.
Arrows leaving the interval cannot return. When only bit $i$ changes, let $M_i$ be the block
from $A$ to $B$. The full square gives
$$
                       d_BM_i+M_i d_A=0 .
$$
After identifying the generators with those of $H$, every diagonal entry of $M_i$
is nonzero by Proposition~\ref{prop:polygon} applied to the
empty single tile $R_i$. The index of a nonzero entry
is $1+\mu(W)$ by taking the tile first, then the subdivision. Off the diagonal the old
domain has a changed corner and nonnegative Euler measure, so its index is positive. The
full drop is odd, hence the old index is even.

The matrix $M_i$ is therefore triangular with nonzero diagonal and filtered inverse in the
old grading. Let $P_A \bmx=(-1)^{m(\bmx)}\bmx$ for an integral Maslov height $m$
on each old class.
Since $d_A$ is odd, $M_iP_A$ is a filtered chain isomorphism from $A$ to $B$. The leading
differentials intertwine by its diagonal part. Reverse a change by the inverse. In
particular all $2^l$ selections have the same total homology dimension. This argument
concerns choices of exterior matching in a fixed cube and is independent of the transport
calculation of Section~\ref{sec:cancel}.
\end{proof}

\subsection{The surface grading}

Keep the orientations in the mixed cube. On the natural disk degrees set
$$
         k=|Q|,\qquad \ell(c)=\sum_{q\in Q} (c_F)_q c_q,
         \qquad S=\coprod_{q\in Q}(c_F)_q D_q .
$$
In this notation a negative sign on a disk reverses its orientation. The same symbols for
surfaces will be used in the partial filling. By \cite[Proposition~4.7(2),(4)]{TY},
$\ell$ is precisely
the natural grading of this union. By Lemma~\ref{lem:coordinates} its differences are
computed by the same linear combination of the crossing
degrees in the mixed cube. We use the natural origins at
the two ends of the comparison.
Each component has four
marks, so the union has bound $k$. In fact $k$ is a multiple of four.

Write $L_j$ for the total homology dimension at height $j$ of the $U$ transfer in the
natural drilled grading, and $R_j$ for the dimension at height $j$ of $\SHI(M_U,\gamma_U)$
in the induced natural grading. Both vanish outside $[-k,k]$ by the generator lines on the
left and \cite[Proposition~4.7(5)]{TY} on the right. On the left height $k$ selects
exactly the states $\bmx F$,
since every summand of $\ell$ is at most one. Similarly height $-k$ selects exactly $\bmx G$. In
terms of a state $w$, the height is $k$ minus twice the number of its mismatches with $F$ on $Q$.

By Lemma~\ref{lem:selection} and its proof the disks in $Q$
miss the attaching annuli for $U$. Apply
Proposition~\ref{prop:partial} and \eqref{eq:partial} to get
\begin{equation}\label{eq:shift}
             R_j=L_{j+s}\qquad(j\in\bbz)
             \quad\text{for a single }s\in\bbz .
\end{equation}
Indeed, if a common degree $\lambda$ gives the two natural
degrees $\lambda-a$ and $\lambda-b$, sum the dimension
equalities over $\ell(\lambda-b)=j$ to obtain
$s=\ell(b-a)$. No disjointness from the auxiliary arcs
$\zeta_{i,\pm}$ is needed.

\subsection{Decomposition along the crossing disks}

\begin{lemma}\label{lem:extrema}
If $Q\ne\varnothing$, then
$$
 R_k=R_{-k}=\dim_{\bbC}\SHI(M_H,\gamma_H).
$$
\end{lemma}

\begin{proof}
For any diagonal choice $A$ orient each cutting disk of $Q$ so its specified grade in $c_A$
becomes $+1$. We first identify the simultaneous cut topologically and check balance.
We use the model of Section~\ref{subsec:balls}.
The fillings along $U$ commute with these cuts, since the
attaching annuli miss the disks. Indeed, any circuit traversing
a band adjacent to a removed foot would use a sector at that
foot. This checks disjointness at every visit, even if two
contributions to a meridian row cancel.

Every added label meets $Q$ in \emph{exactly two consecutive feet}. Indeed, it belongs to a
single exterior tile and its two occurrences are the endpoints of a side of that unit tile.
No old label meets $Q$. On each new label one of these two feet has a join, and the other
has a vacant smoothing. The band between the two feet and every sector at those feet miss
all retained filling annuli. This permits a simultaneous description for all choices of diagonals.

Keep the entire remaining linear string of feet and bands, including a short margin beyond
each outermost surviving foot. It is a disk on the boundary sphere of the label ball. On the
complementary disk there are four track ends, two at either end of the string. At the join
each incoming pair is connected, and at the vacancy each track continues to the next band.
Consequently the complementary disk has just two disjoint arcs, each connecting the two ends
at \emph{one} margin, with no closed component. Their endpoint pairing is unchanged when
join and vacancy exchange positions. Two such systems of arcs are isotopic relative to the
boundary of the disk, by cutting off the two outer disks and extending over the remaining
disk. Extending the boundary identification over the ball gives the model of an uncompressed
interval in either case. If there is no remaining foot, the two tracks run from the join
through the vacancy back to the join, producing a single suture on a separate ball.

These identifications agree on the whole surviving string, including the parametrizations of
the feet, for every diagonal choice. The signs on the complementary regions are determined
by the unchanged track collars and alternation across the arcs. For an isolated ball choose
the identification matching the two signed disks. The old cyclic balls are unchanged.
Regluing all surviving feet therefore gives the same marked ribbon of circles and intervals
in every case. Every retained circuit, including its thin annulus, stays in the unchanged
pieces. Extend over its filling with the original parametrization. In particular there is no
claim of uniqueness of arcs on a multiply punctured sphere.

We next remove the intervals introduced by the enlargement.
Only the disks in $Q=F\cup G$ have been cut. There can still be many crossings off the
subdivision. On each new interval cut transversely once in \emph{every} segment between
consecutive surviving feet that is incident on neither side to $U$. These segments are the
same for every diagonal choice, since the two removed feet lie together in one gap and the
surviving string is fixed. These transverse cuts are disjoint product disks. Their strips
have no compression, the attaching annuli miss them and each boundary meets the sutures
twice. No strip along an old circle is cut.

Consider an uncut crossing outside the closed subdivision. If both labels are new, all
incident interval pieces now end in short tips. Its neighborhood is the product of a disk
with the height interval, a separate one-suture ball. If just one label is new, its two tips
form a small enlargement of the old strip on its two sides. Absorb these tabs in the
boundary collars without changing the old compression or the order on the strip. If both
labels are old, keep the crossing. This exhausts the crossings outside the subdivision,
including along unused old edges.

A new--new crossing meeting the closed subdivision is interior to an old face and all four
quadrants there are used. An old--new crossing meeting it lies inside an old edge. Both
adjacent sectors on each filled side occur, and on an unfilled side neither occurs. Thus the
ends of the used pieces lie on exposed old edges. No new interval can close in the
subdivision because of its exterior join. Retract the remaining tips in the empty collars.
For each old face take its characteristic disk before boundary identifications. Filling all
descendants restores this disk with its boundary partitioned by the old corners and
subdivisions. Absorb the subdivisions in the edge parametrizations on both sides at once.
Glue the disks back on the original band sides in order, including repeated visits at a
vertex. The new lines have no compressions and can now be forgotten. Taking the product with
the height interval and keeping the old compressions gives $(M_H,\gamma_H)$ up to
one-suture balls.

The sutured manifold just recovered is balanced. Undo the transverse product cuts by contact
one-handles at suture segments. Each adds a band to each of $R_+$ and $R_-$ and leaves
boundary on the affected regions. Thus all intermediate objects and the object immediately
after the $Q$ cut are balanced. In $(M_U,\gamma_U)$ the disks in $Q$ are proper with four
transverse marks and spanning arcs in thin suture annuli. Each spanning arc is nonseparating
in its annulus and meets the core once, including when the same annulus is visited
repeatedly. The union $S$ is therefore a weakly admissible decomposing surface without
closed components. Cutting along $S$ uses precisely the $F$ pattern, and cutting along $-S$
uses the $G$ pattern. By \cite[Proposition~4.7(2),(6)]{TY}, these
two decompositions compute $R_k$ and $R_{-k}$, respectively. Each subsequent
transverse disk has bound zero, so preserves the whole
dimension by \cite[Proposition~4.7(5),(6)]{TY}. The extra balls contribute dimension
one since each is a product. The exterior product cuts of
Section~\ref{sec:enlarge} preserve this dimension.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:recovery}]
By Lemmas~\ref{lem:selection} and~\ref{lem:choices}, it remains
to compute the dimension of the homology of $d_F$. If
$Q=\varnothing$, there are no added circles and the grading is
trivial. The assertion follows from \eqref{eq:partial}.

Suppose that $Q\ne\varnothing$. Put
$$
 d=\dim_{\bbC}\SHI(M_H,\gamma_H),\qquad
 h=\dim_{\bbC}H_*(\SFC(H;\bbC),d_F).
$$
By Lemmas~\ref{lem:extrema} and~\ref{lem:choices}, we have
$$
 R_k=R_{-k}=d,\qquad L_k=L_{-k}=h.
$$
If $d>0$, then $k+s,-k+s\in[-k,k]$ by \eqref{eq:shift}. Hence
$s=0$. Similarly, if $h>0$, then $k-s,-k-s\in[-k,k]$, so again
$s=0$. In either case $d=h$ by \eqref{eq:shift}. This also holds
when both groups vanish.
\end{proof}

\section{Signed counts on the original and enlarged diagrams}\label{sec:ordinary}

We compare the sutured Floer coefficient of an arrow
$\bmx\to\bmy$ of $H$ with that of its lift
$\bmx F\to\bmy F$ in $J$. We show that a single choice of
signs at the generators of $H$ makes the coefficients agree
on all these arrows.

\subsection{A common domain for the two orientation problems}

We stabilize the two diagrams to compare the signs of their
sutured Floer differentials. These stabilizations leave the
instanton cube, the matching $F$ and the graph $G_J$ unchanged. We use
\cite[Sections~5--7]{J1} for the signed sutured theory and \cite[Proposition~7.3 and Theorem~7.4]{J2} for nice diagrams.

\begin{lemma}\label{lem:common}
There are ordinary stabilizations $H^s,J^s$ of the same size with the original respective
sets of states and polygon graphs. Their symmetric products contain a common open set $Z$
with $\pi_2(Z)=0$. The two attaching tori restricted to $Z$ coincide with their respective
counterparts. The common intersection points are precisely the stabilized states $\bmx$ on one
side and $\bmx F$ on the other.
\end{lemma}
\begin{proof}
For each connected old ribbon identify the crossing charts and intervening bands and then
the old filled disks, forgetting their subdivisions. In the presence of identifications do
this on the parametrized boundary circuits before attaching the disks. Include collars on
all unfilled sides and keep all unused edges. The points of $F$ miss this compact set for
small collars.

First make the same stabilizations on both sides. A common exterior disk exists on each
ribbon. Choose a missing side of an old edge by Section~\ref{sec:strips}. If an
end square was placed
there, use the open third nearest an old corner, away from the square. Over the middle of
the resulting edge of $P$ go just beyond the outermost parallel member, away from the
endpoint grids. The remaining exterior on that side is unfilled. This gives a disk in
boundary regions of both diagrams, disjoint from the graph of $J$. Join it to the ribbon
across the collar avoiding the finite set $F$. The widths of the grids and bands may be
chosen arbitrarily small. New curves may cross the joining collar.

On ribbon $i$ with $d_i$ old labels per color add $\max(0,3-d_i)$ ordinary genus-one
stabilizations in that disk on each side. Let $N_i$ denote the resulting common open
neighborhood of finite topology, including these handles, and put $r_i=\max(3,d_i)$. Take
the $N_i$ disjoint and sufficiently small to leave room in the exterior of $H$ and to miss
disjoint small disks about $F$ in $J$.

Now add one further ordinary genus-one stabilization \emph{on the $H$ side alone} for each
$p\in F$, in boundary regions outside the common neighborhoods on the corresponding surface
component. Only finitely many disjoint disks are required. Identify a small disk at its
unique crossing with a small disk $B_p$ about $p$ on the $J$ side, matching $\alpha$ and
$\beta$ arcs. Each disk meets just the indicated two arcs. Choose the charts orientation
preserving, orienting the extra curves as needed. These stabilizations equalize the degrees
since $F$ uses every additional label of $J$ exactly once in each color. Each stabilization
adds one forced point. The complement of the new pair in its punctured torus is a collar in
a region still meeting the surface boundary. Thus no filled tile or periodic domain is
introduced. Domains extend by zero, preserving Euler measure, endpoint averages and relative
Maslov differences. The cancelling Morse pair and its forced trajectory are local to a ball,
so the vector field description preserves the $\Spin$ labeling. We use this stabilized
grading convention also in rank one.

The required open set in both configuration spaces is
$$
           Z=\prod_i\Sym^{r_i}(N_i)
                   \ \times\prod_{p\in F}B_p .
$$
It prescribes the number of points in each of disjoint open sets and allows all collisions
in the first factors. Choose a complex structure on $J^s$ with straight perpendicular
crossing charts. Pull it back on the common pieces and extend to $H^s$ by extending a
metric, shrinking the pieces slightly if necessary. The identification of $Z$ is then
holomorphic for the induced structures, also on the diagonals.

For either color, a configuration of the attaching torus in $Z$ must use one point on the
specified arc in every $B_p$. On the $J$ side these arcs account for all added labels other
than the simultaneous stabilizations. No such label can be used a second time even if it
passes through some $N_i$. The remaining factors are exactly the full old and simultaneously
stabilized circles. The same description holds on the $H$ side. In particular the common
boundary conditions are products of circles and open intervals.

Each $N_i$ has the homotopy type of a finite wedge of circles. By \cite[Lemmas~2--3]{KS},
its $r_i$th symmetric power has the homotopy type of the $r_i$-skeleton of a torus. Adding
cells of dimension at least four leaves $\pi_2$ unchanged. This proves the claim. Components
without circles require no comparison and contribute a point.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Comparison of determinant lines}

\begin{lemma}\label{lem:pull}
Choose ordinary coherent orientations on both diagrams. At the common split structure their
restrictions to Whitney strips in $Z$ differ by a change of signs at the generators.
\end{lemma}
\begin{proof}
Use the determinant line over strip maps and splicing of \cite[Proposition~3.10 and
Definition~3.11]{OS}, as in \cite[Section~7]{J1}. We work before dividing by translation. The two
problems on $Z$ have identical target tangent bundles, identical totally real boundary
conditions and identical transverse asymptotics. Choose identical connections there. To make
the comparison off the zero set explicit, take the covariant derivative of the
Cauchy--Riemann section. A change of connection adds a zeroth-order term linear in that
section. On a smooth representative constant on the end collars this term is compact as a
map from $W^{1,p}$ to $L^p$, by compact support and the compact Sobolev inclusion on a
finite substrip. Interpolation keeps the symbol and the asymptotic operators fixed. It
identifies the orientation double covers and agrees with the identity at a solution, where
the added term vanishes. Thus the use of common connections also respects the orientation
comparison on the representatives used for splicing. The resulting Cauchy--Riemann operators
and their linearizations agree on the open space of strip maps in $Z$,
including maps away from the zero set. One may use smaller common sets with collars to extend these
choices to the two ambient problems.

Consequently both restrictions orient the same determinant line bundle, with the same
splicing identification. More explicitly take representatives constant near their ends.
Splice in $Z$ with the same end charts, cutoffs and neck length. The boundary paths after
splicing lie in the same restricted tori. Any finite-dimensional stabilization used to
describe the determinant identification for a nonsurjective operator can be chosen once for
the common linearized problem. Its kernel, obstruction space and their ordering are
identical on both sides. There is no comparison between operators of different ranks. The
orientations are continuous over each space of Whitney maps. Their ratio
$\rho(u)\in\{\pm1\}$ is constant under homotopy in $Z$ and satisfies
$$
                  \rho(u*v)=\rho(u)\rho(v)
$$
by coherence. In particular a constant class has ratio one and topological reversal inverts
the ratio. Reversal here makes no assertion about solutions of the reversed equation.

We explain why the splicing identification varies continuously with the data. For a fixed
pair of smooth representatives use an end reparametrization to make them constant on end
collars. The asymptotic problem at their common end $\bmy$ is the same on the two collars. In
fixed frames it has the form $\bd_s+J_{\bmy}(t)\bd_t$ with the two fixed transverse
totally real boundary spaces. The frames and the target norm can be taken the same on the
two copies of the end. For the split datum these are the transverse coordinate axes, and for
a small deformation the asymptotic operator remains invertible. This is the
nondegenerate-end case of the ordinary strip Fredholm setup.

Use the real $W^{1,p}$ and $L^p$ spaces for $p>2$. Write $D_i:X_i\to Y_i$ for the
linearizations at the two representatives, $i=1,2$. Choose finite-dimensional $E_i$ of
smooth range sections supported in compact substrips, spanning the cokernel after
projection. Choose also linear evaluations $b_i$ on $X_i\oplus E_i$ identifying the
stabilized kernel with a fixed real space $V_i$ of its dimension. They may be taken as
integrals against compactly supported tests together with functionals on $E_i$, since these
separate the finite-dimensional kernel. Then
$$
    A_i(\xi,e)=(D_i\xi+e,b_i(\xi,e)):
           X_i\oplus E_i\longrightarrow Y_i\oplus V_i
$$
is invertible. Use local trivializations to retain these choices on a small parameter
interval, where the inverse norms remain bounded.

Splice with a common constant neck of length $2R$, translating the compact supports to their
respective sides. Augment the spliced operator by both sets of sections and evaluations in
the same order. To check invertibility, use smooth cutoffs $\chi_1^2+\chi_2^2=1$ on the
glued strip. Each is one on its own compact supports, zero past the overlap on the other
side, with transition on the constant neck and derivative $O(1/R)$. Cut a range section by
$\chi_i$, extend by zero on each original strip, include the corresponding $V_i$ datum and
apply $A_i^{-1}$. Multiply the strip outputs by the respective $\chi_i$ again and sum,
retaining the two $E_i$ outputs separately. This gives a bounded parametrix. Composing on
either side gives the identity up to norm $O(1/R)$. Indeed the zero-order terms commute with
the cutoffs, only $\bd_s\chi_i$ occurs in the commutator, and the finite-dimensional
terms see constant cutoffs. The estimates are uniform near the given parameter. Thus a fixed
sufficiently long neck gives an inverse depending continuously on that parameter.

This realizes the usual splicing identification on orientations. The stabilized glued kernel
is identified by the evaluations with $V_1\oplus V_2$. The preglued kernel vectors have the
same evaluations, and correcting their equation with evaluation zero gives these very
vectors of the glued kernel. Passing to determinant lines cancels the two stabilizing
factors in the prescribed order. Any sign from moving the finite-dimensional factors is the
same in both copies of the problem. This verifies both the common splicing assertion on $Z$
and local constancy of the coherence sign in a deformation. One may keep the operators
surjective after stabilization on each of several parameter neighborhoods. The orientation
equality is intrinsic to the determinant lines, and local constancy on those neighborhoods
suffices.

Concatenate strips around a closed walk. The projected domain on $H^s$ vanishes by
independence. Its boundary chain on each attaching family vanishes separately since the two
colors share no open edge. Thus the two boundary loops have zero winding on every circle
factor. For the polygon walks used below this can also be read directly on the ribbon. Add
the oriented sides of all polygons with a minus sign on a backward step. The sum on each
open edge is the jump of the total array, hence zero. In either argument the interval
factors in the restricted tori are contractible. Contract the loops relative to the
basepoint in the respective restricted tori and extend the boundary homotopy to the disk in
$Z$. With the whole boundary now constant the disk factors through a based sphere,
nullhomotopic by Lemma~\ref{lem:common}. This last homotopy takes place in $Z$ itself, so it is
common to both problems. Vanishing of the array alone would not justify this step in a
symmetric square. These homotopies can be taken constant on end collars by reparametrization
and smoothed relative to the ends and boundary conditions. Hence the original loop has ratio
one. Choosing paths from one generator per connected component gives the asserted signs.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Holomorphic strips for the split structure}\label{subsec:split}

Equip the stabilized surfaces with the complex structures
of Lemma~\ref{lem:common}. We call the induced complex structure
on each symmetric product the \emph{split structure}.
By \cite[Theorem~7.4]{J2}, a positive domain of Maslov index
one in a nice diagram is an empty embedded bigon or rectangle.
For the orientation comparison we describe the representative
of such a domain and its continuation to nearby data.

\begin{lemma}\label{lem:splitstrip}
Let $D$ be an empty embedded bigon or rectangle in $H^s$ or
$J^s$. For the split structure, $D$ has a unique holomorphic
strip up to translation. The strip is regular. If $D$ comes
from an arrow of $H$, the two strips agree in $Z$.
\end{lemma}
\begin{proof}
\emph{Existence.}
Keep the coordinates outside $D$ fixed. Uniformize a bigon to the upper half unit disk with
$\alpha$ on the diameter directed right. For a rectangle take a conformal rectangle of
half-sides $a,b$, centered at zero, with $\alpha$ horizontal. The charts are smooth up to
the sides and reflection at straight right angles gives nonzero corner derivatives. In the
holomorphic sum and product coordinates of the symmetric square use two opposite points.
Their sum vanishes, and their product fills the lens bounded by
$$
 b^2-t^2+2ibt\quad(-a\le t\le a),\qquad
 -a^2+u^2+2iau\quad(-b\le u\le b).
$$
The quotient map is $z\mapsto -z^2$. A conformal strip onto the lens therefore realizes the
rectangle once, including the branch point where sum and product are smooth coordinates. The
$\alpha$ boundary runs from the source diagonal to the target diagonal. Equal tangent
variations of opposite points contribute only to the sum, with real and imaginary boundary
conditions. Opposite variations contribute only to the product with the boundary tangent of
the lens. These statements about variations of the two separate roots are boundary
calculations, where the roots are distinct. In the interior we use the sum and product
coordinates themselves, which give a holomorphic frame also at the collision. No ordered
root is differentiated through the branch point.

\smallskip
\noindent\emph{Regularity.}
In the sum direction and at every
stationary point the boundary conditions are constant transverse real and imaginary axes in
a complex line. A decaying kernel section in any such factor is zero by successive Schwarz
reflections and boundedness. The remaining problem is a scalar bigon. At the two corners of
the lens a local branch of $\sqrt{-w}$, for the product coordinate $w$, straightens both
sides. Thus a conformal identification with the half-disk has nonvanishing corner
derivatives by reflection. The charts and their derivatives along the strip are used only on
the interior and up to the boundary from inside.

On $0\le\operatorname{Im}z\le1$ the translation vector of the half-disk solution is
$f(z)=\bd_s\tanh(\pi z/4)$, $s=\operatorname{Re}z$. It never vanishes and decays like
$\exp(-\pi|s|/2)$. Divide any decaying kernel section by $f$ in this model. The ratio is
real on both boundaries, so reflection makes it a holomorphic function of $\exp(\pi z)$ on
the punctured plane. Its growth has order strictly below one at both ends. Indeed, a bounded
numerator gives growth at most $O(|\xi|^{1/2})$ at infinity and $O(|\xi|^{-1/2})$ at zero
for $\xi=\exp(\pi z)$. The Laurent series is therefore constant and the boundary condition
makes the constant real. The kernel is the real translation line, and the domain index is
one by the Euler and corner formula. Thus the linearized operator is surjective.

\smallskip
\noindent\emph{Uniqueness.}
For any strip with domain $D$, the intersection number with
the divisor of configurations containing a given point outside
$D$ and off the attaching circles is zero. Positivity of
intersections implies that the strip misses each such divisor. The values of the moving roots of a holomorphic family of
configurations form an open set. In a local polynomial chart about a cluster, if $a$ is a
root at an interior parameter and is not a persistent root, evaluation at $a$ has an
isolated zero. The argument principle on a small parameter disk gives a zero also for every
sufficiently nearby value of $a$. Persistent roots can first be divided out with their
common multiplicities. This argument does not require holomorphic ordering of the roots.

Consequently a moving root at an interior parameter stays in the open polygon. Otherwise it
would reach exterior points off the curves. Persistent roots occur at both limits. All
stationary endpoint coordinates outside the polygon must persist, since the moving roots
cannot approach them. The moving boundary points stay on the designated sides. Each side is
the component of its attaching circle inside the closed polygon through the corresponding
corner, because its continuations past the two corners immediately leave the polygon. Extra
visits of the same label do not alter this conclusion.

For a bigon the single moving point gives a proper holomorphic map of degree one by
the domain multiplicity. For a rectangle use the sum and product coordinates above. The sum of
the two moving points has real boundary values on $\alpha$, imaginary ones on $\beta$, and
zero limits. Schwarz reflection gives a bounded entire function, hence the sum is zero. The
product coordinate is now a proper holomorphic map onto the lens. Its degree at a generic
interior value equals the multiplicity of either of the two distinct corresponding rectangle
points, namely one. Properness in both cases follows from the boundary values and the two
endpoint limits. A degree-one conformal map with ordered strip ends is unique up to
translation. This proves uniqueness including the rectangle branch point.

For an arrow of $H$ the moving coordinates lie in the common
part of the two surfaces, and the remaining coordinates agree
under the identification in Lemma~\ref{lem:common}. Hence
the two strips in $Z$ agree up to translation.
\end{proof}

\subsection{Uniqueness for nearby almost complex structures}\label{subsec:nearby}

On either diagram fix one test point in each region, a thin
collar of the surface boundary disjoint from the attaching
circles, and a neighborhood of the diagonal disjoint from
the attaching tori. We use nearly symmetric paths as in
\cite[Definition~3.1]{OS}, equal to the split structure near
the diagonal and near the divisors of configurations containing
a test point or a point of the collar. These conditions leave
a neighborhood of the attaching tori available for perturbations.

\begin{lemma}\label{lem:nearbystrip}
For all such paths sufficiently close to the split structure,
each empty embedded bigon or rectangle on either stabilized
diagram has a unique holomorphic representative up to translation.
It is the regular continuation of the strip of
Lemma~\ref{lem:splitstrip}.
\end{lemma}
\begin{proof}
Fix a polygon $D$ from $\bmx$ to $\bmy$ and a split
representative $u$. In an exponential chart at $u$ choose a
real linear functional given by integration against a smooth
compactly supported section and nonzero on $\bd_su$. Its
kernel defines a local slice for translation. By
Lemma~\ref{lem:splitstrip} the linearization on the slice is
an isomorphism. The implicit function theorem gives a unique
nearby solution in this slice for every sufficiently small
perturbation. We show that every solution with domain $D$
has a translate in this neighborhood.

\smallskip
\noindent\emph{Uniform bounds.}
Let $Y$ be the component of the symmetric product of the
interior of the stabilized surface containing $\bmx$ and
$\bmy$. Write $T_\alpha,T_\beta\subset Y$ for the attaching
tori. As in Lemma~\ref{lem:common}, we have
$\pi_2(Y)=0$, since every factor of positive degree has degree at least three. Also
$\pi_2(Y,T_\alpha)=\pi_2(Y,T_\beta)=0$. Indeed each torus injects on $\pi_1$. To detect a
nonzero winding vector, use independence of the attaching circles in surface homology for
that color, and choose an integral cohomology class pairing nontrivially with the resulting
cycle. Represent it by a circle-valued function and multiply its values over the symmetric
configuration. The restriction detects the winding. The relative assertion follows by exactness.

Two strips with the same ends are homotopic through Whitney
disks. Indeed, the difference of their domains is periodic
and hence vanishes. Contract both boundary loops as in Lemma~\ref{lem:pull} and use
$\pi_2(Y)=0$. By \cite[Corollary~7.2]{P} there is a smooth K\"ahler form for the split
structure agreeing with the product form up to a fixed normalization off a small diagonal
neighborhood disjoint from both tori. Thus both tori are Lagrangian and the symplectic area
of strips with given ends is fixed.

For each point of the collar, the intersection number with
its divisor vanishes by \cite[Definition~3.5]{J1}. Positivity
keeps the image of every strip in a common compact subset of
$Y$. On this subset all sufficiently close paths are uniformly
tamed by the chosen form. The Dirichlet integral on any
subregion of the strip is therefore bounded by a uniform
constant times the symplectic area on that subregion. In
particular, the total energy is uniformly bounded.

We use local elliptic compactness with a derivative bound for the Cauchy--Riemann equation,
also at a totally real boundary, as in the compactness argument of Frauenfelder and
Zehmisch~\cite{FZ}. The local estimates apply with smooth converging coefficients, including
dependence on the transverse strip variable. If there were no uniform derivative bound for nearby paths,
we could choose paths converging smoothly to the split structure
and corresponding strips with maximum derivative tending to
infinity. Rescale each strip at such a maximum by the norm of
the derivative there. Each strip tends to its fixed transverse
ends with derivative tending to zero, so a maximum exists. On compact sets one obtains a
nonconstant finite-energy split plane or half-plane with boundary on one torus, since the
rescaled strip widths go to infinity. Its image is in the same compact subset. On radii
tending to infinity, circle or semicircle image lengths tend to zero by Cauchy--Schwarz and
the finite energy integral in polar coordinates. Cap these short curves in small coordinate
balls, closing the semicircles by short paths on the torus in a flattened boundary chart.
The caps have area tending to zero by the local cone estimate. The absolute or relative
$\pi_2$ calculation forces the capped area to be zero. This contradicts positive area of a
nonconstant holomorphic map. Hence the derivative bound is uniform.

\smallskip
\noindent\emph{Convergence up to translation.}
Suppose there is a sequence of paths converging smoothly to
the split structure and strips with domain $D$ outside the
translation orbit of the local family. Translate each strip to its first exit from a small ball about the
source $\bmx$, chosen with no other intersection in its closure. Local elliptic compactness
gives a nonconstant split limit. It has finite energy. Its derivative tends to zero on the
two ends, since otherwise translations out an end would limit to a zero-energy strip with
nonzero derivative. Shrinking diameters of transverse slices and discreteness of the
intersections give limits $\bmx$ and some $\mathbf w$.

The domain $D_0$ of this limit satisfies $0\le D_0\le D$. Indeed, count its intersections
with each test divisor in a compact substrip. They persist with total multiplicity on nearby
strips, and all other intersections there or farther out have nonnegative multiplicity. No
limit strip is contained in a test divisor since its ends avoid it. A nonconstant strip has
nonzero domain by the moving-root argument. If $\mathbf w=\bmx$, independence
would make $D_0$ zero.
Otherwise the index of $D_0$ is at least one, since Euler measures are nonnegative and a
changed corner has positive point measure. If $\mathbf w\ne \bmy$, the remainder $D-D_0$ also has
positive index by the same formula. It is represented topologically by reversing the first
strip and appending a strip of class $D$. This contradicts additivity. Therefore
$\mathbf w=\bmy$, and
$D_0=D$ by independence.

By Lemma~\ref{lem:splitstrip} the limit is a translate of $u$.
It accounts for the entire area by uniqueness of the topological class. In particular
the Dirichlet integrals on the tails tend uniformly to zero as the cutoff increases, after
discarding finitely many sequence terms for each cutoff. The derivative bound and local
compactness then make derivatives uniformly small on slightly shorter tails. On each such
tail the slices lie near the prescribed intersection, by transversality, continuity and
their limits. More precisely the distance of any point of a slice to that intersection is
bounded by a constant times the slice length, by the transverse angle of the two tori.
Integrating this estimate gives convergence in the unweighted $W^{1,p}$ strip charts for
$p>2$. Indeed the tail $p$th power integrals of derivatives are bounded by the squared
integral times a uniform derivative bound to power $p-2$, and the displacement integrals
obey the same estimate by the slice inequality. On compact substrips convergence is smooth.

Thus, after translation, the strips converge in the Fredholm
chart to the unique split representative. Transversality of
the ends permits the unweighted spaces used above. A further
small translation puts each strip in the chosen slice, where
the solution is unique. This contradiction proves the assertion
for $D$. There are finitely many polygons on the two diagrams,
so we can choose the neighborhoods of the split structures
simultaneously.
\end{proof}

\subsection{Comparison of signed counts}\label{subsec:counts}

\begin{lemma}\label{lem:sign}
After changing the signs of the generators of $H^s$, the
coefficient of $\bmy$ in the differential of $\bmx$ agrees
with that of $\bmy F$ in the differential of $\bmx F$ on $J^s$
for every arrow $\bmx\to\bmy$ of $H$. The complex on $H^s$
computes $\SFH(M,\gamma;\bbz)$ with the original relative gradings.
\end{lemma}
\begin{proof}
Choose generic nearly symmetric paths separately on $H^s$ and
$J^s$, sufficiently close to the split structures, and join
each path to its split structure by a small deformation.
By Lemma~\ref{lem:nearbystrip} each arrow of $H$ contributes
one unparametrized strip on either side throughout the
deformation. At the split structures these two strips agree
in $Z$, with the same positive translation vector.

Transport the coherent orientations back to the split
structures. For a fixed strip class the determinant line
bundle over the product of its mapping space with the
parameter interval has a unique orientation extending the
chosen orientation at the generic end. The
linearizations vary continuously, with transverse asymptotic problems remaining invertible
at infinity. In a local finite-dimensional reduction the same obstruction spaces still give
surjectivity for nearby parameters. The augmented inverse construction in Lemma~\ref{lem:pull}
verifies continuity for each pair of classes using fixed representatives constant near the
ends. One such pair suffices to check coherence for those classes since the orientations are
continuous on the respective mapping components. Thus the coherence equality persists as an
equality of orientations. Equivalently one may use the line over the space of maps in
\cite[Proposition~3.10]{OS}. On a persisting regular solution the oriented kernel is the
determinant line. The translation vector varies continuously and never vanishes. Its sign
against the transported orientation is constant, so passing to the unparametrized point
gives the sign at the split datum.

By Lemma~\ref{lem:pull}, the two orientations on $Z$ differ by
signs at the generators. Since the translation vector is common
to the two problems, the same signs compare the coefficients
of the differentials. Lemma~\ref{lem:common} identifies the
states and relative gradings on $H^s$ with those on $H$.
Invariance under stabilization \cite[Theorem~7.5]{J1} gives
the homology assertion.
\end{proof}

\section{The instanton differential and the spectral sequence}\label{sec:assembly}

Suppose first that $H$ admits a generator. Use the enlargements
$H\to P\to J$ of Section~\ref{sec:enlarge}, with the
number of parallel copies chosen as in Section~\ref{sec:cancel}.
On a ribbon component without filled faces take $J=H$
and the empty auxiliary matching. A component without
attaching circles contributes one generator. Write
$\iota(\bmx)=\bmx F$ for the inclusion given by the fixed
matching of the new circles.

\subsection{Restriction of the coefficients}

Use the orientations and the stabilized diagrams of
Section~\ref{sec:ordinary}. Denote the signed sutured Floer
coefficients on $H^s$ and $J^s$ by $c$ and $b$, respectively.
The exterior stabilizations identify their polygon graphs
with $G_H$ and $G_J$. By \cite[Theorem~7.4]{J2} and
Lemma~\ref{lem:nearbystrip} each actual arrow has coefficient
$1$ or $-1$, and all other entries vanish. In particular
$b$ has opposite path products on every exhaustive square
of $G_J$, since the signed differential squares to zero.
By Lemma~\ref{lem:sign} there is a function
$r\colon\states(H)\to\{\pm1\}$ such that
\begin{equation}\label{eq:ordinary}
 \frac{b(\bmx F,\bmy F)}{c(\bmx,\bmy)}
      =\frac{r(\bmy)}{r(\bmx)}
\end{equation}
on all arrows of $H$.

\begin{lemma}\label{lem:directcomparison}
Let $a$ be a system of nonzero complex coefficients on
the actual arrows of $J$. Suppose that its path products
are opposite on the squares in Proposition~\ref{prop:flat}
and on the squares interchanging moves on different
ribbon components. Then there is a function
$u\colon\states(H)\to\bbC^\times$ such that
\begin{equation}\label{eq:directratio}
 \frac{a(\bmx F,\bmy F)}{b(\bmx F,\bmy F)}
       =\frac{u(\bmy)}{u(\bmx)}
\end{equation}
for every arrow $\bmx\to\bmy$ of $H$. When $a$ takes
values in $\{\pm1\}$, so can $u$.
\end{lemma}
\begin{proof}
For a connected ribbon with a filled face this is
Proposition~\ref{prop:flat} applied to $a$ and $b$.
The assertion is vacuous on a ribbon without filled faces.

In general, the generators form a product over the ribbon
components, and an arrow changes just one factor. Fix
the states in all but one factor at their chosen lifts.
The preceding argument shows that the ratio $a/b$ has
product one around the lift of every closed walk in
this factor. A square interchanging moves in two factors
is exhaustive, since a path of length two with the given
ends has to make one move in each factor. Thus the ratios
have equal products in either order. Inverting the edge
ratios gives the same identity for walks using either
direction of either move.

In a closed walk of $G_H$, interchange successive moves
in different factors until the moves in each factor
are consecutive. Each resulting segment is closed in
its factor. Hence the product of the ratios on the
lifted walk is one. Taking products from a root in each
component of $G_H$ gives \eqref{eq:directratio} and
preserves the subgroup of signs.
\end{proof}

\subsection{The two differentials}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $H$ has no generators, $H_2(M;\bbz)=0$ still
implies admissibility, so $\SHI(M,\gamma)=0$ by
\cite[Theorem~1.1]{BLY}. The zero complex gives the
result. Suppose now that $H$ admits a generator.

On each ribbon component with a filled face take the two
differentials $d_J$ and $d_{U,F}$ of
Proposition~\ref{prop:recovery} from the same mixed cube.
The first is defined on the enlarged diagram. The second
acts on the lines $\bmx F$ and hence on the generators
of the original diagram. On a component without filled
faces take both differentials to be zero, using
Lemma~\ref{lem:drilled} for the instanton group.

Order the components and tensor the complexes, writing
$d_J$ for the total differential on the enlarged diagram
and $\bd_I$ for the one on the original generators.
Use the intersection parity on each enlarged diagram
and its restriction under $\iota$ on the original states.
Thus a term in factor $i$ acquires the sign
$(-1)^{\sum_{j<i}p_j}$, where $p_j$ is the parity of the
source in factor $j$. Both differentials change this
parity by one in the moving factor by
Lemma~\ref{lem:retention} and
Proposition~\ref{prop:recovery}(i). In particular the
tensor signs agree on corresponding entries, and terms
on distinct components cancel in pairs in the square
of each total differential.

The relative $\Spin$ relation on $H$ is the product of
the relations on the ribbons. Indeed a domain is zero
on the exterior regions, so it restricts to the ribbons,
and conversely the restricted domains extend by zero.
Both Euler measure and the corner contributions add.
By Proposition~\ref{prop:recovery}(ii), $\bd_I$ therefore
preserves the relative $\Spin$ structures and lowers the
Maslov grading by positive odd integers.
By Proposition~\ref{prop:recovery}(iii), the product
cuts and disjoint union formula of
Section~\ref{sec:enlarge}, and the K\"unneth formula
over $\bbC$, we have
$$
 \dim_{\bbC} H_*(\SFC(H;\bbC),\bd_I)
       =\dim_{\bbC}\SHI(M,\gamma).
$$
This gives the asserted vector space isomorphism.

It remains to compare the coefficients. On every actual
arrow $\mathbf v\to\mathbf w$ of $J$ put
$$
 a(\mathbf v,\mathbf w)=[\mathbf w]d_J^{(1)}\mathbf v .
$$
By Proposition~\ref{prop:polygon} the support of
$d_J^{(1)}$ is precisely $G_J$. Since $d_J$ strictly
lowers the Maslov grading, the part of $d_J^2$ lowering
it by two is $(d_J^{(1)})^2$. Hence $a$ has opposite
path products on every exhaustive square. In particular
this holds on the disk and pairing squares of
Lemmas~\ref{lem:bru} and~\ref{lem:pair}.

For each arrow $\bmx\to\bmy$ of $H$ the lifted polygon
has the same Maslov index by Lemma~\ref{lem:choices}.
Proposition~\ref{prop:recovery}(i) identifies its
coefficient with the corresponding entry of $\bd_I^{(1)}$.
Applying Lemma~\ref{lem:directcomparison} to $a$ and using
\eqref{eq:ordinary}, we obtain
\begin{align*}
 \frac{[\bmy]\bd_I^{(1)}\bmx}{[\bmy]\bd_{\SFC}\bmx}
 &=\frac{a(\bmx F,\bmy F)}{b(\bmx F,\bmy F)}
   \frac{b(\bmx F,\bmy F)}{c(\bmx,\bmy)}\\
 &=\frac{u(\bmy)r(\bmy)}{u(\bmx)r(\bmx)} .
\end{align*}
Both differentials in this ratio vanish off the arrows
of $H$ by Proposition~\ref{prop:recovery}(ii) and the
ordinary polygon count. Consequently the diagonal map
$$
                   D\bmx=u(\bmx)r(\bmx)\,\bmx
$$
satisfies \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ss}]
Choose a compatible nice diagram $H$ by
\cite[Proposition~2.14]{J1} and
\cite[Definition~6.1 and Theorem~6.4]{J2}, taking the
subsurface in the latter construction to be empty.
Choose an integral Maslov grading $m$ in each relative $\Spin$
structure. Let $\calf_p$ be the subspace of $\SFC(H;\bbC)$
generated by the $\bmx$ with $m(\bmx)\le p$. Use $m$ modulo
two as the chain grading. Every term of $\bd_I$ is odd.
Equivalently we may repeat the two parity groups alternately
in a $\bbz$-graded complex with this same bounded filtration.
Since $\bd_I$ strictly decreases the filtration, $d_0=0$ and
$d_1=\bd_I^{(1)}$.
By Theorem~\ref{thm:main}, we have
$$
 E^2=H_*(\SFC(H;\bbC),\bd_I^{(1)})
      \cong\SFH(M,\gamma;\bbC).
$$
The isomorphism preserves the relative gradings since $D$ is
diagonal. The filtration is bounded, so the spectral sequence
converges to the associated graded of the total homology. Using
the isomorphism with $\SHI(M,\gamma)$, we obtain
$$
 \dim_{\bbC}\SHI(M,\gamma)=\dim_{\bbC}E^\infty
     \le\dim_{\bbC}E^2=\dim_{\bbC}\SFH(M,\gamma;\bbC).
$$
\end{proof}

\section{Intervals in a punctured grid}\label{sec:gridinterval}

We now consider knots in $S^3$. We use a second enlargement,
entirely on a torus, and compare the full differentials.
From now on $H$ denotes a toroidal grid diagram of size
$n\ge3$ for a knot $K$, punctured in all its marked cells.
The letters $P,J$ will denote the two new grids. We specify
their relation to the construction of
Section~\ref{sec:enlarge} below.

A line is an attaching circle, a gap is the open annulus
between consecutive parallel lines, and a cell is the
intersection of two gaps of different colors. We allow
more general sets of punctures, one in each indicated
cell. Require a puncture in every gap and require the
bipartite graph of horizontal and vertical gaps with
edges the punctured cells to be connected. For $H$ the
graph is the cycle tracing the knot.

A state uses each line once. We take southwest and
northeast to be the inputs of a positive rectangle.
For a domain from $x$ to $y$ the corner vector is $y-x$
and the coefficients vanish in the punctured cells.
The kernel of the corner map on the unpunctured torus
consists of the arrays $u_i+v_j$ in cell $(i,j)$, by
taking mixed differences. Such an array vanishing at the
punctures is zero by connectedness. This works over
any abelian group. Write $D(x,y)$ for the unique
domain when it exists. Set $x\preceq y$ if $D(x,y)\ge0$,
so that the order points along the differential. This
defines a poset $\ord(H)$ and likewise for the other
grids. A component means a component of the undirected
comparability graph. Signed domains between any two
states of a component exist by addition along paths.

The extension in \cite[Theorem~5.3 and Remark~5.4]{BLSY}
allows domains through all but one of the $X$ markings
and imposes a curved differential equation. Here the
ambient differential squares to zero and its domains
avoid the punctures of the enlarged grid. The issue
is to realize the required homology on a specified
principal submatrix. We do not extend a prescribed
differential on $H$.

\subsection{Intervals of the grid order}

\begin{lemma}\label{lem:sphere}
For the punctured grids above the covers are the empty
rectangles avoiding the punctures. The length of an interval
is the Maslov index of its domain. For endpoints at distance
$k>0$ the order complex of the open interval has the
reduced homology of $S^{k-2}$. Saturated
chains with fixed ends are connected by changes across
diamonds.
\end{lemma}
\begin{proof}
We explain the use of Sarkar's proof of shellability
\cite[Lemmas~3.5, 4.2, 4.3 and Theorem~4.1]{S}. The
markings in that theorem are the two permutations of a
knot grid. We only need its interval argument.
Every nonnegative domain factors into empty rectangles by
\cite[Lemma~3.5]{S}, applied to the underlying torus
before imposing any marking conditions. Every factor and every partial sum
avoids the zero cells of the original domain. Additivity
of the index and index one for an empty rectangle give
the grading. Two consecutive rectangles cannot give a
boundary annulus since every gap contains a puncture.

Read chains from the output back to the input, using
the labels of \cite[Section~4]{S}. Cut at a vertical
line $\ell$ off the grid lines. First come the rectangles
meeting $\ell$, ordered by distance of their left side
to $\ell$ measured to the left, then the others ordered
by distance to the right. Break ties by increasing width.
At a fixed output the left side and width determine
the rectangle, since its northwest and southeast
corners belong to the output.

Here are details checking the two-step rule of
\cite[Lemma~4.2]{S} with arbitrary punctures.
Each rectangle interchanges two rows of the permutation.
Two successive transpositions are distinct, since a
nonzero positive periodic domain is impossible.
Their product moves $r=3$ or $4$ rows and the same
number of columns. Any other factorization into two
transpositions must use just these lines. Delete all
other lines. No deleted state point can lie in either
rectangle, by emptiness and the fixed assignment on
its row and column. The two domains are constant
across deleted lines, and their sum still misses
a cell in every remaining gap. Conversely any other
decomposition of this reduced sum lifts, since the
lifted rectangles lie under the original sum and
therefore avoid the punctures and all deleted points.
The cut is carried to the gap containing it, and the
relative order of labels is unchanged.

For precision we record the short finite check on the
reduced grids. Index lines and the gaps immediately
following them by $\bbz/r$. For each permutation $x$
and each ordered pair of distinct rows $i,k$ form
$$
        A=[i,k)\times[x(i),x(k))
$$
in cyclic order. Keep it if no row strictly between
$i,k$ has its value strictly between $x(i),x(k)$.
Interchange the values to get $y$. Repeat at $y$ to
get $B$ and $z$. Keep $z$ only when $z(j)\ne x(j)$
for every $j$, and discard sums containing a whole
row or column of cells. Group the remaining pairs
by $(x,z,{\bf1}_A+{\bf1}_B)$. To reproduce the label
check for a column interval $I=[a,b)$ and cut in gap
$g$ use
$$
 L_g(I)=
 \begin{cases}
 (0,1+[g-a]_r,[b-a]_r)&g\in I,\\
 (1,[a-g]_r,[b-a]_r)&g\notin I,
 \end{cases}
$$
Here $[u]_r$ is the least nonnegative residue of $u$.
Use the column intervals of $B,A$ to form the word
$(L_g(B),L_g(A))$ in this order. The two ordered-pair
loops give
$$
\begin{array}{c|r|r|r|r}
 r &\text{pairs}&\text{groups}&
 \text{diamonds}&\text{successful cuts}\\ \hline
 3&72&36&36&108\\
 4&208&104&104&416
\end{array}
$$
Here a diamond is a group of size two with distinct
intermediate states. A cut is successful for a diamond
if the lexicographically first word is increasing and
the other decreasing. The last column counts these
pairs of a diamond and a cut. It equals $r$ times
the number of groups in both rows. For $r=3$ one
also checks in the same loop that $A$ and $B$ meet
in an interval, by listing the common edges and
vertices of their closures. This proves
thinness and shows that a descent is replaced across
a diamond by a lexicographically earlier word.
In particular the lexicographically first chain
is increasing.

For clarity, uniqueness of the increasing chain can also
be seen by retaining a witness for its first label.
For remaining domain $D$ and current output $z$, if
$D$ misses $\ell$ the first left side must be the
leftmost boundary of the support in the cut diagram.
Otherwise consider the points of $z$ with positive
multiplicity immediately below the whole segment from
the point to $\ell$ going right. A first rectangle
crossing $\ell$ must start at such a northwest corner.
Take the nearest such point to $\ell$ from the left.
A crossing rectangle starting farther left leaves this
witness in place. Indeed its horizontal interior contains
the witness column, so its vertical interior misses the
witness point by emptiness, and the two horizontal sides
already use other points of $z$. The segment immediately
below the witness thus survives. The same argument
applies at every subsequent crossing rectangle with
left side at least that far away. These are the only
crossing rectangles still allowed in an increasing
chain. Noncrossing rectangles cannot exhaust the cell
meeting $\ell$ just below the witness. This proves
that the nearest left side must come first.

With the left side fixed, let $R_0$ be the narrowest
available first rectangle of that type. If one starts
with a wider $R_1$, the two have the same northwest
corner and $R_1$ is strictly shorter vertically by
emptiness. The portion of $R_0$ below $R_1$ remains
an available rectangle of the original width at the
new output. It has the new southwest corner of $R_1$
as its northwest corner. Thus the narrower choice
persists if one keeps using that left side with
larger widths. The same left side is still forced
in any increasing continuation, by the preceding
witness argument or the leftmost boundary. This is
impossible in a finite chain. Induction proves uniqueness.
All the tests here concern subdomains of $D$, so no
choice of an auxiliary permutation of zero cells is needed.

For completeness, order the maximal chains
lexicographically. If a chain comes after another,
look between the first divergence and the next
common vertex. The later subchain cannot be
increasing, since the increasing chain there is
lexicographically first. Replacing a descent by the
other side of its diamond gives an earlier chain
differing in a single vertex and containing the
intersection of the two chains. This is the shelling
criterion on the proper part. It also proves connectivity
by diamond moves.

For length $k\ge3$ this shelling gives zero reduced
homology below dimension $k-2$, by attaching each
simplex along a nonempty union of facets of its
boundary. Thinness and connectivity give at most
one independent top cycle, since its coefficient on
one facet determines the others. To see existence,
orient each chain in order and weight it by the
product of rectangle signs of
\cite[Theorem~15.1.5]{OSS} on the underlying grid.
The two products at each deleted internal vertex
are opposite by the rectangle cancellation rule.
Indeed in the four-line case the eight corners
are distinct, and in the three-line case the
rectangles meet in an interval. Thus these weights
give a nonzero cycle. Lengths one and two give
the empty complex and two points, respectively.
\end{proof}

\subsection{A comparison of differential graded algebras}

In this subsection and the next, $P$ denotes an abstract
finite poset with the interval properties of
Lemma~\ref{lem:sphere}. Write matrices in traversal order,
with source indexing the row. In the incidence algebra
$\inc(P)$ the coefficient of $uv$ from $x$ to $y$ is
$\sum_{x\preceq z\preceq y}u(x,z)v(z,y)$. Its grading
is interval length. Fix $d$ with $d^2=0$ whose nonzero
entries are exactly the covers. Use differential
$\partial u=du-(-1)^{|u|}ud$. Let $\coef(P)$ be normalized
simplicial cochains of the nerve, with the usual coboundary
$\delta$ and Alexander--Whitney product.

\begin{lemma}\label{lem:dga}
There is a surjective quasi-isomorphism
$\Phi\colon\coef(P)\to\inc(P)$ of differential graded
algebras. It commutes with restriction to convex subposets.
\end{lemma}
\begin{proof}
On a degree $k$ cochain use
$$
 \Phi(c)(x,y)=
 \sum_{x=x_0\lessdot\cdots\lessdot x_k=y}
 c(x_0,\ldots,x_k)\prod_{j=1}^k d(x_{j-1},x_j).
$$
Cutting a saturated chain gives multiplicativity. In
$\Phi(\delta c)$ the internal deletions cancel in pairs
by $d^2=0$ and the two end deletions give $\partial\Phi(c)$.

Filter both complexes decreasingly by the distance between
endpoints, using cochains vanishing on all shorter intervals.
For fixed endpoints at distance $k>0$ the associated
graded source is the augmented cochain complex of the open
interval shifted up by two degrees, with the internal
deletion signs. Its only cohomology is one line in degree
$k$. The target is one line in that degree. Evaluation on
a cochain supported on a single saturated chain is nonzero
and the map kills coboundaries. In distance zero the map
is the identity. The finite filtration proves the quasi-isomorphism.
Moreover, the cochain supported on a single saturated
chain maps to a nonzero multiple of the matrix unit
on its endpoints. This proves surjectivity in each
degree. Convexity keeps all intermediate vertices.
\end{proof}

\subsection{Restriction of higher terms}

\begin{prop}\label{prop:kill}
Let $Q\subset P$ be convex. Suppose its inclusion is
connected to a constant by order maps $Q\to P$ such that
at each step either $f(x)\preceq f'(x)$ for all $x$ or
the reverse inequality holds for all $x$.
Suppose that the vertices carry a parity changing on
every cover. If
$$
            D=d+\sum_{j\ge2}m_j,\qquad D^2=0
$$
in $\inc(P)$, where $m_j$ has length $j$, then $D|_Q$
is conjugate to $d|_Q$ by a unipotent element of
$\inc(Q)$. When all the drops are odd the conjugating
element may be taken even.
\end{prop}
\begin{proof}
If all drops are odd use the two algebras of
Lemma~\ref{lem:dga} as they stand, with total degree
taken modulo two. We explain first how to use the same
argument for arbitrary drops. This will allow us to use
only the support assertion about the instanton matrix
on the auxiliary grid.

Let $T$ be the diagonal matrix of the vertex signs
$(-1)^{p(x)}$. For a matrix $u$ of length $j$ we have
$Tu=(-1)^juT$. To each of the two algebras adjoin
$\epsilon$ of odd parity, length zero and differential
zero, with $\epsilon^2=1$ and
$\epsilon u=(-1)^ju\epsilon$ for an element of degree
$j$ in the original algebra. On cochains the length
here means cochain degree. These rules give differential
algebras with the total parity. For instance
$\partial(u\epsilon)=\partial(u)\epsilon$. The map
$\Phi$ extends by the identity on $\epsilon$ and is
still a surjective quasi-isomorphism, since as complexes
we have two copies of the original map.

In the matrix algebra, substitution $\epsilon\mapsto T$
is multiplicative. In each length it is injective on
each fixed total parity, since the exponent of $\epsilon$
is then prescribed modulo two. Lift $m_j$ to
$m_j T^{j-1}\epsilon^{j-1}$. This gives an odd lift
$d+m$ of $D$ whose square is zero, by injectivity on
even elements. This uses only the algebra homomorphism.
The graded commutator with $d$ on the extended algebra
agrees with $\partial$ on the original algebra and
vanishes on $\epsilon$ since $d\epsilon+\epsilon d=0$.
It is therefore the extended differential. Hence
\begin{equation}\label{eq:gridmc}
                  \partial m+m^2=0 .
\end{equation}
In the odd-drop case simply use $m=D-d$.

We lift $m$ to an odd cochain $c$ starting in length
two with $\Phi(c)=m$ and $\delta c+c^2=0$.
Indeed the kernel of $\Phi$ is acyclic by
Lemma~\ref{lem:dga}. Suppose we have lifted through
length $j-1$ and the equation holds through length $j$.
Start at $j=2$. Choose an arbitrary odd lift of the
length $j$ term. For the resulting sum $a$ put $R=\delta a+a^2$.
Its first possible term $R_{j+1}$ is in the kernel
by \eqref{eq:gridmc}. It is closed, since
$\delta R=Ra-aR$ has no term in length $j+2$.
The choice of lift in length $j$ affects this error
only by its coboundary, as all products involving
that lift have length at least $j+2$. Subtract a primitive in the kernel from
the chosen lift. We can use the odd part of the
primitive. This proves the induction, which terminates
by the dimension of the nerve.

For the pullback $a$ of $c$ by any of the order maps
consider the equation for an even cochain $g$
\begin{equation}\label{eq:gauge}
          \delta g+a g=0,\qquad g=1+g_1+g_2+\cdots ,
\end{equation}
where subscripts denote cochain degrees. Normalized
cochains pull back multiplicatively, with value zero
on degenerate simplices in positive degree. A pointwise
comparison defines an order map $Q\times\{0<1\}\to P$,
after ordering the two maps. On this cylinder pull
back $c$ and extend a solution from either end.
Having solved the equation through degree $j$, extend
$g_j$ arbitrarily from the prescribed end, starting
with $j=1$. The new error in degree $j+1$ is relative
to that end. It is closed since $(\delta+a)^2=0$
and $a$ starts in degree two. The relative cohomology
vanishes, as either end is a deformation retract of
the nerve. Subtracting an even relative primitive
solves the equation through degree $j+1$. This
procedure also terminates. Restrict to the other end.

The constant map pulls $c$ back to zero, so one can
start with $g=1$ there. The comparisons give a solution
for $a=c|_Q$. Restriction to $Q$ is multiplicative
on incidence matrices by convexity. Applying $\Phi$
on $Q$ gives
$$
            (d|_Q+m|_Q)\Phi(g)=\Phi(g)d|_Q .
$$
If necessary substitute $\epsilon=T|_Q$. The resulting
matrix has identity diagonal and is invertible by
nilpotence of the strictly triangular ideal. In the
odd-drop case only even cochain degrees occur in $g$.
\end{proof}

\begin{cor}\label{cor:sign}
Under the same hypothesis the restrictions to $Q$ of
two square-zero systems nonzero precisely on the covers
are diagonally equivalent.
\end{cor}
\begin{proof}
The ratios have equal products around the two sides
of every diamond by the two square-zero equations.
They extend by multiplication to
all comparable pairs, independently of the saturated
chain by Lemma~\ref{lem:sphere}. This gives a
multiplicative one-cocycle on the nerve. Its pullback
along a constant map is trivial. Each pointwise
comparison gives a homotopy of nerves, so the
restriction is a coboundary.
\end{proof}

\section{Parallel copies of a punctured grid}\label{sec:fold}

\subsection{Parallel copies on the torus}

Our aim is an order embedding of the old states
whose image is convex and whose restriction to
each component admits the comparisons of
Proposition~\ref{prop:kill}. A comparison is allowed
to leave the image and need not preserve length.
We use two steps $H\to P\to J$. All three diagrams lie on
the same torus. In particular the first step is different
from the ribbon construction of Section~\ref{sec:enlarge}.
Here $U$ will always mean the fine cells in the
original unpunctured cells. A selection will consist
of one diagonal on each of the exterior tiles
constructed in Section~\ref{sec:bound}.

In one step replace each line by a bundle, retaining the
original line in the middle, and placing new lines on
both sides. A stack is the list of new lines on one side,
ordered from the center outward. The middle gap of an
old gap is the part between its two extreme bounding
copies. Put a puncture in the middle by middle part of
each old punctured cell. For each horizontal stack choose
a punctured cell in the old gap on its side. In every
narrow gap of the stack, including the gap next to the
center, puncture just the cell in the middle vertical
gap of that choice. Call that transverse position the
cut of the stack. Do the same with the colors reversed.
The prescriptions are disjoint. All new punctures lie
in previously punctured cells. In the graph of gaps
this adds leaves to the old graph. In particular all
these grids have unique domains.

An integral domain array, possibly signed, whose
corners are confined to old
crossings is a subdivision. Indeed its jump across
each added line is constant by the corner equation,
and is zero at the cut, where both adjacent coefficients
vanish. For the outermost line one of these two
cells is the middle part of the chosen punctured
cell. The middle
punctures force the descended array to vanish on the
old punctured cells. The converse follows by subdivision.

Let $U$ be the fine cells in the unpunctured cells of
$H$. If $F$ matches all new lines of the two colors
at points strictly inside punctured cells of $H$,
then $x\mapsto xF$ is an order embedding by descent,
also after two steps. Its image is convex. In fact
any intermediate positive subdomain vanishes outside
$U$, so all points of $F$ persist, using up every
new line. In particular the intermediate state is $zF$
for an old permutation $z$. Signed descent on the
two subdomains now puts $z$ between the original
endpoints. The index is unchanged since the Euler
measure is zero, the old sector averages are unchanged
and the new points have zero sector averages.
For an arbitrary fixed matching of the new rows to
the new columns, subdivision still gives an order map.
Indeed the added points cancel in every corner difference,
even if they have positive point measures. We will use this
weaker observation for the second step alone.

\subsection{An operation on a family of states}

Work on a component $X$ of $\ord(H)$. Given an order
map $x\mapsto w_x$ to $\ord(P)$, use integer arrays $h_x$
with
$$
                     h_x-h_y=D(w_x,w_y).
$$
For example take domains to a common reference member.
The arrays vanish at all punctures. When a state moves
forward subtract the domain from its array, and when it
moves backward add it. The criterion for the new family
to be an order map is $h_x\ge h_y$ whenever $x\preceq y$
in $X$.

Fix a central horizontal line. Denote its immediate north
and south gaps by $N,S$. We choose \emph{distinct}
cuts $p_N,p_S$ in the respective stacks. This is possible
because each original gap has two punctures. Represent
a cut by a point in the corresponding transverse gap.
Write $c_x$ for the column occupied on the central row,
and put
$$
           a_x=h_{x,S}(p_N),\qquad b_x=h_{x,N}(p_S).
$$
For $u$ in a gap let $I_c^p(u)$ be one if the rightward
arc from $p$ to $u$ of length less than one turn passes
the column $c$, and zero otherwise. For $D=h_x-h_y$
the corner equation along the central row reads
\begin{equation}\label{eq:jump}
 D_N(u)-D_S(u)=-(a_x-a_y)+I_{c_x}^{p_N}(u)-I_{c_y}^{p_N}(u).
\end{equation}
Indeed the jumps change by $+1$ at the input and $-1$
at the output, and $D_N(p_N)=0$. Evaluating at $p_S$
gives a common integer $K$ such that
\begin{equation}\label{eq:twoheights}
              a_x+b_x=K+I_{c_x}^{p_N}(p_S).
\end{equation}

\begin{figure}[!ht]
\centering
\includegraphics{figures/northern-exchange.pdf}
\caption{The northern exchange from solid to hollow points.
Crosses mark punctures. Here $c_x<p_S<q$ in the order cut at $p_N$,
so subtracting the shaded rectangle lowers $b_x$ by one
and leaves $a_x$ fixed.}\label{fig:northern-exchange}
\end{figure}

\begin{lemma}\label{lem:row}
Suppose each time a new northern row is required we can
bring to the position immediately north of the center
a row with fixed column $q$ later than every current
$c_x$ in the order starting at $p_N$. Suppose the same
holds in the south with cut $p_S$, that each new partner is beyond the
opposite cut in its own cut order, and that bringing
a row into position keeps the family ordered by a
zigzag and leaves $h_N,h_S$ unchanged. Then there
is a zigzag of order maps making the central row
constant, using at most $1+\max a_x-\min a_x$
northern rows and $\max a_x-\min a_x$ southern rows.
\end{lemma}
\begin{proof}
Let $m=\min a_x$. In just the states with $a_x=m$
exchange $c_x$ with $q$ on the northern row.
This goes forward through the single gap $N$ and
subtracts $I_{c_x}^{p_N}-I_q^{p_N}$ there. The
rectangle avoids the cut (Figure~\ref{fig:northern-exchange}).
For $x\preceq y$ both
changed, \eqref{eq:jump} gives $D'_N=D_S$.
If only $y$ changed the difference increased.
Only $x$ cannot have changed since $a_x\ge a_y$.
Thus the new family is ordered and pointwise above
the previous one. If all the $a_x$ were equal, we
are done.

By assumption $q$ comes after $p_S$ in the order
from $p_N$. The $a_x$ did
not change. The new $b_x$ equal $K-m$ on the
changed states and are at most $K-m$ elsewhere
by \eqref{eq:twoheights}. Here $K$ is unchanged,
as the change in $b_x$ is the change in the
indicator. Exchange the central point with the
southern row in all states at this maximum of $b_x$,
using a common column $q'$ just before $p_S$ in
the order cut there. This goes backward through $S$
and adds $I_{c_x}^{p_S}-I_{q'}^{p_S}$ there.
For both endpoints changed $D'_S=D_N$, by the
jump formula based at $p_S$. Changing only $x$
helps the inequality and changing only $y$ is
impossible. This step is pointwise downward.
The new indicator in \eqref{eq:twoheights} is one
on the changed states, and $K$ is unchanged by the
same calculation. Thus their $a_x$ are $m+1$.
All other $a_x$ were already at least $m+1$.
The minimum has gone up by one without increasing
the maximum. Repetition and the last northern
exchange prove the assertion.
\end{proof}

\subsection{Simultaneous placement of the new lines}

We specify the matching $F_0$ for $H\to P$ and start
with $w_x=xF_0$. Give each original row two cuts
as above, and each original column two distinct cuts
by transposition. In the inner part of each stack
reserve a list of rows or columns for Lemma~\ref{lem:row}.
The lengths can be chosen before inserting any lines.
Indeed the initial range in the lemma is the range
of old domains to a reference state evaluated on the
old cell just south of the line at $p_N$. Take maxima
over the finitely many components. The transposed
ranges are the corresponding original evaluations
with the axes exchanged. Horizontal operations affect
only narrow horizontal gaps, leaving all middle
horizontal gaps unchanged. Hence they do not affect
the evaluations for the vertical operations. Different
central lines of the same color use disjoint stacks.

Match each reserved horizontal row to a distinct
new column just before its cut. More precisely, in
the old vertical gap containing the cut, use the
stack to the right of its left boundary, beyond
all its reserved columns. In order of increasing
distance of the reserved row from the center put
its partner successively closer to the middle gap.
Do likewise for each reserved column with the axes
exchanged, using extra rows beyond all reserved
rows. When several lists have the same partner stack,
place their partners in successive disjoint blocks.
Each pair occupies the interior of the chosen
old punctured cell. The two prescriptions use disjoint
lines. In particular a reserved line is never a
partner for an opposite reserved line. Additional pairs of lines placed in old punctured
quadrants may be added outside all these lists so
that no line used so far is outermost in its stack.
For example add a pair in every punctured quadrant.
This constructs $F_0$ and sets the sizes of all the
stacks. Each addition uses one line of each color.

To bring a fresh northern row inward pass it across
the previously used rows of that stack, one at a time,
in every state. Its column is later in the cut order
than every value on those rows or the center. Such a
value is an original column, an earlier partner at
that cut, or a partner at the distinct opposite cut.
Each exchange thus goes forward across a single gap.
The gap of the exchange and the gap on the central
side of the row being passed have the same cut.
Consequently the analogue of $a_x-a_y$ in
\eqref{eq:jump} is zero for all pairs, and the
difference on the gap of exchange becomes the old
difference on the gap toward the center. This preserves
order. For a southern row the exchanges go backward
and the same argument uses the opposite jump.
None of these exchanges uses $N$ or $S$ itself.
The columns chosen near each cut also have the
required position relative to the opposite cut in
Lemma~\ref{lem:row}.

Perform the operations first on all original rows.
Their final partners are outside the lists of reserved
columns. The original columns are now paired to
original or reserved rows, and all reserved columns
still have their fixed partners. The first vertical exchange uses
a partner after every current occupant of the central
column in the corresponding cut order. Indeed the only
rows nearer that cut on its preceding side belong to
the outer lists, whereas every current occupant is
an original or reserved row. Later partners at that
cut occur successively closer to it, and the other cut
is distinct. The preceding argument applies after transposition,
which preserves the southwest--northeast input convention.
It does not disturb any original row already made
constant.

We have proved the following property of the final
order map $w\colon X\to\ord(P)$. Call a line
\emph{variable} if its partner is not constant on $X$.
Every variable line is new and is internal to a stack.
In particular the two gaps immediately adjacent to
each variable line have exactly one puncture each,
in the \emph{same} transverse gap. Every other line
has a fixed partner, and a fixed line is always
paired with a fixed line.

\section{Obtaining a common upper bound}\label{sec:bound}

\subsection{The second enlargement}

At each corner of a punctured cell of $P$ place a large
even number of pairs of new lines in the indicated quadrant,
one line of each color per pair. Use the parallel construction
of Section~\ref{sec:fold} with $P$ in place of $H$.
At a variable line the cuts on its two sides are necessarily
the same. This requirement holds simultaneously for every
component. We take at least ten new lines on each side of
every line and increase the numbers as needed below.

At each point of $F_0$ add one further pair immediately
next to the two central lines on any chosen sides.
The center and this new point form a diagonal of
a unit tile. The tile is inside an old punctured
cell of $H$ since the center is strictly inside it.
The matching condition on $F_0$ makes all these
nearest positions available. For the earlier even
allocations, order each allotted set consecutively
on either axis beyond the nearest positions just used.
Group the members in twos and use one diagonal of
each resulting two by two grid of points. This
completes a matching $F_1$ of the new lines relative
to $P$. All these unit tiles lie within crossing
grids, where the puncture construction leaves every
cell unpunctured. Their closed sets miss the closed
union of $U$. Indeed the even allocations are
strictly inside punctured cells of $P$, and these
are contained in original punctured cells of $H$.

Thus $F=F_0\cup F_1$ is one diagonal on each of
a collection of unit tiles whose pairs of rows and
pairs of columns partition the new lines relative
to $H$. Lift the whole zigzag of Section~\ref{sec:fold}
by adjoining $F_1$. This is legitimate even if some
nearest pairs lie in unpunctured cells of $P$.
Only the embedding from $H$ to $J$ is required to
be convex.

\subsection{Rectangles supporting the differences}

Write $\omega_x=w_xF_1$ for the family at the end of
the lifted zigzag. We may suppose the family is not
constant. There are at least two variable lines of
each color. For $x\preceq y$ the nonnegative array
$D(w_x,w_y)$ has zero jump across every fixed line
of $P$. Indeed the jump is constant, and a puncture
on each side forces it to have both weak signs.
By addition along paths in $X$ the same holds for
every pair $x,y$. Hence these arrays are constant
on each open rectangle $B$ between consecutive
variable rows and consecutive variable columns,
and vanish on every such rectangle containing a
puncture. The arrays $D(\omega_x,\omega_y)$ are
their subdivisions.

Let $\mathcal B$ consist of those rectangles $B$
on which some difference is nonzero. Each $B$
admits an extension in $J$ with all four sides
moved \emph{outward} to arbitrary new members of
the respective bounding bundles on the exterior
side. This extension is puncture free. Indeed
there was no puncture inside $B$. Along a variable
side the unique puncture of the inside adjacent
gap lies outside the transverse span of $B$.
The outside adjacent gap has its puncture at the
same transverse position. The new cuts on that
side thus lie outside the extended rectangle, since
they use a middle gap. At the four corners there
are only the full grids of the two bundles.

Choose an integer $M$ at least the largest absolute
coefficient of all the differences on $P$, over all
the families. We want $M$ extensions of each $B$
whose southwest and northeast corners are occupied
in all states, using distinct new lines for all
these assignments. We next show how to obtain
them by a further zigzag.

\subsection{Moving the fixed points}

A point on a fixed row has a fixed column. We can
exchange two such points by a rectangle avoiding
punctures, in either direction, simultaneously in
every state. No emptiness condition is needed.
The rectangle gives comparability and the differences
between states do not change, since the same signed
domain has been used throughout the family. We keep
the variable central lines and their assignments
untouched. In this construction we count as fixed
only the lines fixed in the family before the
exchanges.

Within any bundle of $J$ we can permute the fixed
members at will. For adjacent members the separating
gap has a single cut. Of the two arcs between their
partners one avoids that cut and gives a rectangle.
In a bundle with a variable center we can also
exchange the two members immediately across the
center. Their two gaps have the same cut. The
variable point may lie in the rectangle, which
does not affect comparability. These transpositions
generate all permutations of the fixed members.
The permutations on rows and columns can be
prescribed independently by performing them in
succession.

\begin{lemma}\label{lem:supply}
Given finitely many requests for fixed points in specified
crossing grids of $P$, with repetitions, sufficiently
large even allocations permit all the requests to be
met simultaneously by the preceding operations.
\end{lemma}
\begin{proof}
Record a fixed point by the intersection of its two
bundles in $P$. At a vertex incident to a punctured
cell there are arbitrarily many available points by
the even allocations. Call such a vertex a seed.

For a vertex which is not a seed, take a shortest
edge path from the set of seeds to the vertex.
We propagate one point along this path. Suppose
a step goes horizontally from $a$ to $p$, where
$p$ is not a seed. In the vertical strip of width
one cell along this edge, proceed upward to the
first punctured cell. There is one by the gap
condition. The rectangle of cells passed before
that cell has positive height less than a full
turn, since both cells adjacent to the starting
edge are unpunctured. The vertex $c$ directly
above $p$ on its terminal edge is a seed.
The vertices $a,c$ are opposite corners.

Use the point at $a$ and a fresh point at $c$.
Permute the fixed members to put both points on
inward copies of the four bounding lines. The
resulting fine rectangle is contained in the
unpunctured rectangle just traversed. Exchanging
its diagonal gives a fixed point in the grid at
$p$, as required. The vertical step is identical
after transposition.

The bookkeeping here is by counts in the crossing
grids. Member permutations leave all counts
unchanged. Each exchange uses only the two
specified units and supplies one at the next
vertex and one spare. With one initial unit and
one extra seed unit per step we can therefore
fulfill one request without using any previously
reserved counts. Summing the finite costs suffices.
\end{proof}

\begin{prop}\label{prop:null}
The inclusion $x\mapsto xF$ of each component $X$
in $\ord(J)$ is connected by a zigzag of pointwise
comparisons of order maps to a constant map.
\end{prop}
\begin{proof}
Request one fixed point at each southwest and
northeast corner for each of the $M$ copies of
each $B\in\mathcal B$. Lemma~\ref{lem:supply}
supplies the counts. Choose the allocations
also large enough for distinct outward members
for all the requested sides. The independent
permutations put the requested points at the
desired fine corners. For example, if a family requests $r$ points and
$P$ has size $m$, a simple path to a seed costs at
most $m^2$ units per point including its initial
unit. An even allocation larger than $r m^2+10$
at each punctured quadrant suffices both for the
counts and for the final distinct outward members.
Use the maximum $r$ over components. This is a
finite bound since $P$ was fixed first.

Denote the prepared family by $u_x$. All its
differences are still $D(\omega_x,\omega_y)$.
Fix $o\in X$ and perform the forward exchanges
of the prepared rectangles on $u_o$ to obtain
$v$. They may overlap in their interiors, but
use disjoint rows and columns at their corners.
Writing $E$ for their sum, we have
$$
 D(u_x,v)=D(\omega_x,\omega_o)+E\ge0 .
$$
Indeed $E$ has multiplicity at least $M$ on
every fine cell of each $B\in\mathcal B$ and
is nonnegative elsewhere. Thus $x\mapsto u_x$
is pointwise below the constant map to $v$.
\end{proof}

\subsection{Restriction to the signed grid complex}

Choose a sign assignment on \emph{all} rectangles of the
underlying torus of $J$ using \cite[Definitions~15.1.1--15.1.2,
Remark~15.1.3 and Theorem~15.1.5]{OSS}.
This assignment is independent of the punctures.
Let $b$ be the resulting signed count on the covers of $J$. Using
only the empty rectangles avoiding punctures gives
$b^2=0$ by the two decompositions of each diamond.
There is one rectangle for each cover by uniqueness
of the domain.

An arbitrary rectangle $R$ from $x$ to $y$ on the
underlying torus of $H$ specifies the very same
rectangle from $xF$ to $yF$ on the torus of $J$,
possibly with many interior state points. This
gives a sign assignment on $H$. Indeed equality
of the two composite domains, distinct intermediate
states, the eight distinct corners condition and
the interval intersection condition are all preserved.
A horizontal or vertical annulus remains an annulus
of the same type. This checks all three axioms,
without asking the instanton coefficients to
satisfy either annulus axiom. The empty rectangles
of $H$ avoiding punctures are exactly the covers on
the selected states, by convexity and descent.
Consequently $b|_F$ is the signed tilde grid
differential for $H$.

\begin{prop}\label{prop:gridrestriction}
Let $D_J$ be any square-zero matrix on the states of $J$
with entries supported on strict comparisons, nonzero
on every cover. For each exterior diagonal selection $A$
its principal submatrix on $xA$ is conjugate to the signed
tilde differential of $H$ by a filtration preserving
triangular matrix with invertible diagonal. In particular
the homology of each such block has the same dimension
\begin{equation}\label{eq:tildegrid}
           h=2^{n-1}\dim_{\bbC}\HFK(K;\bbC)>0.
\end{equation}
\end{prop}
\begin{proof}
Every selection $A$ gives a convex embedding of the old
order, by the signed descent of Section~\ref{sec:fold}.
Changing one diagonal is a pointwise comparison of
embeddings, in the same direction for all old states.
The corresponding unit tile is unpunctured. Thus
Proposition~\ref{prop:null} holds for $A$ as well as
$F$. The image of one component is still convex,
since any intermediate state is comparable to an endpoint.

The length-one part $d$ of $D_J$ squares to zero by
the length-two equation. The parity of a permutation
changes on every cover. Apply Proposition~\ref{prop:kill}
on the image of each old component to remove all terms
of length greater than one. Corollary~\ref{cor:sign}
compares $d$ there with $b$ by a diagonal change of
basis. The preceding restriction of signs works for
every selection. Different choices of grid signs are
gauge equivalent by \cite[Theorem~15.1.5]{OSS}.
The conjugacies combine over the components. They
preserve the relative $\Spin$ splitting and the
Maslov filtration by signed descent and the index
calculation in Section~\ref{sec:fold}.

For a knot there is just one weak equivalence class of
orientation systems. The signed grid comparison
\cite[Theorem~3.10]{Ssign}, as used in
\cite[(1.15)]{BLSY}, gives \eqref{eq:tildegrid} after
extension of scalars to $\bbC$. Nonvanishing follows
also from the graded Euler characteristic of knot Floer
homology, since $\Delta_K(1)=1$.
\end{proof}

\section{Partial filling on the enlarged torus}\label{sec:gridfilling}

In this section $B$ is the set of unpunctured cells of $J$,
$U\subset B$ consists of the descendants of the unpunctured
cells of $H$, and $E=B\setminus U$. Let $X$ be the
manifold drilled in all the cells of $B$. Thus every
cell now has a suture, either an old suture or the
meridian of a drilled component. We use the matrices of
Section~\ref{subsec:transfer}, and write $D_J=d_J$,
$D_U=d_U$ to distinguish them from the length-one matrix
of Proposition~\ref{prop:gridrestriction}. Passage between
the matrix conventions is by writing the coefficient
of target $y$ on source $x$ in position $(x,y)$ in the
incidence algebra. This reverses composition, preserving
square zero, restriction and conjugacy.

\subsection{The full and partial matrices}

\begin{lemma}\label{lem:gridmatrices}
The construction of Sections~\ref{sec:filling}
and~\ref{sec:support} on $J$ gives a matrix $D_J$
satisfying the hypotheses of
Proposition~\ref{prop:gridrestriction}. For each
selection $A$ the states $xA$ form a direct summand
for $D_U$ whose matrix is the indicated principal
submatrix of $D_J$.
\end{lemma}
\begin{proof}
Each of the toroidal grids is a connected nice ribbon
after shrinking the punctured cells to collars.
Each gap meets the boundary, the two colors have the
same number of lines, and any permutation gives a
generator. All filled faces are squares. The gap graph
is connected after each enlargement. Hence the corner
columns of $B$ are independent and remain independent
on every subset. By the handle presentation of
Section~\ref{sec:enlarge}, all these fillings have
$H_2=0$, connected boundary and are strongly balanced.
In fact for these grids the meridians of $B$ span a
primitive subgroup in $H_1(X;\bbz)$, since the same
corner calculation is injective over every prime field.
Equivalently $H_1(M_B;\bbz)$ is torsion free.
Since $H_2(M_B;\bbz)=0$, the universal coefficient
theorem and duality give $H_1(M_B,\partial M_B;\bbz)=0$.
In particular the orders $a_i$ of
Section~\ref{subsec:cubedata} are one. This argument
does not require a perfect matching of the punctured
cells of $J$.

Take the bands of Lemma~\ref{lem:gridbands} below.
Use a single mixed cube with large twists and a single
splitting for all the subsets of $B$. For this application
the parity assertion of Lemma~\ref{lem:parity} is
unnecessary. One can split by surface degrees alone
in Section~\ref{subsec:transfer}. The transfer identities,
the corner calculation and the retention of entries
in Lemma~\ref{lem:retention} precede the use of parity.
Thus each nonzero entry has a nonzero nonnegative
domain. For every empty rectangle the calculation of
Proposition~\ref{prop:polygon} applies. Indeed a rectangle
here traverses proper arcs in both factors of the
torus, so every line meeting it gives just one strand.
The two endpoint states form the entire block specified
by the exterior points and the two occupied rows and
columns. By Lemma~\ref{lem:polygon-rank} and the
ungraded dimension assertion of
Proposition~\ref{prop:partial} for its set of cells,
this block is acyclic. The reverse domain is negative,
so the forward coefficient is nonzero. There are only
finitely many such sets for the chosen $J$.
Lemma~\ref{lem:sphere} now gives the cover assertion.

All four sectors at every vertex of an exterior tile
miss $U$. Retained domains preserve occupation at these
vertices, and each prescribed matching exhausts the
new lines. Conversely every domain between $xA$ and
$yA$ descends through the two parallel constructions
and is zero outside $U$. Retention gives equality of
the two matrices on the selected states.
\end{proof}

We give a direct calculation of the dimension of this
summand. In particular we will not have to infer that the
two enlargements of Sections~\ref{sec:fold}--\ref{sec:bound}
are the particular ribbon enlargement in
Proposition~\ref{prop:recovery}. Of the dimension comparisons of
Section~\ref{sec:filling} we use the positive face
comparison, the large twist ranges and the ungraded
part of the partial filling formula. We keep track of
the grading origins below.

\subsection{A disjoint choice of bands}\label{subsec:gridbands}

Let $s$ be the size of $J$, let $k=|F|=s-n$, and
let $G$ denote the matching opposite to $F$ on every
exterior tile. Use the union
$$
                 S_F=\coprod_{q\in F}D_q
$$
of the crossing disks, all oriented to give joins.
In particular only one foot on each new line is cut.
Keep the other two vertices of each exterior tile
available for the matching $G$.

\begin{lemma}\label{lem:gridbands}
The band arcs for every $i\in U$ may be chosen
simultaneously off $\partial S_F$. In all the manifolds
with the $E$ directions drilled and the $U$ directions
drilled, at integer sutures or filled, the disks remain
disjoint with four marks each.
\end{lemma}
\begin{proof}
Consider first a component of the negative region of
the fully drilled diagram. Compressing the two ends
of a horizontal gap gives a sphere with one disk
removed at each of the $s$ cells of this gap. A
crossing disk on either bounding line traces an arc
on this sphere joining the two neighboring cell
circles across its column. This follows from the
two sides at $t=-1$ in the crossing chart of
Section~\ref{subsec:balls}. There is at most one
chosen crossing on each bounding line. If there are
two they have distinct columns. Thus the arcs give
at most two distinct edges of a cycle of length
$s>2$ on the boundary circles. They form a forest.
The same argument applies on the positive side
with rows and columns exchanged.

Cutting the sphere along this forest leaves a
connected surface. Indeed every next arc still
joins distinct boundary components, since the
edges already used form a forest together with it.
At least one original puncture of $J$ lies in this
gap. Reserve an open subarc of its suture away from
the marks. No boundary circle for $i\in U$ meets
the forest, by the exterior placement of $F$.
Join these circles successively to distinct points
of the reserved subarc. Each slit joins a previously
unused circle to the component containing the
subarc and leaves the complement connected. We
can therefore choose the slits disjoint and off
all the crossing arcs in the forest. On the two
sides choose distinct endpoints on each old suture.

To complete the band data for $B$, forget the forest,
keeping the chosen slits for $U$. Each remaining
meridian circle in $E$ can likewise be joined to an
old suture, avoiding the earlier slits and using
distinct endpoints away from marks. These last bands
may meet the disks. They are absent in the drilled
$E$ directions. For $U$ both the bands and the
twisting annuli miss the disks. The filling annuli
miss them as well, since no retained cell has a
corner at $F$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:gridcut}
Let $(N,\delta)$ be the result of decomposing
$(M_U,\gamma_U)$ along $S_F$. It is balanced,
$H_2(N;\bbz)=0$, and
$$
            \dim\SHI(N,\delta)=\dim\SHI(M_H,\gamma_H).
$$
If the $U$ directions are instead at integer sutures
$\mathbf t$, denote the resulting group before cutting
by $W(\mathbf t)$ and the group after cutting by
$W_F(\mathbf t)$. Then
\begin{equation}\label{eq:cuttop}
                 \dim W(\mathbf t)_{k}=\dim W_F(\mathbf t)
\end{equation}
in the natural $S_F$ grading. The analogous cuts with
some of the directions filled are balanced as well.
\end{lemma}
\begin{proof}
The cut and the $U$ fillings commute by
Lemma~\ref{lem:gridbands}. First work on the label
balls before regluing the surviving feet. On a new
line the single join pairs the two tracks at each end
of the remaining linear string. Indeed removing the
chosen foot from the cyclic list leaves the remaining
feet and bands in one disk on the sphere. On its
complementary disk the join connects the two tracks
at each margin and there is no closed suture. The
two arcs are unique up to isotopy relative to the
boundary, by cutting off the disks at the margins.
Extending this identification over the ball gives an
uncompressed interval with free ends, keeping all
surviving feet and intervening bands fixed. Old lines
retain their cyclic balls and compressions. The unused
segments at the join miss the retained circuits.
The graph of the remaining feet is connected,
since it is the complete bipartite graph on the two
sets of $s$ lines with the partial matching $F$
removed, and $s\ge3$. Consequently the resulting
sutured manifold is given by the ribbon of the old circles and the new intervals
broken at $F$, with just the cells of $U$ filled and
with compressions only along old circles.

Here one can see the product disks directly on the
torus. Remove short open pieces of both new lines at
each chosen crossing, inside the old punctured cell.
Keep the closed subdivision of the old filled cells
and a small regular neighborhood of all the old
circles, including their unused edges. Outside this
neighborhood cut each new strip across every segment
between consecutive surviving crossings incident on
neither side to $U$. These transverse cuts are product
disks, since the new strips are uncompressed and the
attaching annuli miss the cuts. A free end needs no
cut. A remaining new--new crossing off the subdivision
has only short tips and gives a separate product
ball. At an old--new crossing off the subdivision the
tips are tabs on the old strip. Absorb them in its
collar. At an old edge of the subdivision all filled
sectors on each used side are present, and every
new--new crossing within an old filled cell has all
four sectors filled. Thus the filled pieces give the
whole old disks with their original boundary
identifications. A new interval may have several
used pieces, but its break lies outside all of them.
The remaining surface is the old ribbon, with an
unfilled middle in each old punctured cell. This
argument uses exterior placement relative to $H$
only. A nearest pair in the second enlargement may
lie in a filled cell of $P$.

Restoring the product bands adds contact one-handles
and preserves balance. The product disks have bound
zero, so the dimension assertion follows from
\cite[Proposition~4.7(5),(6)]{TY} and the product
ball formula. Undoing the cut along $S_F$ on the
underlying three-manifold also attaches only
one-handles. Thus $H_2(N;\bbz)=H_2(M_U;\bbz)=0$.

The cocores of the $U$ fillings form a vertical
tangle in $N$, since the disks and their boundary
surgeries miss the attaching neighborhoods.
The slits of Lemma~\ref{lem:gridbands} remain arcs
from its ends to sutures on the appropriate sides.
Drilling any of the components and performing their
band and twist operations therefore gives exactly
the cut manifolds for the corresponding integer
choices. These are balanced by the vertical tangle
construction of \cite[Section~3.1]{LY}, applied
one component at a time. In detail, the untouched
endpoints remain in the respective signed regions
and the remaining arcs still end on unaltered open
suture segments because the bands are disjoint.
Drilling removes a disk on each side and the
integer replacement uses one band on each side.
Twisting is a surface diffeomorphism. The same
description applies before cutting.

Finally each boundary intersection with a thin
suture annulus is a spanning arc, and no mark has
been changed. Thus $S_F$ is weakly admissible,
defines a balanced decomposition and has bound
$4k/2-k=k$. Equation~\eqref{eq:cuttop} now follows
from \cite[Proposition~4.7(4)--(6)]{TY}.
\end{proof}

\subsection{The grading at the positive faces}

Keep fixed the bands of Lemma~\ref{lem:gridbands}. Use the notation $A(e)$ of
Section~\ref{subsec:positive} for $V=U$. These are
the homologies of the all-positive $E$ faces with
$U$ bits fixed at $e$. At the vertices of the mixed
cube use the linear functional
$$
               \ell=\sum_{q\in F}\lambda(D_q)
$$
of Section~\ref{subsec:cubedata}, with one additive
constant fixed by the all-positive identification
on the whole cube. On the drilled lines its value is
\begin{equation}\label{eq:heightF}
                  \ell(w)=2|w\cap F|-k .
\end{equation}
We use $\ell$ on every $A(e)$. It is preserved by
the mixed matrix for $U$, since each shifted
meridian is disjoint from $S_F$. In contrast, use
the natural $S_F$ grading on each $W(\mathbf t)$.
Lemma~\ref{lem:positiveface} compares $A(e)$ with
$W(\mathbf n|_U+e)$ in these degrees up to a
translation which a priori depends on $e$. Write
$\mathbf n$ for $\mathbf n|_U$ below.

Let $L_j$ be the dimension in degree $j$ of the
homology of the $U$ transfer. The transfer of
Section~\ref{subsec:transfer} preserves $\ell$,
including the convention of transposing within
each preserved block. By \eqref{eq:heightF},
Proposition~\ref{prop:gridrestriction} and
Lemma~\ref{lem:gridmatrices},
\begin{equation}\label{eq:gridends}
              L_k=h>0,\qquad L_{-k}\ge h .
\end{equation}
Indeed degree $k$ selects exactly $xF$. The states
$xG$ give a direct summand at $-k$, since $G$
misses $F$. We do not require these to be all the
states at $-k$.

\begin{lemma}\label{lem:aligngrid}
For sufficiently large twists the comparison of each
$A(e)$ with $W(\mathbf n+e)$ has zero translation in
the single degree $\ell$ with the indicated origins. In particular, writing $d=|U|$,
\begin{equation}\label{eq:alternatinggrid}
        h=\sum_{e\in\{0,1\}^{U}}(-1)^{d-|e|}
                      \dim W_F(\mathbf n+e).
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:everyface} for $V=U$ and the disks at $F$,
grouping their degrees by the sum defining $\ell$.
Here we use only the assertion of \eqref{eq:everyface}
in the cube coordinates, before comparing with any
filled manifold. Indeed no cell of $U$ has a corner at $F$. Hence
$\partial D_q\cdot m_i=0$ for $q\in F$, $i\in U$,
and both signs have degree zero by
\eqref{eq:surfaceweights}. The transfer identifies the
homology in this degree with that used to define $L_j$.
Consequently for every $e$ and every $j$ we have
\begin{equation}\label{eq:vertexgrid}
 L_j=\sum_v(-1)^{d-|v|}\dim A(v)_j
                         \ \le\ \dim A(e)_j .
\end{equation}
In particular \eqref{eq:gridends} forces both $k$ and
$-k$ to occur in \emph{each} $A(e)$. More explicitly,
the box in \eqref{eq:interiorbox} represents both
nonzero summands at the terminal vertex. The positive
maps for the larger cutoffs carry the same box
isomorphically from every vertex. This uses just one
mixed cube and its fixed splitting.

Write the comparison of Lemma~\ref{lem:positiveface} as
$$
    \dim A(e)_j=\dim W(\mathbf n+e)_{j+b_e}
$$
in the natural $S_F$ grading on the right. The union grading is the sum of the disjoint disk gradings
by \cite[Proposition~4.7(4)]{TY}. Thus $b_e$ is the sum
of the translations for those disks at this single vertex. The bands in
$E$ have disappeared at the drilled term. The bands
and twists in $U$ miss the disks by
Lemma~\ref{lem:gridbands}, so the bound on the right
is $[-k,k]$ by \cite[Proposition~4.7(5)]{TY}.
Both $k+b_e$ and $-k+b_e$ must belong to this interval.
It follows that $b_e=0$ separately for every $e$.
Taking $j=k$ in \eqref{eq:vertexgrid} and using
\eqref{eq:cuttop} gives \eqref{eq:alternatinggrid}.
\end{proof}

\subsection{Taking the differences after cutting}

\begin{prop}\label{prop:gridrecovery}
For the new toroidal enlargements the selected matrix
on $xF$ satisfies
$$
   \dim H(D_J|_F)=\dim\SHI(M_H,\gamma_H).
$$
\end{prop}
\begin{proof}
We evaluate the alternating sum in
\eqref{eq:alternatinggrid} on the cut manifold of
Lemma~\ref{lem:gridcut}. Let $f_I(\mathbf t)$ be
the dimension after filling the components in
$I\subset U$ and using integer sutures $\mathbf t$
on the others. In particular $f_\varnothing(\mathbf t)
=\dim W_F(\mathbf t)$ and $f_U=\dim\SHI(N,\delta)$.

For $i\notin I$, fix the integers in all remaining
directions other than $i$. Then for sufficiently
large $t_i$ we have
\begin{equation}\label{eq:gridstep}
 f_I(\mathbf t+e_i)-f_I(\mathbf t)
             =f_{I\cup\{i\}}(\mathbf t|_{U\setminus(I\cup\{i\})}) .
\end{equation}
Indeed before drilling $i$ its cocore is a vertical
arc in the manifold with the other prescribed sutures.
That manifold has zero second homology. One can see
this by restoring the disks of $S_F$, which adds
one-handles and gives a partial filling of $X$ with
independent corner columns. The integer choices only
alter the sutures. By duality the arc is rationally
null homologous relative to the boundary. Its two
band arcs are still available by
Lemma~\ref{lem:gridbands}. Thus the one-component
surgery triangle and large twist injectivity
\cite[Lemmas~3.6 and~3.8]{LY} apply on the cut
manifold in the convention of
Section~\ref{subsec:large}. The map from twist
$t_i$ to twist $t_i+1$ is injective and its cokernel
has the dimension of the filled group. This proves
\eqref{eq:gridstep} using ungraded groups only.

Choose the twist vector before constructing the mixed
cube. Order $U=\{1,\ldots,d\}$. Choose $n_d$ large enough
for the last difference with the earlier directions
filled. Then choose $n_{d-1}$ for both choices of the
last bit, and continue in reverse order. At each stage
only finitely many fixed sutures occur. Include the
uniform bounds of Lemma~\ref{lem:aligngrid} throughout
and choose the $E$ twists above the bounds for the
rectangle fillings in Lemma~\ref{lem:gridmatrices}.
In \eqref{eq:alternatinggrid} take the differences
in the order $1,\ldots,d$. Applying \eqref{eq:gridstep}
successively gives $h=f_U$. By Lemma~\ref{lem:gridcut}
this is the dimension of $\SHI(M_H,\gamma_H)$.
The choice in reverse order proves the equality for one
twist vector. The block dimension is the same for every
sufficiently large choice by \eqref{eq:tildegrid}, while
$f_U$ is independent of all twists. This avoids any
uniformity assumption on the threshold in \eqref{eq:gridstep}.
\end{proof}

\begin{remark}
Only the ungraded part of the filling formula is used
for the rectangle blocks. For the selected block the
comparison takes place on the positive faces, before
any filling in $U$. The only maps used after cutting
are the one-component maps in \eqref{eq:gridstep}.
In particular no surface degree is assigned to these
maps in the proof.
\end{remark}

\subsection{Knots in the three-sphere}

\begin{proof}[Proof of Theorem~\ref{thm:knotcollapse}]
Take a grid of size $n\ge3$ for $K$. The diagram
punctured at all its markings gives the exterior
with $2n$ alternating meridional sutures. Indeed
in each compressed gap the two markings specify
the ends of the corresponding boundary-parallel arc
in the solid torus. Removing the arcs leaves the
annuli between consecutive meridians. The two
families of arcs form the knot prescribed by the grid.
One may see the solid tori by capping the missing
meridian disks of the arcs. On either side the
parallel compressing disks cut the solid torus into
balls, one for each gap with its single trivial arc.

By the product annulus decomposition in the proof of
\cite[Theorem~3.1, Figure~5]{KMpoly}, removing two
extra meridional sutures splits off the factor of
the four-longitude solid torus, of dimension two.
Iterating $n-1$ times gives the instanton factor in
\cite[(1.16)]{BLSY}. Therefore
$$
  2^{n-1}\dim\HFK(K;\bbC)
   =h=\dim\SHI(M_H,\gamma_H)
   =2^{n-1}\dim\KHI(K)
$$
by Propositions~\ref{prop:gridrestriction}
and~\ref{prop:gridrecovery}. Cancelling the common
factor gives the vector space assertion.

For the two-suture exterior the identifications
\cite[Proposition~9.2]{J1} and \cite[Section~7.6]{KM}
give equal dimensions at $E^2$ and at the limit of
Corollary~\ref{cor:ss}. Since passage to homology
decreases dimension by twice the rank of a differential,
all differentials from $E^2$ onward vanish.
\end{proof}

If we use the Alexander-graded spectral sequence of
\cite[Theorem~1.6]{BLSY}, the same dimension argument
gives collapse there. With the normalizations of that
theorem the two Alexander dimension polynomials become
equal after multiplication by the same factor
$(1+t^{-1})^m$. Cancelling in $\bbz[t,t^{-1}]$ gives
equality in every Alexander grading. This deduction
uses the graded identification of the two ends of
that spectral sequence. The dimension computation
alone gives the ungraded assertion.

\Needspace{12\baselineskip}
\begingroup
\small
\raggedright

\endgroup
\end{document}